\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs}
\usepackage[margin=1.08in,headheight=15pt,headsep=18pt,footskip=29pt]{geometry}
\usepackage{fancyhdr,xcolor,graphicx}
\definecolor{ink}{HTML}{172E40}
\definecolor{teal}{HTML}{005E66}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  bookmarksnumbered=true,pdfencoding=auto,psdextra,
  pdftitle={Extensions of Katznelson's Question and a hierarchy of recurrence properties},
  pdfauthor={Sohail Farhangi (submitting contributor)},
  pdfsubject={Distal rank, admissible generalized polynomial recurrence and ergodic measure thresholds},
  pdfkeywords={topological recurrence, nil-Bohr sets, measurable recurrence, strict ergodicity, entropy, distal systems}]{hyperref}
\providecommand{\backtext}{\sffamily\scriptsize\color{teal}$\uparrow$\enspace Contents}
\newcommand{\roomforstatement}{\par
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<8\baselineskip\newpage\fi}
\newcommand{\tocgroup}[1]{\par\addvspace{4pt}\noindent
  {\small\bfseries\color{ink}#1}\par\nobreak}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\newcommand{\EE}{\mathbb E}
\newcommand{\Prof}{\mathcal P}
\newcommand{\Erg}{\mathcal E}
\newcommand{\graph}{\operatorname{graph}}
\newcommand{\evec}{\mathbf e}
\newcommand{\bits}{\{0,1\}}
\newcommand{\ee}{\mathrm e}
\newcommand{\BR}{\mathcal B}
\newcommand{\TR}{\mathcal T}
\newcommand{\bohr}{\mathsf B}
\newcommand{\NN}{\mathsf N}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\DeclareMathOperator{\SU}{SU}
\newcommand{\id}{\mathrm{id}}
\newtheorem{conj}[theorem]{Conjecture}
\theoremstyle{plain}
\newtheorem{multipleconj}[theorem]{Conjecture}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\heading}[1]{\par\medskip\noindent{\bfseries\color{ink}#1}\enspace}
\newcommand{\nilB}{\mathcal{N}}
\title{\bfseries\color{ink}Extensions of Katznelson's Question\\[3pt]
 and a hierarchy of recurrence properties}
\author{Sohail Farhangi\\[-1pt]\small Submitting contributor}
\date{28 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We construct a nil-Bohr recurrent set missing every return
of an open set in a strictly ergodic distal system of rank two.
Four consecutive translates of the open set cover the space, and four is optimal.

For each $n\ge1$ we construct a set of multiple measurable recurrence
along all finite families of admissible generalized polynomials in
every probability system of distal rank at most $n$. Even a single
linear open-set return can fail in a strictly ergodic system of
rank $n+1$.

A further set has the same multiple measurable recurrence property
in all distal systems and gives simultaneous linear returns of every
prescribed point in all minimal distal systems. It misses every return
of an open set in a strictly ergodic system of zero topological entropy.

Finally, for each nonempty closed subset $P$ of Cantor space we
construct a set of distances for which every minimal witness to
nonrecurrence has at least $|P|$ ergodic invariant probabilities
and some minimal binary witness has ergodic boundary homeomorphic
to $P$. We conjecture a multiple recurrence version of this last separation.
\end{abstract}

\smallskip
\noindent\textbf{Provenance.}\enspace
Sohail Farhangi proposed the questions and directed the project.
The arguments and exposition were developed with ChatGPT and
OpenAI Codex. The starting points include the two Hexagon articles
\cite{finite,four} with Ryan Alweiss as submitting contributor.
OpenAI Codex also produced formal proofs of all 41 numbered results in
the 23~December 2026 version, including Theorems~\ref{th:four}--\ref{main}.
The \href{https://github.com/Sohail-Farhangi/Extensions-of-Katznelsons-Question-and-a-hierarchy-of-recurrence-properties/tree/ad6fbee87f8639ff218f30ad956750fd4d2f56af}{Lean source}
and \href{https://github.com/Sohail-Farhangi/Extensions-of-Katznelsons-Question-and-a-hierarchy-of-recurrence-properties/blob/ad6fbee87f8639ff218f30ad956750fd4d2f56af/VERIFICATION.md}{verification report}
document the Lean~4 checks. No independent review of the correspondence
between the formal statements and the paper is claimed.


\smallskip
\noindent\textbf{Reading guide.}\enspace
Sections~\ref{sec:nil}--\ref{sec:four} prove the four-translate
result. Sections~\ref{sec:statement}--\ref{sec:jointproof} treat
finite ranks. The lifting argument in Section~\ref{sec:induct}
also applies to all distal systems in
Sections~\ref{sec:nearreturns}--\ref{sec:polynomial}.
For the measure-count hierarchy one can go from Section~\ref{sec:dictionary}
directly to Section~\ref{sec:records}. Section~\ref{sec:entropyquestion}
poses the zero-entropy problem.

\clearpage
\begingroup
\makeatletter
\renewcommand*\l@section[2]{\vskip 0.6pt\@dottedtocline{1}{0pt}{2em}{#1}{#2}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\addtocontents{toc}{\protect\tocgroup{Questions, definitions and background}}
\section{Which systems detect nonrecurrence?}\label{sec:intro}

Start with a set $A$ of integers having bounded gaps. If $A$ is
periodic with period $q$, its difference set contains $q\Z$. In
the absence of periodicity one can still ask for a finite list of
rotations with the following property. Whenever the rotations are
all close to the identity after $n$ steps, $n$ is a difference of
two members of $A$. This is the difference-set form of Katznelson's
question. The word \emph{whenever} is important. A classical theorem
gives the conclusion after discarding an exceptional set of zero
upper Banach density. It is precisely this exceptional set that
matters here.

There are two directions in which to pursue the negative answer
to Katznelson's question. We can ask the set of distances to
pass more tests than all rotations, and we can demand a particularly
simple system witnessing failure. It is useful to do both at once.

The first example passes every nilsystem test, even when the
point that must return is prescribed. It fails
in an isometric extension of an odometer. This extension is
strictly ergodic, and four consecutive translates of the offending
open set cover the space. One cannot replace four by three.
Theorem~\ref{th:four} also gives a binary coding with bounded
gaps and uniform word frequencies.

We next count the isometric extensions needed to see failure.
Theorem~\ref{thm:main} separates every two consecutive positive finite
distal ranks. At the lower rank a single set of parameters produces
simultaneous returns of measurable sets along admissible generalized
polynomials. At the next rank a single linear return can fail for
an open set. In Theorem~\ref{th:distal} we remove the rank bound
on the positive side and still find a strictly ergodic witness
of zero entropy. The same set of parameters returns every prescribed
distal point along finite lists of linear multiples.

Finally, how many ergodic invariant measures must a minimal
witness have? Theorem~\ref{main} lets us prescribe the least
possible number, from any positive finite integer to countable infinity or
the continuum. We must rule out \emph{every} witness with too few
ergodic measures.

\subsection{A distinction about density}\label{sec:half}
Even before imposing a bound on the gaps, one has to distinguish
positive density from syndeticity. K\v{r}\'{\i}\v{z}
\cite[Theorem 3.1]{Kriz} already proved in 1987 that for every
$\eps>0$ an integer distance graph can have infinite chromatic
number and an independent set of density greater than
$1/2-\eps$. Here the density can be taken to be a limit over
$[-N,N]$. The bound $1/2$ follows from disjointness of the
set and any one of its forbidden translates. In particular the
near-half bound is part of the original result.

McCutcheon \cite[Propositions 0.5 and 0.12, Theorem 1.2]{McC}
explicitly explained the passage from this example to a set of
topological recurrence which fails measure-theoretic
recurrence. To see that the size of the witness survives, let $D$
be the positive forbidden distances and $A$ the independent set.
Take a weak-$*$ limit of the empirical measures of the shifts of
$1_A$ along the density intervals. It is invariant and gives
the cylinder $[1]$ measure greater than $1/2-\eps$. Every intersection
$[1]\cap T^{-r}[1]$, $r\in D$, is empty on the orbit closure.
Infinite chromatic number makes $D$
topologically recurrent.

For each $0<\eta<1/2$, one set $S$ gives simultaneous open-set
returns along every finite family of admissible generalized polynomials
in every minimal system. Yet in four types of systems an event of
measure $>1/2-\eta$ misses all its $S$-translates \cite[Theorem~A]{FarGen}.

For the related difference-set question,
Griesmer \cite[Theorem 1.2]{Gri21} strengthened the conclusion
about \emph{where} differences are missing. One can arrange that
$A-A$ contains no translate of
a Bohr neighborhood, while retaining upper Banach density arbitrarily
close to $1/2$. We return to these distinctions in
Section~\ref{sec:history}.

\subsection{Conventions}
Let $\N=\{1,2,\ldots\}$, $\T=\R/\Z$, and let $\|x\|_\T$ denote distance
to the nearest integer. On $\T^d$ use the maximum of the coordinate
distances, denoted by $\|\cdot\|_\infty$. Write
\[
 \bohr(\alpha,\eps)=\{n\in\Z:\|n\alpha\|_\infty<\eps\},
 \qquad \alpha\in\T^d,\quad d\ge1,\quad \eps>0.
\]
A \emph{Bohr neighborhood of zero} is any set containing such a basic
neighborhood. A set $R\subseteq\N$ is \emph{Bohr recurrent} if
$R\cap\bohr(\alpha,\eps)\ne\varnothing$ for every such choice.
For basic Bohr neighborhoods the sign of the integer causes no
difficulty, since the tests are symmetric. For nilsystem tests below
we work directly with positive integers and will not have to turn
negative answers into positive ones.

A \emph{nilsystem} $(Y,S)$ is a translation $S:y\mapsto ay$ on a
compact nilmanifold $Y=G/\Gamma$, where $G$ is a finite-dimensional
nilpotent Lie group, $\Gamma$ is discrete and cocompact, and $a\in G$.
We allow disconnected groups and spaces. A \emph{nil-Bohr
neighborhood of zero} is a subset of $\Z$ containing a set
\begin{equation}\label{eq:niltest}
   N(Y,S,y,V)=\{r\in\Z:S^r y\in V\},
       \qquad y\in V,\quad V\text{ open in }Y.
\end{equation}
See Host and Kra \cite[Definition 2.3]{HK}. We call $R\subseteq\N$
\emph{nil-Bohr recurrent} if it meets every such neighborhood, with
no bound on the finite nilpotency class. A finite intersection of
basic tests is a basic test by taking products. This is pointwise
recurrence: $y$ is fixed before the time is chosen. It is stronger
than asking for some pair of points in $V$ separated by an allowed
iterate.

A system $(X,T)$ consists of a nonempty compact metric space and a
homeomorphism. Minimality means that every orbit is dense. Write
\[
 \NN_T(U)=\{n\in\Z: U\cap T^{-n}U\ne\varnothing\}
\]
for the self-return set of $U$. Recurrence for $(X,T)$ means meeting
$\NN_T(U)$ for every nonempty open $U$; \emph{topological recurrence}
means recurrence for every minimal system. A counterexample for $R$
is a minimal system and such a $U$ with $\NN_T(U)\cap R=\varnothing$.
In this case we also call the system a \emph{witness}.

Let $\Erg(X,T)$ denote the space of ergodic invariant Borel
probabilities, in the weak-$*$ topology. We count ergodic probabilities,
not all invariant probabilities: two different ones already give a
continuum of invariant probabilities by convex combination. A minimal
system admitting just one invariant probability is \emph{strictly
ergodic}. The shift on a two-sided sequence is $(Tx)_j=x_{j+1}$.
A binary subshift is a closed shift-invariant subset of $\bits^\Z$;
$[1]$ denotes its clopen cylinder $\{x:x_0=1\}$.

A system is \emph{distal} if
$\inf_{j\in\Z}d(T^j x,T^j x')>0$ whenever $x\ne x'$.
An \emph{isometric extension} has a continuous function on the
closed relation of pairs in the same fiber, restricting to a
compatible metric in each fiber, which the transformation
preserves. We count distal rank starting at the one-point
system (rank zero). Rank at most $n$, or \emph{$n$-step distal},
means obtainable from the point by at most $n$ successive
isometric extensions. Rank one therefore tests equicontinuous
minimal systems. Here a step counts an extension, not a commutator
in a nilpotent Lie group. In general the distal structure theorem
allows inverse limits at limit ordinals \cite{FurDistal}; no finite
bound is built into the word distal. Unless explicitly stated
otherwise the systems used for topological recurrence tests and
witnesses are minimal.

\subsection{The sharp cover threshold}

\begin{proposition}[Three colors; {\cite[Proposition 2]{four}}]\label{th:three}
For every coloring $c:\Z\to\{0,1,2\}$ there exists a single
$\alpha\in\T$ such that
\[
 \bohr(\alpha,1/3)\ \subseteq\
 \{s\in\Z:\text{there is an }x\in\Z\text{ with }c(x+s)=c(x)\}.
\]
Consequently, for every Bohr recurrent $R$ and every cover of a system
by at most three open sets, some member has a self-return in $R$.
In particular, if at most three translates of one open set $U$ cover
the space, $R$ meets $\NN_T(U)$.
\end{proposition}

We use the three-color theorem in the form given in
\cite[Proposition~2]{four}. The offsets of the three translates
need not be consecutive. The implication holds even without
minimality.

\begin{mainthm}[Nil-Bohr recurrence and four translates]\label{th:four}
There exists $R_*\subseteq4\N$ with the following properties.
\begin{enumerate}
\item For every finite-step nilsystem $(Y,S)$, every $y\in Y$ and
every open neighborhood $V$ of $y$, there are infinitely many
$r\in R_*$ such that $S^ry\in V$.
\item There is a strictly ergodic distal system $(M,T)$ of rank
exactly two, a compact group extension of an odometer, with a
nonempty open $U_0$ such that
\[
 M=\bigcup_{i=0}^3 T^{-i}U_0,\qquad
 U_0\cap T^{-r}U_0=\varnothing\quad(r\in R_*).
\]
\item There is also a strictly ergodic binary subshift with the
same two properties of the cover and the nonreturns, with the
clopen cylinder $[1]$ in place of $U_0$.
\end{enumerate}
\end{mainthm}

The rank assertion concerns $M$, not the symbolic coding.
Since torus rotations are nilsystems, Proposition~\ref{th:three}
shows that four is optimal. Each sequence in the binary subshift
has a $1$ in every block of four consecutive symbols, but no pair
of $1$'s at distance in $R_*$. All finite word frequencies exist
uniformly over long intervals, by unique ergodicity.

Part~(1) permits any finite list of points and systems by taking
products. In fact $R_*$ is also \emph{polynomially nil-Bohr
recurrent}. By \cite[Theorem~1]{FarNil}, in the same test one may
require
\[
                         S^{p_1(r)}y,\ldots,S^{p_k(r)}y\in V
\]
simultaneously for any finite list of integer-valued polynomials
on $\Z$ with $p_i(0)=0$, with $r$ arbitrarily large. This
strengthening uses all finite steps, not just the step of $Y$.

\subsection{Why the nilpotency step matters}\label{sec:step}

Write $\BR$ for the class of Bohr recurrent sets and $\nilB_s$ for the sets passing the pointwise tests
\eqref{eq:niltest} on systems of step at most $s$, and put
$\nilB_\infty=\bigcap_s\nilB_s$. Then
\begin{equation}\label{eq:nilchain}
    \BR=\nilB_1\supsetneq\nilB_2\supsetneq\nilB_3\supsetneq\cdots .
\end{equation}
The first equality follows by restricting a translation on a compact
abelian Lie group to the orbit closure and using characters, or by
embedding a torus times a finite abelian group into a finite-dimensional
torus. This hierarchy concerns the return of a prescribed point.
For single open-set recurrence on minimal nilsystems the distinction
between steps disappears \cite[Theorem 4.1]{HKM}.

Here are the details for the strict inclusions. Recall that
$s$-fold recurrence tests
$U\cap T^{-n}U\cap\cdots\cap T^{-sn}U$. On the class of minimal
$s$-step nilsystems, $s$-fold open-set recurrence is equivalent to
pointwise recurrence, by Huang--Shao--Ye \cite{HSY} and
Host--Kra--Maass \cite[Theorem 5.2 and Corollary 5.3]{HKM}.
For $s\ge1$ set $k=s+1$, take an irrational $\alpha$, and put
\[
  D_k=\{n\ge1:\{n^k\alpha\}\in[1/4,3/4]\},
\]
where the inner braces denote fractional part.
Frantzikinakis, Lesigne and Wierdl \cite[Theorem 1.4]{FLW}
proved that $D_k$ is a set of $(k-1)$-fold measurable recurrence
but fails $k$-fold measurable recurrence. The positive assertion
implies $(k-1)$-fold open-set recurrence on every minimal system, since
each nonempty open set has positive measure under any invariant
probability. Hence $D_k\in\nilB_{k-1}$.

One can see $D_k\notin\nilB_k$ directly. Use the skew shift
from \cite[proof of Proposition 3.2]{FLW},
\[
 S(x_1,\ldots,x_k)=(x_1+\alpha,x_2+x_1,\ldots,x_k+x_{k-1})
                   \quad\text{on }\T^k .
\]
If $A$ is its linear part, this is translation by
$((\alpha,0,\ldots,0),1)$ on
$(\R^k\rtimes_A\Z)/(\Z^k\rtimes_A\Z)$. The quotient is identified
with the torus by using representatives with last group coordinate
zero. The group has class $k$, since successive commutators with
the integer generator apply $A-I$ to the vector subgroup, and
$(A-I)^k=0\ne(A-I)^{k-1}$. For a nonzero
integer character, the last nonzero coefficient, say at $j$, gives
a term of degree $j$ with irrational leading coefficient in its
phase along every orbit. Weyl's criterion gives minimality.

The coordinates of $S^n0$ are $\binom{n}{j}\alpha$ for $1\le j\le k$.
Since $n^k=\sum_{j=1}^k c_j\binom{n}{j}$ with $c_j\in\Z$
by finite differences, the character $\sum_j c_jx_j$ excludes
all $n\in D_k$ from returning the origin to a suitable neighborhood.
In fact, for the last coordinate of $S^{tn}x$ as a polynomial in $t$,
the $k$th forward difference is $n^k\alpha$ modulo one, independent
of $x$. A box of radius less than $2^{-k-2}$ about zero thus admits
no $k$-fold return along $D_k$, since the sum of the absolute values of the
difference coefficients is $2^k$. The failure occurs at the
next multiple-return order. The lower-order recurrence persists on
this higher-step system.

In particular $D_2$ is topologically recurrent and fails nil-Bohr
recurrence. Theorem~\ref{th:four} gives the reverse separation, even
for a strictly ergodic witness. Thus the nil-Bohr class
$\nilB_\infty$ and the class of topologically recurrent sets are
incomparable. The same argument works if, on the topological side,
we restrict attention to strictly ergodic systems. This is why the
nilpotency hierarchy \eqref{eq:nilchain} is displayed separately
from the one below.

\subsection{Distal rank and recurrence without a rank bound}

Let $\mathcal D_n$ denote the class of sets recurrent for every
minimal system of distal rank at most $n$.
Theorem~\ref{th:four} separates the first two terms of the chain
\[
                 \BR=\mathcal D_1\supsetneq\mathcal D_2
                    \supsetneq\mathcal D_3\supsetneq\cdots .
\]
Indeed a minimal equicontinuous system is a rotation on a compact
monothetic group. Its continuous characters separate points, and
finitely many test a given neighborhood of the identity.
The equality follows, since rotations on orbit closures in tori
are among these systems. For the remaining separations we can
require considerably more at the lower rank.

\heading{The time functions.}
We use the convention of Bergelson, H{\aa}land Knutson and
McCutcheon~\cite{BHKM}, also used by Zorin-Kranich
\cite[Definition 4.24]{ZK}. Let $\mathcal G_{\Z}$ be the smallest
ring of integer-valued functions on $\Z$ containing $\Z[t]$ and
closed under $(p_i)\mapsto\lfloor\sum_i a_i p_i\rfloor$ for
finite lists and real $a_i$. The \emph{admissible generalized
polynomials} form the smallest ideal $\mathcal A$ of this ring
containing $t$ and closed under
\[
 (p_i)\longmapsto\left\lfloor\theta+\sum_i a_i p_i\right\rfloor,
 \qquad p_i\in\mathcal A,\quad a_i\in\R,\quad 0<\theta<1 .
\]
For example $t\lfloor\alpha t\rfloor$ is admissible by the ideal property.
Applying the displayed rule then gives
$\lfloor 1/3+\beta t\lfloor\alpha t\rfloor\rfloor$.
The position of the constant inside the floor matters. When $\alpha$
is irrational, $\lfloor\alpha t\rfloor+\lfloor-\alpha t\rfloor=-1$
for every nonzero integer $t$, so even a two-cycle rules out
unrestricted generalized polynomials vanishing at the origin.
All ordinary polynomials in $\Z[t]$ vanishing at zero are admissible.

\heading{The measurable tests.}
We work with invertible probability-preserving transformations on
standard probability spaces. An ergodic system has \emph{measurable distal
rank at most $n$} if it can be obtained from the point by at most $n$
compact extensions. A compact extension has relatively discrete spectrum,
or equivalently in this setting a skew-product model with a compact
homogeneous fiber and invariant fiber law \cite[Lectures 11--12]{JK}.
Allowing countable ordinal towers with generated joins at limit
stages gives the usual class of ergodic distal systems. For a nonergodic
law the hypotheses below may be imposed on almost every ergodic component.
We justify passage between these tests and their topological counterparts
in Section~\ref{sec:statement}.

\begin{mainthm}[Successive distal ranks]\label{thm:main}
For each $n\ge1$ there exists a single set $D^{\rm dist}_n\subseteq\N$
with the following properties.
\begin{enumerate}
\item For every probability system $(Y,\nu,R)$ of measurable distal
rank at most $n$, every measurable $A$ with $\nu(A)>0$, and every
finite family $q_1,\ldots,q_k\in\mathcal A$, there are arbitrarily large
$t\in D^{\rm dist}_n$ for which
\[
 \nu\left(A\cap\bigcap_{i=1}^k R^{-q_i(t)}A\right)>0 .
\]
\item There is a strictly ergodic system $(X,T)$ of topological
distal rank exactly $n+1$ with a nonempty open set $U$ such that
$U\cap T^{-t}U=\varnothing$ for every $t\in D^{\rm dist}_n$.
\end{enumerate}
\end{mainthm}

Every invariant probability on a minimal system has full support.
Consequently part~(1) gives simultaneous open-set returns on
every minimal system of distal rank at most $n$. The witness in
part~(2) also has measurable rank exactly $n+1$ for its unique
invariant probability. For $n=1$, Theorem~\ref{th:four} gives
additional information about the number of translates needed for a cover.

The finite-rank proof has two parts. We construct a tower in which
a pair of moves at one level approximates a prescribed translation
one level higher. On the test system we must arrange that a \emph{single}
choice of parameter works at all the polynomial times.
Section~\ref{sec:induct} describes their simultaneous fiber motions
in a compact group. In that group we can select the pair of moves
by finite coloring. When we remove the rank bound, a cyclic group
of powers takes the place of the two graphs.

One can also ask what survives if a single set of parameters must
pass the tests at \emph{every} countable rank. Theorem~\ref{thm:main} gives no
common witness for a union of the resulting sets. We instead
arrange that the same homeomorphism is approximated by powers at
arbitrarily late times in each prescribed nil-Bohr neighborhood.
The tower to be climbed is now the one in the test system.
At a limit stage the measure of a multiple return on an earlier
factor may be very small. The proof uses conditional densities
so that this small return can still be lifted to the limit.

\roomforstatement
\begin{mainthm}[All distal systems]\label{th:distal}
There is a single set $S\subseteq\N$ with the following properties.
\begin{enumerate}
\item \textbf{Multiple admissible generalized polynomial measurable recurrence.}
For every distal probability system $(Y,\nu,R)$, every measurable
$A$ of positive measure and every finite family
$q_1,\ldots,q_k\in\mathcal A$, there are arbitrarily large $t\in S$ with
\[
 \nu\left(A\cap\bigcap_{i=1}^k R^{-q_i(t)}A\right)>0 .
\]
In particular, for each minimal distal system $(Y,R)$ and each
nonempty open $V\subseteq Y$, one has
$V\cap\bigcap_i R^{-q_i(t)}V\ne\varnothing$ for arbitrarily large $t\in S$.
\item \textbf{Multiple pointwise recurrence.}
For every minimal distal system $(Y,R)$, every $y\in Y$, every
neighborhood $V$ of $y$ and every $\ell\ge1$, there are arbitrarily
large $t\in S$ such that
\[
 R^t y,R^{2t}y,\ldots,R^{\ell t}y\in V.
\]
\end{enumerate}
Nevertheless a strictly ergodic system of zero topological entropy
has a nonempty open set with no self-return at any time in $S$.
\end{mainthm}

The witness can be taken uniformly rigid with weakly mixing invariant
probability. Part~(1) allows the returning point to vary.
In part~(2) the point is prescribed. No set, even $\N$, can satisfy
part~(2) with $t^2$ in place of $t$, as Proposition~\ref{prop:squarepoint}
shows. Section~\ref{sec:polynomial} also treats jointly intersective families
of ordinary polynomials with possibly nonzero constant terms.
The question whether one can detect every failure by a zero-entropy
minimal system is a different one. We formulate its bounded
configuration version as Conjecture~\ref{conj:entropy}.

\heading{Two ways to ask for a return.}
To see the distinction in the theorem, choose the two functions
$t$ and $t\lfloor\alpha t\rfloor$. Part~(1) supplies a positive-measure
set of starting points for which both iterates return to $A$.
Even for an open set, the successful starting points may depend
on the parameter. In part~(2) one can start with any specified
point of the space, including a point in a set of measure zero.
Taking products allows us to prescribe finitely many such points,
even in different distal systems. The restriction to linear multiples
on this side is essential.

\heading{The common obstruction.}
In the system constructed for Theorem~\ref{th:distal}, the times
of $S$ act nearly like a single step on a distinguished coordinate.
That step always moves the coordinate by a definite distance.
This supplies one open set avoided by \emph{every} time in $S$. At the
same time, for any finite list of rotations, powers approaching
this step can be chosen to approach the identity on the rotations.
It is this combination that lets us impose the same obstruction
while moving up a distal tower.

\clearpage

\subsection{The number of ergodic measures}

Let $\TR$ be the class of
topologically recurrent sets and $\TR_n$ the class obtained by testing
minimal systems with at most $n$ ergodic probabilities. Let
$\TR_{\rm fin}$ and $\TR_{\rm ctbl}$ use respectively finitely many
and at most countably many ergodic probabilities. Our hierarchy is
\begin{equation}\label{eq:chain}
\BR\supsetneq\TR_1\supsetneq\TR_2\supsetneq\cdots,\qquad
 \bigcap_{n\ge1}\TR_n=\TR_{\rm fin}
 \supsetneq\TR_{\rm ctbl}\supsetneq\TR .
\end{equation}
The first inclusion follows by testing minimal rotations (see
Section~\ref{sec:dictionary}) and is strict by Theorem~\ref{th:four}.
The others follow from the next theorem.

\begin{mainthm}[Prescribing the measure space of a witness]\label{main}
Let $\varnothing\ne\Prof\subseteq\bits^{\N}$ be closed. There exists
$R(\Prof)\subseteq\N$ with the following properties.
\begin{enumerate}
\item If a minimal system $(X,T)$ witnesses nonrecurrence of $R(\Prof)$,
then $|\Erg(X,T)|\ge|\Prof|$.
\item There is a minimal binary subshift $(Y,\sigma)$ with
$\Erg(Y,\sigma)$ homeomorphic to $\Prof$ such that $[1]\ne\varnothing$
and $[1]\cap\sigma^{-r}[1]=\varnothing$ for every $r\in R(\Prof)$.
\end{enumerate}
\end{mainthm}

In particular, let $p^{(0)}$ be the all-zero sequence and let $p^{(j)}$
for $j\ge1$ have its only $1$ in position $j$. We will use
\begin{align*}
 R_n&=R(\{p^{(0)},p^{(1)},\ldots,p^{(n)}\})&& (n\ge1),\\
 R_{\rm fin}&=R(\{p^{(j)}:j\ge0\}),&
 R_{\rm ctbl}&=R(\bits^\N).
\end{align*}
For $R_n$ the smallest possible number of ergodic measures of a witness
is exactly $n+1$. For $R_{\rm fin}$ that number is $\aleph_0$ and for
$R_{\rm ctbl}$ it is $2^{\aleph_0}$. The second parameter space is
compact precisely because we included the limit $p^{(0)}$.
Section~\ref{sec:examples} spells out the choices in the construction.

\begin{multipleconj}[Multiple returns below the measure threshold]\label{conj:multiple}
For every nonempty closed $\Prof\subseteq\bits^\N$ there exists
a set $R\subseteq\N$ satisfying both of the following conditions.
\begin{enumerate}
\item If $(X,T)$ is minimal and $|\Erg(X,T)|<|\Prof|$, then for
every nonempty open $U\subseteq X$ and every finite family
$q_1,\ldots,q_k\in\mathcal A$ there are arbitrarily large $r\in R$ with
\[
 U\cap\bigcap_{i=1}^k T^{-q_i(r)}U\ne\varnothing .
\]
\item There is a minimal binary subshift $(Y,\sigma)$ with
$\Erg(Y,\sigma)$ homeomorphic to $\Prof$ such that $[1]\ne\varnothing$
and $[1]\cap\sigma^{-r}[1]=\varnothing$ for every $r\in R$.
\end{enumerate}
\end{multipleconj}

Only the first part of Theorem~\ref{main} is strengthened here.
The conjecture allows a new choice of $R$. Taking $|\Prof|=n+1$ would
give simultaneous open-set returns in every minimal system with
at most $n$ ergodic probabilities, while even a single linear
return could fail with $n+1$. For $|\Prof|=1$ the first condition is vacuous.

This is more than a realization result for measure spaces.
Downarowicz \cite{Down} showed that metrizable Choquet simplexes can
be realized as the invariant-measure simplexes of minimal systems.
For the simplex of probabilities on $\Prof$, the extreme points are
the point masses and form a copy of $\Prof$. Such a realization
by itself says nothing about the number of ergodic measures needed
to witness nonrecurrence for a given set of integers. It is the
combination of the universal lower bound and its attainment that
matters in Theorem~\ref{main}. We do not assert that \emph{every}
witness contains a homeomorphic copy of $\Prof$ in its ergodic boundary.

\section{Rotations, colors and return times}\label{sec:dictionary}

\subsection{Why Bohr recurrence is the first test}

For $\alpha\in\T^d$, translation by $\alpha$ on
$K=\overline{\Z\alpha}$ is minimal. Its only invariant probability
is Haar measure: invariance under the dense subgroup gives
invariance under all translations by continuity. A return of
$K\cap\{x:\|x\|_\infty<\eps/2\}$ requires $\|n\alpha\|_\infty<\eps$.
This proves $\TR_1\subseteq\BR$. Conversely, a sufficiently small
translation returns any given nonempty relatively open set in $K$.
Thus $\BR$ is exactly the class tested by these minimal rotations.

One gets the same class by using all minimal equicontinuous systems.
Indeed the uniform closure of the iterates of a minimal
equicontinuous homeomorphism is a compact abelian group of
homeomorphisms (apply Arzel\`a--Ascoli to maps and inverses).
Evaluation at a point identifies the system with translation on a
quotient by its stabilizer. Characters separate points on a compact
abelian group, so finitely many character conditions suffice to
place a group element in a prescribed identity neighborhood: cover the
compact complement by sets on which a character is bounded away from
one. Evaluating these characters at the translating element gives the
finite list of frequencies. This explains why the word \emph{finite}
in the definition of $\bohr(\alpha,\eps)$ does not bound the complexity
of the compact rotation being tested.

\subsection{The dictionary and its quantitative limitation}

A set $A\subseteq\Z$ is \emph{syndetic} if $A+F=\Z$ for some finite
$F\subset\Z$, equivalently if its gaps are bounded. For $R\subseteq\N$
let $\Gamma(R)$ have vertex set $\Z$ and an edge between distinct
$x,y$ if $|x-y|\in R$. Put $\chi(R)=\chi(\Gamma(R))$. A set is
\emph{chromatically recurrent} if every finite coloring of $\Z$
has a monochromatic edge. We recall the correspondence of
\cite[\S2]{Kat} and \cite[Theorem 2.3]{HKM}.

\begin{proposition}\label{prop:equiv}
The following are equivalent for $R\subseteq\N$.
\begin{enumerate}
\item $R$ is topologically recurrent.
\item $R\cap(A-A)\ne\varnothing$ for every syndetic $A\subseteq\Z$.
\item $\chi(R)=\infty$.
\end{enumerate}
\end{proposition}
\begin{proof}
A nonreturn for $U$ in a minimal system gives, for any $x$,
$A=\{n:T^nx\in U\}$. This set is syndetic by compactness applied
to the cover by all translates of $U$, and its differences miss $R$.
Conversely suppose $A+F=\Z$ and $(A-A)\cap R=\varnothing$.
Every point of the orbit closure of $\ind_A\in\bits^\Z$ has a $1$
in the positions $-F$, and no point has two ones at distance in $R$.
These conditions pass to limits because each individual test is
clopen. Restrict to a nonempty minimal subsystem. The cylinder $[1]$
is nonempty, has no return in $R$, and its $|F|$ indicated translates
cover.

Such an $A$ also supplies a proper coloring: give $n$ a color
$f\in F$ with $n-f\in A$. Conversely, from any proper finite
coloring take a minimal subsystem of its shift orbit closure. All
its points remain proper. A nonempty one-letter cylinder cannot
return in $R$. This proves the equivalences.
\end{proof}

It follows by taking complements that the assertion $\BR=\TR$
is equivalent to each of the following:
\begin{itemize}
\item For every syndetic $A$, $A-A$ contains a Bohr neighborhood of zero.
\item For every finite coloring $c$, the union of the difference
sets of its color classes contains a Bohr neighborhood of zero.
\end{itemize}
Indeed the positive complement of a symmetric set containing zero but
no such neighborhood is Bohr recurrent. For the other direction, a
finite coloring by cells of a partition of $\T^d$ of diameter $<\eps$,
applied to $x\alpha$, has all monochromatic differences in
$\bohr(\alpha,\eps)$.

For fixed $q$, a proper $q$-coloring is equivalent to a cover of
some minimal system by $q$ open sets none of which returns: use the
one-letter cylinders, or color an orbit by an index of a set containing
each orbit point. The latter procedure works even without minimality.
A cover by $q$ translates of \emph{one} nonreturning open set suffices
for such a coloring. But passing from a coloring to a nonempty
one-letter cylinder only guarantees a \emph{finite} translate cover
of that cylinder; it gives no bound of $q$ by this argument. Nor does
taking a minimal subset confer unique ergodicity. Both difficulties
are relevant to Theorem~\ref{th:four}.

\subsection{Coding with a bound on the number of measures}
\label{sub:code}
We record two elementary facts to be used repeatedly. A factor map
between compact metric systems carries ergodic measures to ergodic
measures and every ergodic measure on the factor lifts to an ergodic
one. To prove the latter assertion, lift the probability first without
invariance: the compact image of the space of probabilities contains
all finitely supported probabilities. Average translates of a lift
and pass to a weak limit. The ergodic decomposition of the resulting
invariant lift projects almost surely to the specified law by extremality.
We use the usual ergodic decomposition theorem and the identification
of ergodic probabilities with extreme points; see \cite{Walters,EW}.

\begin{lemma}[Coding a nonreturn]\label{lem:code}
Suppose $U$ witnesses nonrecurrence in a minimal $(X,T)$ with
at most countably many ergodic probabilities. Then a minimal binary
subshift with no more ergodic probabilities than $X$ witnesses the
same nonrecurrence at $[1]$. If $\partial U$ is null for every
invariant probability we may use $U$ itself, preserving any specified
finite translate cover.
\end{lemma}
\begin{proof}
Unless the boundary hypothesis is already satisfied, choose a nonempty
ball $V$ with closure in $U$ whose boundary has measure zero for
every ergodic law. This is possible since concentric spheres are
disjoint and there are just countably many laws to check. Otherwise
take $V=U$. The nullity for all invariant laws follows by decomposition.

Over $X_0=X\setminus\bigcup_{i\in\Z}T^{-i}\partial V$, take the graph
of the itinerary $x\mapsto(\ind_V(T^ix))_{i\in\Z}$ and then its
closure in $X\times\bits^\Z$. The set $X_0$ is invariant, conull
for every invariant law and dense since invariant probabilities have
full support by minimality. The projection has a singleton fiber
over every point of $X_0$ by continuity of each coordinate there.
Every minimal subsystem of this closure projects onto $X$, so contains
all those singleton fibers and hence their closure. Thus the graph
closure is minimal. Invariant lifts of each invariant law are unique,
being concentrated on these fibers. The binary factor has the desired
bound by the lifting observation. The forbidden pairs and each finite
translate cover are closed conditions on names. Finally, $X_0$ meets
$V$, so the one-cylinder is nonempty.
\end{proof}

This also proves that, for $n\ge1$, testing membership in $\TR_n$
can be restricted to binary minimal subshifts with at most $n$
ergodic measures and the test set $[1]$. The same is true of
$\TR_{\rm fin}$ and $\TR_{\rm ctbl}$. Without a bound the analogous
assertion follows directly from Proposition~\ref{prop:equiv}.

\paragraph{Why minimality is part of the question.}
A continuous minimal map is onto. Passing to its natural extension
does not change the measure count: a finite block of past coordinates
is determined by its earliest coordinate, so invariant probabilities
correspond affinely and bijectively. The extension is minimal since
a nonempty open cylinder contains a nonempty open condition on the
earliest coordinate alone. Nonreturn lifts by taking inverse images.
Thus the same tests result if continuous minimal maps are allowed.
The conclusion for a bounded number of measures extends also to
systems with dense minimal points, by restricting to a minimal orbit
closure meeting the open set. It cannot extend to arbitrary systems
with that measure bound: the one-point compactification of $\Z$ with
translation fixing infinity has a unique invariant probability and a
wandering open singleton.

\section{The history of the question}\label{sec:history}

Two routes lead to the question. One begins with the shape of
difference sets and asks how much of a neighborhood of zero must
be present. The other begins with a distance graph of finite chromatic
number and asks whether rotations already explain why it can be
colored. The two routes meet in Proposition~\ref{prop:equiv}.
For an extensive account of the earlier literature, on which we draw
particularly for chronology, see Glasscock, Koutsogiannis and Richter
\cite[\S1.2]{GKR}. See also \cite[\S1]{GriK} and \cite[\S1]{Alw}.

\subsection{From almost periods to an exceptional set}

Steinhaus's theorem \cite{Ste} says that for a measurable subset of
$\R$ of positive Lebesgue measure, the difference set contains an
interval about zero. For $\Z$ the ordinary topology would make the
parallel assertion empty. Bohr's theory of almost periodic functions
suggests a different notion of closeness. If
$f(x)=\sum_{j=1}^d a_j e^{2\pi i x\alpha_j}$, then
\[
 \sup_{x\in\Z}|f(x+n)-f(x)|
 \le 2\pi\sum_{j=1}^d|a_j|\|n\alpha_j\|_\T .
\]
Thus a basic Bohr neighborhood consists of simultaneous approximate
periods, and uniform approximation carries the observation to almost
periodic functions. The analogy with Steinhaus is a motivation, not a
proof: a syndetic subset of the discrete group need not be a set of
positive Haar measure inside its compactification.

In 1939 Bogolyubov \cite{Bog} proved, in the course of work on
almost periods, that positive upper asymptotic density of $A\subseteq
\Z$ forces a Bohr neighborhood of zero in
\[
              (A-A)-(A-A)=A+A-A-A .
\]
Can one omit the second subtraction? F\o lner's work on almost
periodicity on abelian groups \cite{Fol49} led to a particularly
close approximation. In the discrete case the relevant quantity is
upper Banach density
\[
 d^*(A)=\limsup_{N\to\infty}\sup_{a\in\Z}
             \frac{|A\cap\{a+1,\ldots,a+N\}|}{N}.
\]
F\o lner \cite[Theorem 3]{Fol54a} proved the following
conclusion in particular for syndetic sets; his note \cite{Fol54b}
extends the hypothesis to positive upper Banach density. We give
a short proof in current language to indicate exactly what the
exceptional set costs.

\begin{proposition}[F\o lner]\label{prop:Folner}
If $d^*(A)>0$, there is a basic Bohr neighborhood $B$ of zero for
which $d^*(B\setminus(A-A))=0$.
\end{proposition}
\begin{proof}
Take intervals of lengths tending to infinity on which the densities
approach $d^*(A)$ and pass to a weak limit $\mu$ of the averages of
point masses along the corresponding shifts of $\ind_A$. This is
an invariant probability on the orbit closure, with
$\delta=\mu([1])=d^*(A)>0$. For $f=\ind_{[1]}$ the spectral theorem
gives a finite positive measure $\sigma$ on $\T$ with
\[
 c(n)=\int f\cdot f\circ T^n\,d\mu
     =\int e^{2\pi in t}\,d\sigma(t),\qquad
 \sigma(\{0\})=\|\EE(f\mid\mathcal I)\|_2^2\ge\delta^2 ,
\]
where $\mathcal I$ is the invariant $\sigma$-algebra.
If $c(n)>0$, a pair of $1$'s at displacement $n$ occurs in a
limit point, hence already in a translate of $\ind_A$.

Write $\sigma=\sigma_{\rm at}+\sigma_{\rm c}$ for its atomic and
continuous parts. Choose finitely many atoms including zero, leaving
atomic mass $<\delta^2/8$ outside this list. On a small simultaneous
Bohr neighborhood $B$ the real parts of their phases exceed $3/4$,
giving $\Re\widehat{\sigma_{\rm at}}(n)>\delta^2/2$. On the other
hand,
\begin{align*}
 \sup_a\frac1N\sum_{n=a+1}^{a+N}|\widehat{\sigma_{\rm c}}(n)|^2
 &\le\iint
 \left|\frac1N\sum_{n=1}^Ne^{2\pi in(t-u)}\right|
                    \,d\sigma_{\rm c}(t)d\sigma_{\rm c}(u)
 \longrightarrow0 .
\end{align*}
The starting point contributes only a phase before the absolute value.
The integrand is bounded by one, and the diagonal is null. Thus
$\{n:|\widehat{\sigma_{\rm c}}(n)|\ge\delta^2/2\}$ has zero upper
Banach density, and all remaining $n\in B$ have $c(n)>0$.
\end{proof}

Here is why passing to the second difference removes the exception.
Write $B=\bohr(\alpha,\eps)$ and $B'=\bohr(\alpha,\eps/2)$.
The set $B'$ is syndetic by minimality on $\overline{\Z\alpha}$.
For $t\in B'$, both $B'$ and $B'+t$ are contained in $B$. Delete
from $B'$ the exceptional set and its translate by $-t$.
Their union still has zero upper Banach density, so some $b$ remains.
Both $b$ and $b+t$ belong to $A-A$. Thus $B'\subseteq(A-A)-(A-A)$.
No analogous argument puts $t$ itself into $A-A$.

\subsection{The syndetic question and its positive-density relative}

Veech \cite[Theorem 4.1]{Vee} in 1968 recovered the syndetic
conclusion for discrete abelian groups in studying the equicontinuous
structure relation of a minimal system. The use of upper density
defined through invariant means leads to the same exceptional-set
notion on $\Z$; see \cite{Peres,GKR}. The connection with dynamics
is particularly direct: a syndetic set of hitting times for an open
set is exactly what one encounters before taking differences in
Proposition~\ref{prop:equiv}.

Landstad \cite[p.~214]{Lan} in 1971 asked about reducing the number
of factors needed for a symmetric relatively dense identity
neighborhood in an amenable group to have a power that is a Bohr
neighborhood. For a symmetric set $V$ in a discrete abelian group,
$V+V=V-V$. This places the syndetic question in a larger program;
it is not the same as formulating the question for all minimal
$\Z$-systems. Ellis and Keynes \cite{EK} and McMahon \cite{McM}
connected equicontinuous factors and related sumsets. One can obtain
a Bohr neighborhood in $A-A+A-a$ for suitable $a\in A$ when $A$ is
syndetic. Retaining a third copy of $A$ makes the conclusion quite
different from one about $A-A$ alone.

The chronology matters here. Ruzsa's 1982 seminar article
\cite[p.~18.08]{Ruz82} credits a communication from Flor for the
positive-density question; see \cite[\S1.2]{GKR}. For the
history of Ruzsa's question with the distinct hypothesis of
\emph{bounded gaps}, see \cite[\S1.2]{GKR} and \cite[\S1]{GriK}.
The two hypotheses lead to two different problems. To see why the
history of one does not settle the other, call $D\subseteq\N$
\emph{measurably recurrent} if in every probability-preserving system
each positive-measure event meets some $D$-translate in positive
measure. The correspondence principle \cite[Chapter 3]{Fur} identifies
this with meeting $A-A$ whenever $d^*(A)>0$. The forward implication
uses the orbit measure in Proposition~\ref{prop:Folner}. In the
other direction one can take a generic time average for the event
with positive limit, avoiding the countably many translates of all
null intersections. Syndetic sets have positive upper Banach density,
but the converse fails.

Thus the result of K\v{r}\'{\i}\v{z} \cite{Kriz}, answering a
question of Bergelson, separates these two hypotheses as sharply
as the elementary $1/2$ bound allows. The independent set cannot
be syndetic by Proposition~\ref{prop:equiv}. Its difference set
does not contain a Bohr neighborhood of \emph{zero}, since the
forbidden distances are topologically recurrent and hence Bohr
recurrent. McCutcheon \cite{McC} made the dynamical interpretation
explicit; see Section~\ref{sec:half}. For other approaches and
extensions see Hegyv\'ari and Ruzsa \cite{HR}
and Griesmer \cite{Gri25}. Griesmer's Bohr-dense obstruction
\cite{Gri21} excludes neighborhoods of \emph{all} centers. For
recent work on chromatic thresholds and recurrence see \cite{LWYZ}.

For syndetic $A$, Goswami and Nagar \cite[Theorem~3.9]{GNBohr} show
that the closure of $A-A$ in the Bohr compactification $b\Z$ contains
a symmetric open neighborhood of zero. Katznelson's question asks
whether $A-A$ \emph{itself} contains a Bohr neighborhood of zero.

Two other positive directions illustrate the distinction. Bergelson,
Furstenberg and Weiss \cite{BFW} proved that the sum of two sets of
positive upper Banach density contains the intersection of a translated
Bohr neighborhood with a thick set (a set containing arbitrarily long
intervals). See also \cite{Gri12}. Bergelson and Ruzsa \cite{BR}
showed that for nonzero integers $a,b,c$ with $a+b+c=0$ and $A$
of positive upper asymptotic density, $aA+bA+cA$ contains a Bohr
neighborhood of zero. For uniform results on triple products see
\cite{BjG}. In the first direction one still has holes; in the
second, the third summand is essential to the formulation.

\subsection{How a question of Erd\H os led to the graph formulation}

Katznelson \cite{Kat} recounts that in 1987 Erd\H os asked him
whether the integers could be finitely colored avoiding all distances
from a lacunary sequence. Here $\lambda_{j+1}/\lambda_j\ge\rho>1$.
Katznelson answered affirmatively then; see also Weiss
\cite[Chapter 5]{Weiss}. The proof published in 2001 is instructive
because it gives more: there exist $\alpha\in\T$ and $\eta>0$ such
that $\|\lambda_j\alpha\|_\T>\eta$ for every $j$. A partition into
arcs of diameter $<\eta$ now gives the coloring. For related bounds
see \cite{RTV,PS}. The natural converse asks whether there is
\emph{always} such an explanation for a finite coloring, provided
one is allowed finitely many rotations instead of just one.

There was also a topological group approach. In 1998 Glasner
\cite{Gla} gave a sufficient condition for a negative answer: a
monothetic Polish group with no nontrivial continuous characters
acting continuously on a compact space without a global fixed point.
Here monothetic means having a dense cyclic subgroup. This viewpoint
compares the information detected by characters with that detected
by all compact actions.

In \cite[\S2]{Kat} Katznelson set out the recurrence dictionary.
He distinguished the classes obtained by testing $d$ frequencies for
all accuracies: the classes get strictly smaller as $d$ increases
(\S2.4; see also \cite{GR}). In \S3 he showed how to combine
arbitrarily many finite $k$-colorable distance sets at suitably
separated scales, using $k^2$ colors. The second copy of the coloring
in his proof handles carries in a mixed-radix expansion. We shall
likewise need to control carries, but also to control the invariant
laws of the coloring. In \S4 he asked whether Bohr and topological
recurrence coincide, and reformulated a negative answer as boundedness
of certain chromatic numbers. We give the precise values in
Corollary~\ref{cor:katz}. Boshernitzan and Glasner \cite[Problem (A)]{BG}
placed the question alongside recurrence for individual points.

\subsection{How far the positive results go}

A useful refinement asks whether the answer is positive for a
specified family of systems. Host, Kra and Maass \cite[Theorem 4.1
and Proposition 3.8]{HKM} established the implication for minimal
nilsystems and their proximal extensions. In a minimal nilsystem one
can even test recurrence on its maximal equicontinuous factor.
Glasscock, Koutsogiannis and Richter \cite[Theorem A]{GKR} proved
the implication for towers of the form
\[
 (x,t_1,\ldots,t_d)\longmapsto
 (Tx,t_1+h_1(x),t_2+h_2(t_1),\ldots,t_d+h_d(t_{d-1}))
\]
over an equicontinuous base, with circle coordinates and continuous
circle-valued increments. The dependence on the preceding coordinate
is part of this statement. See also Donoso, Hern\'andez and Maass
\cite{DHM} for a higher-rank result on Weyl systems. These theorems
do not say that unique ergodicity alone will do.

There is a dual line of work restricting the set of distances.
For example, Griesmer \cite[Proposition 2.3]{GriK} proved the
implication for sets inside $E-E$ for an $I_0$ set $E$, that is,
a set on which every bounded complex function extends to an almost
periodic function on the group. The hypothesis has a simple force:
one can approximately interpolate the values of a finite coloring on
$E$ by a trigonometric polynomial, and small changes in all its
phases cannot connect two different colors on $E$. His
Proposition~3.3 also gives a reduction to a special difference
configuration in a free abelian group of countable rank. Such results
made the search for a counterexample quite restrictive.

A related question of Richter tests whether, for some starting
point, an entire orbit sampled at the prescribed times is dense.
Guo, Qiu, Xu and Ye \cite{GQXY} connect this question and
Katznelson's with scattering: a distinction between transitivity
of products with all minimal systems and transitivity of products
with all minimal equicontinuous systems would give negative answers
to both. This is a sufficient condition, not the direction used here.
For the sampling problem there is now a negative answer on Hexagon
\cite{GuoHex}. Every Bohr-dense set of integers has a Bohr-dense
subset along which the powers of an infinite minimal weakly mixing
system converge uniformly to the identity. On a minimal rotation
the selected times sample every orbit densely, whereas on the
latter system the selected orbit of each point has nowhere dense
closure. This is a different obstruction from missing an open-set
self-return: uniform convergence to the identity itself supplies
such returns.

\subsection{Multiple recurrence and the return to pairs}

There is a different hierarchy in which one asks for
$x,x+n,\ldots,x+\ell n$ of the same color rather than for pairs,
and nil-Bohr neighborhoods take the role of Bohr neighborhoods;
see Huang, Shao and Ye \cite{HSY}. In the case of three-term
progressions Alweiss \cite[Theorem 1.14]{Alw} obtained a negative
answer: recurrence against nil-Bohr tests need not force such a
progression in every finite coloring. See also Green \cite{Green}.
Alweiss and Farhangi \cite{AF} gave a $2$-large set that is not
$3$-large, where $r$-large means forcing arbitrarily long monochromatic
arithmetic progressions with step in the set in every $r$-coloring.
The quantifiers matter: avoiding a monochromatic triple says nothing
by itself about avoiding all monochromatic pairs at those same
distances. Alweiss \cite[Conjectures 3.1 and 3.2]{Alw} predicted a
negative answer for pairs.

For pairs the first sharp restriction is local. In a three-coloring
the entire set of forbidden shifts can be detected by a single
character with a uniform margin \cite[Proposition~2]{four}.
The historical account in \cite[\S2]{four} also credits Bryna Kra
with obtaining the three-color conclusion via AI. For the winding
number background see Krebs and Sankar
\cite[Definition~3.5 and Proposition~3.6]{KS}. With four colors,
a square $x,x+s,x+s+t,x+t$ can already visit four distinct colors,
and the argument no longer applies.

Two AI-generated preprints dated 12 December 2026, both listing Ryan
Alweiss as submitting contributor, changed the situation for arbitrary
colorings. The first \cite[Theorem 1]{finite} gives a Bohr recurrent
distance set with a proper coloring by at most $48^2=2304$ colors.
The bound is independent of the number and accuracy of the Bohr tests.
The second \cite[Theorem 1]{four} achieves exactly four colors, even
with distance $1$ included. It assigns colors \emph{after} combining
the finite data by continuous maps. For the origin of the equivariant
map idea in a suggestion of Alweiss based on Raanes \cite{Raanes},
see the attribution in \cite[\S1.2]{four}. No graph product theorem
from \cite{Raanes} is needed here; see the caution in
\cite[\S3.1, footnote 2]{Zeiss}.

\subsection{What has to be added for the present questions}

The main difficulty in Theorem~\ref{th:four} is to use a single
family of forbidden steps for all nilpotency classes. The original
finite cyclic construction \cite[Proposition 4]{four} tests linear
characters; that conclusion alone gives no control of a quadratic
phase. Instead we work on a connected torus of auxiliary rotations.
An orbit closure in the product with a nilsystem leaves a real
subspace of available shifts whose codimension is at most the
dimension of the nilmanifold. The new torus lemma makes a prescribed
spherical rotation available on every such subspace. Only after the
integer steps have been selected do we return to a periodic model.

A coloring with a finite alphabet is a point of a compact shift
space. Passing to a minimal subsystem can make a color syndetic, but
it gives neither a specified gap bound nor a bound on the number of
ergodic measures. In Theorem~\ref{th:four} a central translation
in a connected compact group accounts for the forbidden steps,
while additional slowly varying coordinates force the invariant
law to be Haar on each fiber. We design a continuous sphere-valued
map on this group which almost reverses under the central
translation. We then sample four caps in order.
The translates are a feature of this last operation, not of the
chromatic number alone.

For Theorem~\ref{main} there is an additional difficulty. Realizing a
particular invariant-measure simplex does not prevent the same
distances from being avoided in an unrelated, uniquely ergodic system.
We must be able to read evidence for many different measures
\emph{inside any system} in which the distances fail. We do this
first, before constructing a system with exactly the prescribed
measures. This order separates the universal obstruction from the
more involved existence proof.

\section{The three-color input and the finite questions}\label{sec:three}

We use Proposition~\ref{th:three} as a cited result, not as part of the
new argument. To identify the input precisely,
\cite[Proposition 2]{four} treats a circle-valued coloring whose
increments at the forbidden steps have distance at least
$\sigma$ from zero, for $1/4<\sigma\le1/2$. It gives one character
with the same lower bound on all those steps. The ordinary three colors
are $0,1/3,2/3$; the forbidden steps are all shifts with no equal-colored
pair. This is exactly the case $\sigma=1/3$.

For a cover $U_0,U_1,U_2$ choose a point $x$ and give $j$ any index
$i$ with $T^jx\in U_i$. An equal-colored pair at distance $r$ gives
$U_i\cap T^{-r}U_i\ne\varnothing$. If $U_i=T^{-a_i}U$, applying
$T^{a_i}$ gives the return of $U$. There is no requirement on
$a_0,a_1,a_2$. The conclusion for covers is that \emph{some} member
returns; it does not require every member to return.

\subsection{Two chromatic numbers of Katznelson}

In the notation of \cite[\S4]{Kat}, write $\widetilde\chi(d)$ for
the least chromatic number of a distance set meeting
$\bohr(\alpha,\eps)$ for every $\alpha\in\T^d$ and \emph{every}
$\eps>0$. Write $\chi^*(d)$ for the least chromatic number of a
\emph{finite} distance set meeting $\bohr(\alpha,1/d)$ for every
$\alpha\in\T^d$. As in the simultaneous test of \cite[\S2]{Kat}, we
use the maximum norm and a strict inequality. We state the values to
clarify the relation between the asymptotic question and four colors.

\begin{cor}\label{cor:katz}
For every $d\ge1$,
\[
 \widetilde\chi(d)=4,\qquad \chi^*(d)=\min(d+1,4).
\]
\end{cor}
\begin{proof}
Take the four-color example of \cite[Theorem 1]{four}, or use
Theorem~\ref{th:four} below. This gives the upper bound four in the
first problem. For the second take a finite subcover of $\T^d$ by
the open sets $\{\alpha:\|r\alpha\|_\infty<1/d\}$ as $r$ runs through
that example. Proposition~\ref{th:three}, using one frequency and
padding by zeros, gives both lower bounds of four whenever the tests
include accuracy $1/3$ or better.

For $d=1$ in the finite problem any single distance works and an
edge needs two colors. For $d=2$ take $\{1,2,4\}$, properly colored
by residues modulo three. Each single coordinate can rule out at most
one of these distances: once $r\alpha=1/2$ in $\T$, doubling gives
zero. Two coordinates cannot rule out all three. Conversely, if a
nonempty distance set $D$ admits a proper two-coloring, every
translation by $\pm r$ for $r\in D$ interchanges the two colors.
On the subgroup $g\Z$ generated by $D$ the effect on colors is
therefore a well-defined homomorphism to $\Z/2\Z$: two words with the
same sum have the same effect. It is nonzero, so $r/g$ is odd for
all $r\in D$. The frequency $1/(2g)$ rules out every such $r$ at
the strict accuracy $1/2$.
\end{proof}

\addtocontents{toc}{\protect\tocgroup{Theorem A. Nil-Bohr recurrence and four translates}}
\section{The freedom left by a nilsystem}\label{sec:nil}

A torus $B$ will be written additively, with quotient map
$\pi_B:\R^b\to B$; its circle factors need not have circumference
one. We call $\theta\in B$ a generator if $\Z\theta$ is dense. Such
generators are dense: the nongenerators lie in the countable union
of the kernels of nonzero characters. Every positive multiple of a
generator is again a generator, since multiplication by a positive
integer maps $B$ onto $B$.

\begin{lemma}[Free directions at a return]\label{vertical}
Let $Y=G/\Gamma$, $S$ and $y$ be as above, and put $d=\dim Y$.
For a generator $\theta$ of a $b$-dimensional torus $B$, there is a
linear subspace $L\le\R^b$ of codimension at most $d$ such that
\[
  \{y\}\times\pi_B(L)
    \ \subseteq\ \overline{\{(S^n y,n\theta):n\ge n_0\}}
       \quad\text{for every }n_0\in\N .
\]
\end{lemma}
\begin{proof}
Apply the linear orbit theorem for niltranslations
\cite[\S1.4]{Leibman} to the translation by $(a,\theta)$
on $(G\times B)/(\Gamma\times\{0\})$. Its two-sided orbit
closure is $E(y,0)$ for a closed subgroup $E\le G\times B$.
The orbit is well distributed there with respect to the invariant
probability of full support. In particular, positive tails have
the same closure: apply well distribution along $[1,N]$ to a
nonnegative continuous function supported in a prescribed relative
open set and positive somewhere on it.

The projection of $E$ onto $B$ is surjective. Indeed the compact
orbit closure projects onto $B$ and its projection is precisely the
image of $E$. The differential of the projection is consequently
onto. To see this even for disconnected $E$, the identity component
has image $\pi_B(V)$ where $V$ is the differential image. If
$\dim V<b$, this image has Haar measure zero, as one sees by
covering $V$ by bounded balls. Countably many cosets of it cannot
cover $B$.

Write $\mathfrak e$ for the Lie algebra of $E$. We have
$\dim\mathfrak e\ge b$. The projection of $\mathfrak e$ onto the
Lie algebra of $G$ has rank at most $\dim G=d$, the last equality
using discreteness of $\Gamma$. Hence
\[
    L=\{v\in\R^b:(0,v)\in\mathfrak e\}
       \quad\text{has dimension at least } b-d.
\]
Exponentiating gives $(1,\pi_B(v))\in E$ for $v\in L$, which
proves the inclusion.
\end{proof}

The projection onto $B$ need not have an independent product law
with the nilsystem. For example a circle rotation can occur in both
coordinates. The lemma says that at most $d$ real directions can be
lost. Crucially, it deals with a return to $y$ itself, not merely with
return to the maximal torus factor of $Y$.

\subsection{A countable family of compact parameter spaces}

The orbit lemma concerns one translation at a time. We need a
\emph{finite} set of times at each stage. Approximating a translation
by a member of a countable dense set would not be sufficient: the
accuracy needed for the approximation depends on the return time.
Here is the precise compactness substitute.

\begin{lemma}[A list of tests]\label{catalogue}
There is a sequence of data
\[
   (q_j,Y_j=G_j/\Gamma_j,o_j,d_j,K_j,a_j,\eta_j),\qquad j\ge1,
\]
where $q_j\in\N$, $o_j=\Gamma_j$, $d_j$ is a compatible metric,
$K_j$ is a nonempty compact parameter space,
$a_j:K_j\to G_j$ is continuous, and $\eta_j>0$.
For every nilsystem test $N$ there are $j$ and $u\in K_j$ with
\begin{equation}\label{enough}
   \{q_j t:t\in\N,\ d_j(a_j(u)^t o_j,o_j)<\eta_j\}\subseteq N .
\end{equation}
Each item can be required to occur infinitely often.
\end{lemma}
\begin{proof}
Conjugate the translation so that the base point is $o=\Gamma$:
for $y=b\Gamma$ use $b^{-1}ab$ and $b^{-1}V$. Let $G^0$ be the
identity component. Its orbits on $Y$ are connected open sets and
hence exactly the connected components, of which there are finitely
many. Some power $a^q$ preserves the component of $o$. Write
\[
   a^q=u_0\gamma,\qquad u_0\in G^0,\qquad \gamma\in\Gamma .
\]
On $G^0/(\Gamma\cap G^0)$ the resulting transformation is
left translation by $u_0$ after the lattice-preserving automorphism
$h\mapsto\gamma h\gamma^{-1}$. Dropping this automorphism would
in general give an incorrect reduction.

Let $\rho:H\to G^0$ be the universal covering group and put
$\Lambda=\rho^{-1}(\Gamma\cap G^0)$. Then $H$ is simply connected
nilpotent, $\Lambda$ is a lattice and $H/\Lambda$ identifies with
that component. The automorphism lifts uniquely to a group
automorphism $\phi$ of $H$ preserving $\Lambda$. The based map
to consider on $H/\Lambda$ is therefore
\begin{equation}\label{aff}
 A_u(h\Lambda)=u\phi(h)\Lambda,\qquad \rho(u)=u_0 .
\end{equation}

There are only countably many isomorphism types of triples
$(H,\Lambda,\phi)$ of this kind. We include a justification.
A simply connected nilpotent Lie group admits exponential coordinates,
in which multiplication is a polynomial by the finite
Baker--Campbell--Hausdorff formula. We claim that there are also
polynomial coordinates with polynomial inverse in which $\Lambda$
is precisely $\Z^{\dim H}$. This is the elementary lattice-coordinate
part of Mal'cev theory.

Indeed, if $\dim H>0$ then $\Lambda$ is nontrivial, since $H$ is
diffeomorphic to a positive-dimensional Euclidean space. The Lie
subalgebra generated by $\log\Lambda$ is all of $\mathfrak h$.
Otherwise there is a codimension-one ideal containing it. To see
this, enlarge a proper subalgebra to a maximal proper subalgebra
$\mathfrak m$ and take the last term of the lower central series
not contained in $\mathfrak m$. Any vector in that term outside
$\mathfrak m$ normalizes $\mathfrak m$, so adjoining its span
gives all of $\mathfrak h$ and makes $\mathfrak m$ an ideal of
codimension one. The associated homomorphism $H\to\R$ would then
vanish on $\Lambda$, contradicting compactness of $H/\Lambda$.

Take a nonidentity element in the center of the nilpotent group
$\Lambda$. Its adjoint action fixes $\log\Lambda$ and thus all of
$\mathfrak h$. It therefore lies in the center of $H$ and generates
a central real line $C$ after taking real powers. Choose the
generator $\exp X$ of the infinite cyclic group $C\cap\Lambda$.
In $H/C$ the image of $\Lambda$ is still a lattice: cocompactness
is immediate, and lifts of a sequence tending to the identity in the
quotient can be brought into a fixed compact set by multiplying by
powers of $\exp X$. Discreteness of $\Lambda$ then gives discreteness
downstairs.

Induct on the dimension, starting at the trivial group. Use the
coordinates already obtained on $H/C$, which are ordered products of
one-parameter subgroups with their unit elements in the projected
lattice. Lift those unit elements to $\Lambda$, take their logarithms
to define the lifted one-parameter subgroups, and append $\exp(tX)$
as the last factor. Projection determines the first coordinates,
and the last coordinate is the central remainder. Thus the inverse
is polynomial too, using the polynomial group law in exponential
coordinates. A product is in $\Lambda$ exactly when all its
coordinates are integers, first by projection and then by the choice
of $X$.

In these coordinates multiplication and $\phi$ are polynomial maps,
the latter because a Lie group automorphism is linear in exponential
coordinates. They send integer inputs to integer outputs, so their
coefficients are rational by interpolation on a finite integer grid.
The dimension and these two lists of rational coefficients determine
the triple. This proves countability.

For each triple that actually occurs, choose \emph{one} ambient
realization $(G,\Gamma,\gamma,\rho)$ as above. For every $u\in H$,
the map \eqref{aff} is the restriction of translation by
$\rho(u)\gamma$ in that very realization. In particular we do not
need to assert that an arbitrary lattice automorphism gives rise
to a nilsystem. Exhaust $H$ by compact coordinate boxes, use any
compatible metric on the representative $Y$, let the radii range
over $1/k$ for $k\ge1$, and include all integers $q\ge1$.
The isomorphism of the based components carries the original
neighborhood, restricted to its component, to a neighborhood of
the representative base point. Some ball of the listed radii,
intersected with that component, is contained in it. This gives
\eqref{enough} and completes the countable list. Repeat each entry
infinitely often.
\end{proof}

\section{From a torus to periodic words}\label{sec:reduction}

Write $\ee(t)=\exp(2\pi\mathrm i t)$, $\zeta_m=\ee(1/m)$.
All spheres are unit spheres with the Euclidean metric. In
particular $S^3\subset\C^2$ has the action by scalar multiplication
in both coordinates. Here is the main new lemma.

\begin{lemma}[Torus rotations]\label{torus}
For every integer $d\ge1$, every $m\ge2$ and every $\delta>0$,
there are a finite-dimensional torus $B$, a continuous map
$f:B\to S^3$ and an open set $O\subseteq B$ such that
\begin{align}
   \sup_{x\in B}\|f(x+w)-\zeta_m f(x)\|&<\delta &&(w\in O),\label{rot}\\
   O\cap\pi_B(L)&\ne\varnothing
   &&(\codim L\le d).\label{hit}
\end{align}
Here $L$ runs through \emph{all real linear subspaces} of the
covering vector space of $B$ with the indicated codimension.
\end{lemma}

We first deduce the exact periodic input we will use. Unlike a list
of single-frequency tests, Lemma~\ref{vertical} sees the entire
return condition on the nilmanifold. It is the reason for asking
for \eqref{hit}.

\begin{proposition}[One periodic word]\label{word}
Fix one item $(q,Y=G/\Gamma,o,d_Y,K,a,\eta)$ in
Lemma~\ref{catalogue}, a positive integer $P_0$, an order $m\ge2$
and an error $\delta>0$. There exist a finite nonempty set
$S_*\subseteq qP_0\N$, an integer $N$ divisible by $P_0$, and
an $N$-periodic word $z:\Z\to S^3$ such that
\begin{align}
 &P_0<\min S_*\le\max S_*<N,\label{range}\\
 &\forall u\in K\ \exists r\in S_*:\quad
          d_Y(a(u)^{r/q}o,o)<\eta,\label{family}\\
 &\|z(t+h)-z(t)\|<\delta && (t\in\Z,\ |h|\le P_0),\label{slow}\\
 &\|z(t+r)-\zeta_m z(t)\|<\delta && (t\in\Z,\ r\in S_*).\label{rotateword}
\end{align}
\end{proposition}
\begin{proof}
Use Lemma~\ref{torus} with $d=\max(1,\dim Y)$. Choose a generator
$\beta$ of $B$ sufficiently close to zero that
\[
   \sup_{x\in B}\|f(x+h\beta)-f(x)\|<\delta
             \qquad(|h|\le P_0).
\]
For any fixed $u$ apply Lemma~\ref{vertical} to translation by
$a(u)^{P_0}$ and to $\theta=qP_0\beta$. This gives a subspace $L$,
possibly depending on $u$. By \eqref{hit} some point of
$\{o\}\times O$ belongs to every positive tail of the joint orbit
closure. Hence for arbitrarily large $l\in\N$,
\[
     d_Y(a(u)^{P_0 l}o,o)<\eta,\qquad qP_0l\beta\in O .
\]
Take $r=qP_0l>P_0$. The first condition holds on a neighborhood of
$u$ with this same $r$, and the second does not involve $u$.
Compactness of $K$ now gives finitely many such $r$ covering $K$.
Let $S_*$ be their set.

Only now replace $\beta$ by a nearby torsion point $\beta'$ of $B$.
The finitely many slow-motion inequalities and the conditions
$r\beta'\in O$ for $r\in S_*$ are open in $\beta'$ and hold at
$\beta$. The inequalities in \eqref{family} are unchanged, since
neither the translation on $Y$ nor the selected times have changed.
Put $z(t)=f(t\beta')$, and take $N>\max S_*$ a common multiple of
the order of $\beta'$ and $P_0$. This proves all the assertions.
\end{proof}

\begin{remark}
Rounding \emph{before} the finite subcover would destroy the
generator hypothesis of Lemma~\ref{vertical}. No uniform time estimate
for nilrotations, and no assertion about lifting a fixed
Bohr recurrent set to nil-Bohr recurrence, is used here.
\end{remark}

\section{Two tools for rotating arrays}\label{sec:tools}

We turn to Lemma~\ref{torus}. The following device, from
\cite[Lemma 5]{four} for powers of two, lets the dimension of the
random vectors grow while the output remains in $S^3$.

Lemma~\ref{sphere} in Appendix~\ref{tools} says that for every integer $D\ge1$ and $m\ge2$, some multiple $s$ of $m$ admits a continuous map $\Phi:S^{2D-1}\to S^3$ with $\Phi(\zeta_s z)=\zeta_m\Phi(z)$. We will use this lemma to collapse a
pair of arrays into a single one, and later to combine rotations
at different scales.

\subsection{Reading a translated array}

Write
\[
   b(t)=
   \begin{cases}
       \cos(\pi t/2),& |t|\le1,\\
       0,& |t|>1 .
   \end{cases}
\]
This function is $\pi/2$-Lipschitz. The weights $b(t-j)$,
$j\in\Z$, have sum of squares one, with at most one positive
weight of either parity. We give a version of the interpolation
from \cite[Lemma 6]{four}.

\begin{lemma}[Interpolation]\label{interp}
Given $m\ge2$ and $\rho>0$ there are a multiple $s$ of $m$, a
positive multiple $B_*$ of $m$, a $c\in(0,1/4)$ and a map
\[
 I(t,Z)\in S^3,\quad t\in\R/(2B_*\Z),\quad
 Z:\{-B_*-2,\ldots,B_*+2\}\longrightarrow S^3
\]
with the following property. Let $e,b'\in\{-1,0,1\}$ and suppose
$t,t'$ have lifts with $|t'-t-e|<c$. Suppose also that
\[
    \|Z'(v-e)-\zeta_s^{\,b'}Z(v)\|<c
            \quad\text{whenever both indices are in range}.
\]
Then
$\|I(t',Z')-\zeta_m^{\,b'} I(t,Z)\|<\rho$.
\end{lemma}
\begin{proof}
Take $\Phi:S^{15}\to S^3$ of input order $s$ and output order $m$.
Use a real lift $t=q+u$ with $q=\lfloor t\rfloor$, $0\le u<1$.
Set $a=\cos(\pi u/2)$ and $a'=\sin(\pi u/2)$. For a center
$p\in B_*\Z$ with $b((t-p)/B_*)>0$, form the vector
\[
 A_p(t,Z)=\big(a^2 U+(a')^2 W,\, aa'(U-W)\big)\in\C^4,
 \qquad U=Z(p-q),\quad W=Z(p-q-1).
\]
For \emph{any} pair $U,W$ the squared norm of this expression is
$a^2\|U\|^2+(a')^2\|W\|^2$; in particular it is one here.
At an integer crossing the old $W$ becomes the new $U$ and the
second component vanishes. The two indices have absolute value
at most $B_*+1$.

In the block of $\C^4\oplus\C^4$ with parity $p/B_*$ put
$b((t-p)/B_*)A_p(t,Z)$, using zero in an unused block. The result
$V(t,Z)$ has norm one, is $2B_*$-periodic in $t$, and is Lipschitz
in $t$ with an absolute constant. Indeed, on intervals between
successive integers all the coefficients have uniformly bounded
derivatives, and a switch of centers in the same block can occur
only at zero weight.

At $t+e$ the fraction $u$ is unchanged. For a center present at
both arguments, the two array indices decrease by $e$. The norm
identity, now applied to the errors of the two entries, bounds
the error in $A_p$ by $c$ after allowing the scalar rotation.
Changes of weight cost at most $\pi/(2B_*)$ per center; centers
appearing or disappearing have at most this weight. There are at
most four centers in the union. Including the shift from $t+e$
to $t'$ gives
\[
  \|V(t',Z')-\zeta_s^{\,b'} V(t,Z)\|\le C(c+1/B_*)
\]
with an absolute $C$. Take $B_*$ large and $c$ small, and apply
uniform continuity and equivariance of $\Phi$. This proves the
claim with $I=\Phi\circ V$.
\end{proof}

\section{Moves on a high-dimensional torus}\label{sec:moves}

Here is the idea of the construction. A main move is meant to rotate
the answer by $\zeta_m$. Changing one of certain other coordinates
arbitrarily is meant to leave the answer almost unchanged. A linear
system of $d$ equations can be repaired in at most $d$ such
coordinates, after making a small adjustment in a separate set of
coordinates. To get a continuous function we must also tolerate a
tiny change in \emph{all} coordinates at once. The last requirement
is why we cannot just use a finite cyclic rotation lemma as stated.

\subsection{Choice of parameters}

Fix $d,m,\delta$ as in Lemma~\ref{torus}. Decrease $\delta$ if
necessary so that $\delta<|1-\zeta_m|/2$. Pick $0<\kappa<1/8$
with $(d+5)\kappa<\delta$. A single move will have error less than
$\kappa$ before we make the output continuous.

\begin{enumerate}
\item Use Lemma~\ref{sphere} for a map
$\Phi_0:S^7\to S^3$ of input order $m_1$ and output order $m$.
Choose $0<\tau<1$ so that input distances $<\tau$ give output
distances $<\kappa$. Put $\rho_1=\tau/32$, and choose an integer
$R_0$ with $\pi/(2R_0)<\rho_1$.

\item For the pair $(m_j,\rho_j)$, Lemma~\ref{interp} supplies
$I_j,m_{j+1},B_j,c_j$, denoting respectively the map, input order,
width and tolerance. Set $\rho_{j+1}=c_j/2$. Do this first for
$j=1$ only. Choose
\[
 0<\nu<\min\{c_1,\rho_1/(4\pi)\},\qquad n>d/\nu^2,\quad n\in\N .
\]
Now complete the choices of $I_j,m_{j+1},B_j,c_j,\rho_{j+1}$
through $j=n$.

\item Put $D=\max_{j\le n}(B_j+2)$ and $K=nR_0$. Choose
$0<\eps<\min_{j\le n}c_j$ so small that
$2\pi n\eps<\rho_1/2$. Then $2\pi(n\eps+\nu)<\rho_1$.
Set
\[
 A=2(K+D)+4,\qquad P>10^5(n+1)A/\eps,\quad P\in\N .
\]
For each $i\le n$ take a map $\Psi_i:S^{2P-1}\to S^3$ with
$\Psi_i(\zeta_{s_i}z)=\zeta_{m_{i+1}}\Psi_i(z)$ from
Lemma~\ref{sphere}. The number of rows $M$ is chosen sufficiently
large \emph{after} all these choices.
\end{enumerate}

Only one coordinate of the construction will ever need the
tolerance $\nu$; it will be used in the last interpolation $I_1$.
Thus $\nu$ can be chosen before $n$. The other coordinates will
have the much smaller error $\eps$.

\subsection{The allowed moves}
Take $B=V\times W$ with
\[
  V=\prod_{\substack{1\le i\le n\\1\le l\le M}}
          \big((\R/M^2\Z)\times\T\big),\qquad
  W=(\R/(2B_1\Z))^n,\qquad \T=\R/\Z .
\]
Write vertices as $v=((X_{i,l},Y_{i,l})_{i,l},w)$ and use the
maximum of the circle distances in their displayed units. The
following moves and their inverses are allowed.
\begin{enumerate}
\item A \emph{forward main move} of axis $a$, $1\le a\le n$,
adds a vector $w_*$ to the $W$ component with a real lift satisfying
$\|w_*-e_a\|_\infty<\nu$, where $e_a$ is the $a$th coordinate
vector. In every row $l$ the changes in $V$ are
\[
\begin{array}{c|ccc}
 &i<a&i=a&i>a\\ \hline
 \Delta X_{i,l}&0&1&0\\
 \Delta Y_{i,l}&1/s_i&0&0 .
\end{array}
\]
\item A \emph{reset} changes one $X_{i,l}$ or one $Y_{i,l}$ to
an arbitrary value. It does not change $W$.
\item A \emph{small move} changes the entire vertex by a vector
of maximum distance at most $M^{-4}$ from zero.
\end{enumerate}
A move carries labels $\sigma_j=1$ on a forward main move of axis
$j$, $\sigma_j=-1$ on its inverse, and $\sigma_j=0$ otherwise.
Set $\sigma=\sum_j\sigma_j$. Each $w_j$ changes by $\sigma_j$
up to error $<\nu$ modulo $2B_1$, including on small moves for
$M$ large. Moves are labeled even if two descriptions coincide.

\begin{lemma}[Repairing a prescribed subspace]\label{repair}
For any real subspace $L$ of codimension at most $d$ in the
covering vector space of $B$, some element of $\pi_B(L)$ is the
displacement of one forward main move followed by at most $d$ resets.
\end{lemma}
\begin{proof}
Write $L=\ker[C\ E]$ in the $V,W$ variables, with at most $d$ rows.
Let $P_E$ be orthogonal projection in $\R^n$ onto the row space
of $E$. Since
$\sum_a\|P_E e_a\|_2^2=\operatorname{rank}E\le d$,
some $a$ has $\|P_E e_a\|_2\le\sqrt{d/n}<\nu$.
Take $w_*=(1-P_E)e_a$. This is an allowed choice, and $Ew_*=0$.

Let $v_a$ be the indicated real $V$ displacement of this main
move. Choose a basis for the image of $C$ from its columns.
There is a vector $v'$ supported on the corresponding at most
$d$ coordinates with $Cv'=-Cv_a$. Hence $(v_a+v',w_*)\in L$.
After projection to $B$ we implement $v'$ by the indicated
individual resets. These are arbitrary translations on those
coordinates; the same displacement works from every starting point.
\end{proof}

We will construct a possibly discontinuous $f_0:B\to S^3$ such
that for every single move $v\to v'$
\begin{equation}\label{move}
    \|f_0(v')-\zeta_m^{\,\sigma}f_0(v)\|<\kappa .
\end{equation}
This is the only task left in the torus lemma apart from a final
continuous approximation. In particular, \eqref{move} has to hold
at every vertex, not just on a set of large Haar measure.

\section{Controlling all walks on the torus}\label{sec:walks}

For each $i,l$ take a table of vectors in $\C^P$ indexed by
$(\Z/M^2\Z)^i$. Interpolate it multilinearly on each unit cube and
periodize; call the resulting function
$L_{i,l}:(\R/M^2\Z)^i\to\C^P$. If the table entries have norm at
most $\log M$, then
\[
  \|L_{i,l}\|_\infty\le\log M,\qquad
  \|L_{i,l}(x)-L_{i,l}(x')\|\le 2i(\log M)\|x-x'\|_\infty .
\]
Indeed each coordinate separately has slopes of norm at most
$2\log M$, even across the periodic seam. For
$\mathbf t\in\{-D,\ldots,D\}^i$, define
\begin{equation}\label{table}
 F_i(v,\mathbf t)=\sum_{l=1}^M
   L_{i,l}(X_{1,l}+t_1,\ldots,X_{i,l}+t_i)\,\ee(Y_{i,l}).
\end{equation}
In particular, for an absolute choice $C_n=2n+2\pi$,
\begin{equation}\label{lip}
  \|F_i(v,\mathbf t)-F_i(v',\mathbf t)\|
  \le C_n M\log M\,\dist(v,v').
\end{equation}

Call $v$ bad at index $i$ if $\|F_i(v,\mathbf t)\|\le M^{1/4}$
for some such $\mathbf t$, and denote this set by $\mathcal B_i$.
Give $B$ the graph distance $d_{\rm gr}$ defined by the allowed
moves, so a simultaneous small move has cost one. Use distance
$+\infty$ to an empty set. Put
\[
 U_j=\{v:d_{\rm gr}(v,\mathcal B_i)\le K
                         \text{ for some }i\ge j\}.
\]
The next lemma gives a substitute for normalizing a small vector.
A real height $h_j$ with increment nearly $\sigma_j$ keeps track of
the translation in the $j$th index of the array.

\begin{lemma}[Heights near small sums]\label{height}
For all sufficiently large $M$ the tables can be chosen with every
entry of norm at most $\log M$ so that for each $j$ there is a
function $h_j:U_j\to\R$ satisfying
\begin{equation}\label{heightineq}
  |h_j(v')-h_j(v)-\sigma_j|\le\eps
       \quad\text{on every move with both endpoints in }U_j.
\end{equation}
\end{lemma}

\begin{proof}
Take the scalar entries of all tables independent standard complex
Gaussians with density $\pi^{-1}\exp(-|z|^2)$. The probability that
any vector entry exceeds $\log M$ in norm is at most
\[
   nM(M^2)^nP\exp(-(\log M)^2/P)=o(1).
\]
Call the complementary event the norm bound. We use this event only
for the deterministic reduction to a finite list below, \emph{not}
when computing independent Gaussian probabilities.

\heading{From a closed walk to many tests.}
Define the $j$-drift of a walk to be the sum of its $\sigma_j$.
Suppose that within $U_j$ a nonempty closed walk has absolute
$j$-drift greater than $\eps$ times its length. Reverse if necessary,
then repeat the walk periodically. A segment of length
$h=\lfloor M/4\rfloor$ has drift greater than $\eps h$:
average such segments over the starting positions in one period.
For this segment put
\[
  H=\lfloor\eps M/100\rfloor,\qquad J=\lfloor H/A\rfloor+1 .
\]
Starting at drift zero, take the first visits to
$0,A,2A,\ldots,(J-1)A$. All occur, since drift changes in steps of
at most one. At each visit choose a witness walk of length at most
$K$ to a bad point of some index $i\ge j$, and record the index and
a shift $\mathbf t$ witnessing smallness. The witness walks are
separate branches from the segment, not part of its drift.

\heading{Why there are only finitely many tests to count.}
The actual segment and witnesses may have real, not discrete, data.
Ignore all $W$ coordinates, which never enter \eqref{table}. On each
$X$ and $Y$ circle take a grid of mesh $M^{-4}$. Round the starting
vertex in $V$ to these grids. In recording a move, retain the axis
and direction of a main move, and use its exact prescribed $V$
increment. For a reset record the coordinate and round its \emph{new
value} to the grid. Record a small move as a single symbol with
zero displacement. Apply the same rules to the witness branches,
starting from the recorded first-visit vertices. Keep the indices
and shifts unchanged.

Each main move in $V$ is an isometry, and resetting one coordinate
to a rounded value does not amplify any previous error. Thus along
a path through the segment and one witness branch, the true and
recorded $V$ positions differ by at most $(1+h+K)M^{-4}$ in maximum
distance. The recorded positions need not stay on the grid. Only
the initial positions and reset values were discretized. Under the
norm bound, \eqref{lip} gives an error at most
\[
       C_n M\log M\,(1+h+K)M^{-4}=o(1).
\]
Consequently all $J$ recorded tests have norm at most $2M^{1/4}$.
This replacement avoids paying for independently chosen motion in
every coordinate at every step.

\heading{Independence for a fixed record.}
Fix $j$ and all the recorded data, including all witness branches,
with the prescribed drift visits. Call a row $l$ untouched if no
reset anywhere in the record affects that row on any axis. At least
\[
              M-h-KJ\ge M/2
\]
rows are untouched, for large $M$, since
$J\le1+\eps M/(100A)$ and $K<A$. On such a row the $j$th argument
of the test at visit $bA$ is
\[
      X^{\rm start}_{j,l}+bA+c_b+t_{b,j}
                       \pmod {M^2},\qquad |c_b|\le K,\quad |t_{b,j}|\le D .
\]
Here $c_b$ is the $j$-drift on the witness branch. Every test has
an argument in position $j$ because its index $i$ is at least $j$.
The displayed offsets for different visits are separated by at least
$A-2(K+D)=4$, and their total range is at most
$H+2(K+D)<M^2-4$. Thus even the neighboring integer vertices used
in multilinear interpolation are disjoint in this coordinate for
two different visits. If their test indices are different the
tables are independent anyway.

Condition on the tables of all touched rows. The remaining contributions
to the $J$ tests use disjoint Gaussian entries across tests and rows.
In one scalar component of an interpolated value the variance is the
sum of the squares of the interpolation weights. They are nonnegative,
sum to one and number at most $2^i$, so this variance is at least
$2^{-n}$. The factors $\ee(Y_{i,l})$ have modulus one. Each test is
therefore a translated complex Gaussian vector with independent
components of variance at least $M/2^{n+1}$. The density bound on a
disk of radius $2M^{1/4}$ gives the following upper bound for the
probability of smallness of \emph{all} the recorded tests:
\[
    (2^{n+3}M^{-1/2})^{PJ}\le M^{-PJ/3}
\]
for large $M$. This bound is uniform in the conditioning. No random
choice of the walk has been conditioned on.

\heading{Counting the records.}
There are $(M^6M^4)^{nM}=M^{10nM}$ choices of rounded initial
position. Each move has at most $2n+1+2nM\cdot M^6\le M^9$
descriptions for large $M$. The first visits are determined by
the recorded segment and $j$. Each witness branch, including its
length, index and shift, has at most
$(K+1)M^{9K}n(2D+1)^n\le M^{9K+1}$ descriptions. The total is
bounded by
\[
  nM^{10nM+9h+(9K+1)J}\le nM^{(10n+5)M}
\]
for all sufficiently large $M$. On the other hand
$J\ge\eps M/(200A)$ and hence $PJ/3>(10n+5)M$ with a strict
linear margin by our choice of $P$. The union bound tends to zero.
Together with the norm bound this excludes all the offending
closed walks for one choice of the tables.

\heading{Obtaining the heights.}
Give each directed move in $U_j$ the real cost $\sigma_j+\eps$.
No closed walk has negative cost. In each connected component fix a
root and let $h_j(v)$ be the infimum of path costs from the root to
$v$. This is finite even though the graph need not be finite: a
single path from $v$ back to the root bounds the infimum from below.
Appending an edge, and then using its reverse for the other
inequality, proves \eqref{heightineq}.
\end{proof}

\section{Completing the torus lemma}\label{sec:finish}

\begin{proof}[Proof of Lemma~\ref{torus}]
Use the moves and tables from the preceding two sections. Define
\[
   \ell(v)=\max\big(\{0\}\cup
       \{i-d_{\rm gr}(v,\mathcal B_i)/R_0:1\le i\le n\}\big),\qquad
   A_k=\{v:|\ell(v)-k|<1\}\quad(0\le k\le n).
\]
An empty bad set contributes nothing. A move changes $\ell$ by at
most $1/R_0$. Two simple observations explain the use of a level.
If $v\in A_k$ and $k\ge1$, then $\ell(v)>k-1$, so some bad set
with index at least $k$ is within $nR_0=K$ moves. Thus all the
heights $h_1,\ldots,h_k$ are available. If $k<n$, then
$\ell(v)<k+1$, so $v$ itself is not bad at $i=k+1$.

\heading{The array at one level.}
Fix $k<n$ and set $i=k+1$. For $v\in A_k$ let
\[
   Z_v(\mathbf t)=\Psi_i\left(\frac{F_i(v,\mathbf t)}
                                   {\|F_i(v,\mathbf t)\|}\right),
         \qquad \mathbf t\in\{-D,\ldots,D\}^i .
\]
On a move $v\to v'$ with both endpoints in $A_k$ put
$\sigma_{\le i}=(\sigma_1,\ldots,\sigma_i)$ and
$\sigma_{>i}=\sum_{a>i}\sigma_a$. For all sufficiently large $M$,
uniformly when both indices are allowed,
\begin{equation}\label{arr}
 \|Z_{v'}(\mathbf t-\sigma_{\le i})
             -\zeta_{m_{i+1}}^{\,\sigma_{>i}}Z_v(\mathbf t)\|
                 <\rho_{i+1}.
\end{equation}
Indeed, a main move on axis $a\le i$ is canceled exactly in
\eqref{table} by shifting the index $t_a$ in the opposite direction;
$Y_{i,l}$ does not change. A main move on an axis $a>i$ gives
exact scalar multiplication by $\zeta_{s_i}^{\sigma_a}$ in
\eqref{table}. A reset changes at most one summand, at cost at most
$2\log M$. A small move costs at most $C_n M^{-3}\log M$
by \eqref{lip}. Since both norms are larger than $M^{1/4}$, the
last two errors tend uniformly to zero after normalization: use
\[
 \left\|\frac{x}{\|x\|}-\frac{y}{\|y\|}\right\|
          \le \frac{2\|x-y\|}{\min(\|x\|,\|y\|)} .
\]
The maps $\Psi_i$ were fixed before $M$. Uniform continuity and
equivariance prove \eqref{arr}.

\heading{Eliminating the shifted indices.}
Use parameters $\theta_j=h_j(v)$ for $j<i$ and
$\theta_i=w_i$ for the last coordinate. Eliminate
$t_1,\ldots,t_i$ in this order. In eliminating $t_j$ apply
$I_a$, $a=i+1-j$, to the array in that coordinate restricted to
$[-B_a-2,B_a+2]\cap\Z$, holding the remaining indices fixed.
Reduce a real height modulo $2B_a$ as needed. For the last step
$a=1$ and $w_i$ already has period $2B_1$.

Before applying $I_a$ the matching entries have error
$<\rho_{a+1}=c_a/2$ with input order $m_{a+1}$ and exponent
$\sigma_{>i}$, initially by \eqref{arr}. The index translation is
$e=\sigma_j$. By \eqref{heightineq} the parameter error is at most
$\eps<c_a$ for $j<i$, and it is $<\nu<c_1$ when $j=i$.
Lemma~\ref{interp} gives the same comparison for the remaining
translated indices, with order $m_a$ and error $<\rho_a$.
Induction yields a single vector $Z_v^*$ such that
\[
    \|Z_{v'}^*-\zeta_{m_1}^{\,\sigma_{>i}}Z_v^*\|<\rho_1 .
\]
Now supply the missing rotations by putting
\[
  g_k(v)=\ee\!\left(\frac{h_1(v)+\cdots+h_k(v)+w_i}{m_1}\right)Z_v^* .
\]
This is well defined since $m_1\mid 2B_1$. The error from the
exponential is at most $2\pi(n\eps+\nu)/m_1<\rho_1$. At level
$k=n$ use instead
$g_n(v)=\ee((h_1(v)+\cdots+h_n(v))/m_1)(1,0)$.
In every case,
\begin{equation}\label{gk}
  \|g_k(v')-\zeta_{m_1}^{\,\sigma}g_k(v)\|<2\rho_1
                 \qquad(v,v'\in A_k\text{ joined by a move}).
\end{equation}

\heading{Combining levels and restoring continuity.}
In the even and odd blocks of $\C^2\oplus\C^2$ put
$b(\ell(v)-k)g_k(v)$ for the indices with positive weight,
using zero for an unused block. The resulting $z(v)$ lies in
$S^7$. Each weight changes by at most $\pi/(2R_0)<\rho_1$ on
a move. A level present at both endpoints contributes at most
$3\rho_1$ to the comparison with $\zeta_{m_1}^{\,\sigma}z(v)$
by \eqref{gk}; a disappearing or appearing level costs at most
$\rho_1$. Even summing over four levels gives less than $\tau$.
Thus $f_0=\Phi_0\circ z$ satisfies \eqref{move}.

We need no measurability of the heights or of $f_0$. Cover $B$
by finitely many balls of radius $M^{-4}/2$ centered at $x_j$.
For a continuous partition of unity $\lambda_j$ subordinate to this
cover put $g(x)=\sum_j\lambda_j(x) f_0(x_j)$. The small moves in
\eqref{move} imply $\|g(x)-f_0(x)\|<\kappa$. Hence $g$ does not
vanish and $f=g/\|g\|$ is continuous with
$\|f(x)-f_0(x)\|<2\kappa$.

By Lemma~\ref{repair}, for any required $L$ some displacement
$w\in\pi_B(L)$ is the sum of a main displacement and at most $d$
resets. Telescoping \eqref{move} first for $f_0$, then comparing
the two endpoints with $f$, gives
\[
   \sup_{x\in B}\|f(x+w)-\zeta_m f(x)\|
        \le (d+1)\kappa+4\kappa<\delta .
\]
Take $O$ to be the set of all $w$ satisfying \eqref{rot}.
It is open by uniform continuity, and we have just proved
\eqref{hit}. This completes the construction.
\end{proof}

\section[Four translates on a compact group]{A compact group for the four-translate problem}\label{sec:rot}

We now build the witness in Theorem~\ref{th:four}. There are two
constraints on the fiber. A change at one scale will be conjugated
by the changes already made, so we shall aim for a \emph{central}
translation. On the other hand, to obtain four translates we want
a continuous direction in $\R^3$ that nearly reverses under that
translation. We first solve these two problems together, without
any dynamics on the base.

\begin{lemma}[A central element seen on the two-sphere]\label{lem:nearflip}
Given $\eta>0$, there exist a product $K$ of two special unitary
groups, an element $c$ of its center of finite order, and a continuous
map $V:K\to S^2$ such that
\[
                   \sup_{g\in K}\|V(cg)+V(g)\|<\eta .
\]
\end{lemma}

\begin{proof}
We will first find two complex coordinates which, together, never
vanish and which are close to being multiplied by $\mathrm i$.
It is the relative error after normalization that matters.

\heading{A short interval of frequencies.}
Take $p\ge3$, $q=p+1$, $M=pq$, and put
\[
 K=\SU(p)\times\SU(q),\qquad c=(\zeta_p I_p,\zeta_q I_q).
\]
Then $c$ is central of order $M$. Denote the first columns of the
two matrices in $g$ by $z=(z_0,\ldots,z_{p-1})$ and
$w=(w_0,\ldots,w_{q-1})$. Put $d=p+q-2$ and take an integer
$k$ nearest $M/4$. For each $0\le j\le d$ choose \emph{positive}
integers $a_j,b_j$ such that
\[
                 q a_j+p b_j\equiv k+j\pmod M .
\]
This is possible by solving modulo $p$ and $q$ separately.
Define
\[
       F_j(g)=\sum_{u+v=j} z_u^{a_j} w_v^{b_j},\qquad
       F(g)=\sum_{j=0}^d F_j(g),
\]
where the indices stay within the columns. For the least indices
$u_0,v_0$ with $z_{u_0}w_{v_0}\ne0$, the sum $F_{u_0+v_0}$ has
precisely one nonzero term. Moreover
$F_j(cg)=\zeta_M^{k+j}F_j(g)$. Since $d<M$, orthogonality on
the cyclic group gives
\[
  A(g)^2:=\max_{0\le t<M}|F(c^t g)|^2
   \ \ge\ \frac1M\sum_{t=0}^{M-1}|F(c^t g)|^2
   =\sum_{j=0}^d |F_j(g)|^2>0 .
\]
Thus $u=F/A$ is continuous, $|u|\le1$, and $|u|$ attains one
on each $c$-orbit. Since $A(cg)=A(g)$, Cauchy--Schwarz gives
\begin{equation}\label{eq:shortband}
 |u(cg)-\mathrm i u(g)|
 \le\bigg(\sum_{j=0}^d|\zeta_M^{k+j}-\mathrm i|^2\bigg)^{1/2}
 \le \frac{2\pi(d+1)^{3/2}}{M}=:\epsilon_p .
\end{equation}
Here $\epsilon_p\to0$: the number of frequencies grows linearly
whereas their common period grows quadratically.

\heading{A second coordinate where the first is small.}
Choose continuous $\rho:[0,1]\to[0,1]$ equal to one on $[0,1/2]$
and zero at one. Define the real function
\[
  h(g)=\sum_{t=0}^{M-1}\ \prod_{s=1}^t \rho(|u(c^{-s}g)|).
\]
The empty product is one. Every product of $M$ consecutive factors
vanishes. Extracting the first factor after a shift therefore yields
\[
                 h(cg)=1+\rho(|u(g)|)h(g).
\]
In particular $h$ advances exactly by one wherever $|u(g)|\le1/2$.
Set $b(g)=(1/2-|u(g)|)_+$ and
\[
                 W(g)=(u(g),b(g)\ee(h(g)/4))\in\C^2 .
\]
If $b(g)>0$ the phase of the second coordinate gains exactly a
quarter turn, and otherwise the new coordinate has modulus at most
$\epsilon_p$. Indeed $|b(cg)-b(g)|\le\epsilon_p$ by
\eqref{eq:shortband}. Consequently
\[
    \|W(cg)-\mathrm i W(g)\|\le\sqrt2\,\epsilon_p,
    \qquad
    \|W(g)\|^2\ge\min_{0\le t\le1}\big(t^2+(1/2-t)_+^2\big)=1/8 .
\]
For nonzero vectors $a,b$ the distance of their normalizations is
at most $2\|a-b\|/\|a\|$. Thus $w(g)=W(g)/\|W(g)\|$ satisfies
$\|w(cg)-\mathrm i w(g)\|\le8\epsilon_p$.

Identify $(z_1,z_2)\in S^3$ with the unit quaternion $z_1+z_2\mathbf j$.
Scalar multiplication by $\mathrm i$ acts on the left.
The map $H(x)=x^{-1}\mathbf j x$ takes values in the imaginary
unit sphere, is $2$-Lipschitz by bi-invariance, and satisfies
$H(\mathrm i x)=-H(x)$. Take $V=H\circ w$ and $p$ so large
that $16\epsilon_p<\eta$.
\end{proof}

\begin{remark}
Simply taking $K=\SU(2)=S^3$ and $c=-1$ would not work here.
Indeed, four open sets each disjoint from its antipodal image
cannot cover $S^3$. A partition of unity subordinate to such a
cover, minus its value at the antipode, would be an odd nonvanishing
map to the three-dimensional subspace of $\R^4$ with coordinate
sum zero, contradicting Borsuk--Ulam. The long central orbit
above allows us to use an approximate reversal without imposing
an antipodal involution on the fiber.
\end{remark}

\subsection{From scalar rotations to central translations}

The next elementary construction will serve both here and for all
higher distal ranks. It explains why special unitary groups, rather
than arbitrary matrix groups, suffice.

\begin{lemma}\label{lem:center}
Let $K=\prod_{a\in A}\SU(q_a)$ with $q_a\ge2$. Suppose $c\in Z(K)$ is
the identity outside a finite set of coordinates and $c^m=1$ for some
$m\ge2$. There is a continuous map $\Psi\colon S^3\to K$, constant at
the identity outside the support of $c$, such that
\[
                   \Psi(\zeta_m z)=c\,\Psi(z)
                   \qquad(z\in S^3\subset\C^2).
\]
\end{lemma}

\begin{proof}
Take one nontrivial coordinate $\SU(q)$ with target $\zeta_m^d I_q$,
where $1\le d<m$ and $qd\equiv0\pmod m$. Write $\zeta=\zeta_m$.
Begin with the constant matrix $I_q$. We keep track of the row weights
of a matrix function $A$, meaning that row $j$ of $A(\zeta z)$ is
$\zeta^{u_j}$ times row $j$ of $A(z)$.

Suppose two rows have weights $u,v$ modulo $m$. Choose $1\le k\le m$
with $k\equiv v-u-d\pmod m$. For $z=(z_1,z_2)$ set
\[
 (a,b)=\frac{(z_1^d,z_2^k)}{(|z_1|^{2d}+|z_2|^{2k})^{1/2}},
 \qquad
 M(z)=\begin{pmatrix}a&-\overline b\\ b&\overline a\end{pmatrix}
 \in\SU(2).
\]
The denominator never vanishes. Direct multiplication gives
\[
 M(\zeta z)\operatorname{diag}(\zeta^u,\zeta^v)
   =\operatorname{diag}(\zeta^{u+d},\zeta^{v-d})M(z).
\]
Thus left multiplication on the two rows by this block changes their
weights to $u+d,v-d$. Apply the operation to rows $j,q$ successively
for $j=1,\dots,q-1$. The final weights are $d,\dots,d,-(q-1)d$, all
congruent to $d$ modulo $m$. Taking these maps in the finitely many
required coordinates proves the assertion.
\end{proof}

\section[A strictly ergodic group extension]{A strictly ergodic group extension of an odometer}\label{sec:unique}

Choose $K,c,V$ by Lemma~\ref{lem:nearflip} with $\eta=1/32$,
and write $m$ for the order of $c$. Use the maximum of the operator
norm metrics on $K$, denoted by $d_K$; it is bi-invariant. Choose
$\theta>0$ so small that
\[
 d_K(g,g')<\theta\quad\Longrightarrow\quad
                      \|V(g)-V(g')\|<1/32 .
\]
Let $\alpha_j>0$ satisfy $2\sum_{j\ge1}\alpha_j<\theta$.
We shall construct a continuous cocycle with small changes on the
first three steps and with nearly central values at the selected times.
A separate choice will force its invariant measure.

\subsection{Averaging on a finite grid}

\begin{lemma}\label{lem:spacer}
For every $\alpha>0$ there are $l\ge2$ and a continuous
$r:\T\to K$ such that
\begin{enumerate}
\item $d_K(r(t+u),r(t))<\alpha$ if $\|u\|_\T\le1/l$;
\item for every $t$, the law of $r(t+a/l)$, for $a$ uniform on
$\{0,\ldots,l-1\}$, can be coupled to Haar probability on $K$
with distance less than $\alpha$ except with probability $<\alpha$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use a finite Borel partition of $K$ into sets of diameter
$<\alpha/3$, and for each cell of positive Haar mass choose one
point. With $0<\gamma<\min(1,\alpha)$, let a loop dwell at each
point for $1-\gamma$ times the mass of its cell. Use the remaining
time to join successive points, including the last to the first;
$K$ is path connected. For a uniform circle argument, couple
the value on each dwell to Haar measure conditioned on the cell,
and on the transitions to unrestricted Haar. The resulting second
marginal is Haar. Choose $l$ by uniform continuity so that $r$
varies by less than $\alpha/3$ on arcs of length $1/l$.
Rounding the argument down on the translated grid gives the
uniform grid law and the asserted bounds.
\end{proof}

\subsection{Choice of the return times}
Let $\Psi$ be the map in Lemma~\ref{lem:center} for $K,c,m$.
Start with $T_0=4$. At stage $j$ apply Proposition~\ref{word}
to item $j$ of Lemma~\ref{catalogue}, with $P_0=T_{j-1}$
and order $m$. Choose the error small enough that, on writing
$u_j=\Psi\circ z_j$ for the resulting word,
\begin{align*}
 d_K(u_j(t+h),u_j(t))&<\alpha_j &&(|h|\le T_{j-1}),\\
 d_K(u_j(t+s),c u_j(t))&<\alpha_j &&(s\in S_j).
\end{align*}
Here $S_j$ is the finite set of steps and $N_j$ the period given
by that proposition. Thus
\[
 S_j\subset q_j T_{j-1}\N,\qquad T_{j-1}<\min S_j\le\max S_j<N_j,
 \qquad T_{j-1}\mid N_j .
\]
Take $l_j,r_j$ from Lemma~\ref{lem:spacer} with error $\alpha_j$
and define
\[
 T_j=l_jN_j,\qquad h_j(t)=r_j(t/T_j),\qquad
 p_j(t)=u_j(t)h_j(t),\qquad R_*=\bigcup_{j\ge1}S_j .
\]
The set $R_*$ lies in $4\N$. Every nil-Bohr test contains
one test in \eqref{enough}, and on every repetition of its item
\eqref{family} supplies a new hit. This proves the positive
assertion in Theorem~\ref{th:four}.

\subsection{Convergent quotients}
Work over $B=\varprojlim\Z/T_j\Z$, with translation by one and
residue maps $\pi_{T_j}$. Each $p_j$ is a continuous function on $B$.
Put
\[
  F_0=1,\qquad F_j=p_1\cdots p_j,\qquad
  C_{j,n}(x)=F_j(x+n)F_j(x)^{-1}.
\]
The order is important. The products need not converge. But
bi-invariance and the bound for $h_j$ on steps up to $N_j$ give
\begin{equation}\label{eq:qslow}
 d_K(C_{j,n}(x),C_{j-1,n}(x))
 =d_K(p_j(x+n),p_j(x))<2\alpha_j
 \qquad (|n|\le T_{j-1}).
\end{equation}
In particular $A=\lim_j C_{j,1}$ exists uniformly. Define
\[
   T(x,g)=(x+1,A(x)g) \quad\text{on } B\times K .
\]
This is a homeomorphism. Write $A^{(n)}(x)$ for its multiplier
at time $n$. For fixed $n\ge0$, telescoping the one-step quotients
shows that $C_{j,n}\to A^{(n)}$ uniformly. Using \eqref{eq:qslow}
on the whole step rather than summing one-step errors yields
\begin{equation}\label{eq:tailgroup}
 \sup_x d_K(A^{(n)}(x),C_{j,n}(x))
 \le 2\sum_{a>j}\alpha_a \quad(0\le n\le T_j,\ j\ge0).
\end{equation}

For $s\in S_j$, the earlier product has period dividing $s$, so
\[
 C_{j,s}(x)=F_{j-1}(x)\,p_j(x+s)p_j(x)^{-1} F_{j-1}(x)^{-1}.
\]
The middle quotient is within $2\alpha_j$ of $c$; conjugation
fixes $c$. Consequently
\[
 \sup_x d_K(A^{(s)}(x),c)\le2\sum_{a\ge j}\alpha_a<\theta .
\]
Also $\sup_x d_K(A^{(i)}(x),1)<\theta$ for $0\le i\le3$
by \eqref{eq:tailgroup} with $j=0$. Viewing $V$ as a function
on the product through its second coordinate, we have obtained
\begin{equation}\label{eq:both}
 \begin{aligned}
 \|V\circ T^i-V\|_\infty&\le 1/16 &&(0\le i\le3),\\
 \|V\circ T^s+V\|_\infty&\le 1/16 &&(s\in R_*).
 \end{aligned}
\end{equation}

\subsection{Strict ergodicity}
Product Haar probability is invariant. Any invariant probability
$\mu$ projects to Haar on $B$, since each finite quotient is a
transitive cycle. Fix $k<j$ and consider times $aN_j$ for
$0\le a<l_j$. The residue $\pi_{T_k}$, the earlier product
$F_{j-1}$, and $u_j$ do not change. Hence
\[
 C_{j,aN_j}(x)g
 =F_{j-1}(x)u_j(x)\,h_j(x+aN_j) F_j(x)^{-1}g .
\]
For uniform $a$ the middle factor samples a translated grid
of the kind in Lemma~\ref{lem:spacer}. Its two outside multipliers
are fixed and preserve Haar measure and distance on either side.
Thus if $f$ on $(\Z/T_k\Z)\times K$ has absolute value at most
one and is $1$-Lipschitz in its second variable, then
\begin{align*}
 &\left|\frac1{l_j}\sum_{a=0}^{l_j-1}
 f\big(\pi_{T_k}(x+aN_j),A^{(aN_j)}(x)g\big)
 -\int_K f(\pi_{T_k}(x),v)\,d\lambda_K(v)\right|\\
 &\hspace{42mm}\le 2\sum_{a>j}\alpha_a+\alpha_j+2\alpha_j .
\end{align*}
Indeed the tail estimate applies since $aN_j<T_j$, and on
failure of the coupling the cost is at most two.
Integrate against $\mu$ and let $j\to\infty$ at fixed $k$.
Invariance gives the integral of the original test on the left,
and the odometer marginal specifies the Haar comparison integral.
These tests, allowing all $k$ and scalar multiples, determine the
law by uniform approximation. Hence $\mu$ is product Haar.
It has full support, and any nonempty closed invariant subset
supports an invariant probability. This proves minimality as well.

\section{One set and four translates}\label{sec:four}

\begin{proof}[Completion of the proof of Theorem~\ref{th:four}]

Write $M=B\times K$ for the system just constructed and $\mu$
for its product Haar probability. Choose the four unit vectors $v_c$
at the vertices of a regular tetrahedron centered at zero in $\R^3$,
indexed by $c\in\Z/4\Z$. For every unit $v$ we have
$\max_c v_c\cdot v\ge1/3$: the convex hull contains the ball of radius
$1/3$ because its four supporting face planes have distance $1/3$
from zero. With $\pi_4$ the odometer residue modulo four, define
\[
 g(y)=v_{\pi_4(y)}\cdot V(y),\qquad U_0=\{y\in M:g(y)>\lambda\}.
\]
Choose $1/6<\lambda<1/4$ with $\mu(g=\lambda)=0$; only countably
many levels can have positive mass.

For every $y$ a maximizing vertex for $V(y)$ is sampled at some
$i\in\{0,1,2,3\}$, so
$g(T^iy)\ge1/3-1/16>1/4$. Conversely for $r\in R_*$ the residue is
unchanged, and $g(y)+g(T^ry)\le1/16<2\lambda$. This proves the
four-translate assertion with an open set already on $M$.

The odometer is equicontinuous and each left translation of $K$
is an isometry. Thus the rank is at most two. If it were at most
one, minimal equicontinuity would make the system a compact
abelian rotation, on which Bohr recurrence suffices. This contradicts
the nonreturn just proved. Thus the rank is exactly two.

Since $\partial U_0\subseteq\{g=\lambda\}$, Lemma~\ref{lem:code}
applies without shrinking $U_0$. It gives a strictly ergodic binary
subshift in which $[1]$ has the same forbidden steps and the same
four consecutive translates cover. All elements of $R_*$ are multiples
of $T_0=4$, as required.
\end{proof}

\begin{cor}\label{cor:exception}
There is a uniformly recurrent binary sequence with uniform word
frequencies whose set $A$ of ones meets every interval of four
consecutive integers and whose difference set contains no nil-Bohr
neighborhood of zero. For every nil-Bohr neighborhood $B$ of zero,
the positive part of $B\setminus(A-A)$ is nil-Bohr recurrent.
For some basic Bohr neighborhood $B$ this positive part has upper
Banach density zero.
\end{cor}
\begin{proof}
Use any sequence in Theorem~\ref{th:four}. Its finite words recur
with bounded gaps by minimality and have uniform frequencies by unique
ergodicity. For every further nil-Bohr neighborhood $B'$ of zero,
$R_*$ meets $B\cap B'$ by the product test, while it misses $A-A$.
The last assertion follows from Proposition~\ref{prop:Folner}.
\end{proof}

In particular, the exceptional set in the historical result cannot
be disposed of even with very short gaps and uniform word frequencies.
The graph $\Gamma(R_*)$ has chromatic number exactly four. Color an
integer by the first offset in $\{0,1,2,3\}$ at which a $1$ is seen,
and use Proposition~\ref{th:three} for the lower bound.

\subsection{A consequence for two colors}\label{sec:large}
One can also require long monochromatic progressions in every
two-coloring, at the cost of enlarging the cover of the witness.
Here we use the implication from piecewise syndetic nil-Bohr
recurrence to $2$-largeness.

\begin{cor}\label{cor:large}
There is a syndetic $2$-large set of distances $D$ for which
$\chi(D)=8$. It fails recurrence in a strictly ergodic system
with a clopen set whose first eight inverse translates cover.
\end{cor}
\begin{proof}
Put $D=2R_*\cup\{1,3,5,\ldots\}$.
The first part meets every nil-Bohr test by applying Theorem~\ref{th:four}
with $S^2$ in place of $S$. The odd numbers make $D$ syndetic, so
\cite[Theorem 1.7(ii)]{AF} gives $2$-largeness. In the distance
graph every even integer is adjacent to every odd integer. On
each parity class the induced graph is isomorphic to
$\Gamma(R_*)$ by division of the differences by two. Thus the
two classes need disjoint palettes of four colors each, which
also suffice.

For a dynamical witness, on $X\times\{0,1\}$ use the homeomorphism
$F(x,0)=(x,1)$, $F(x,1)=(Tx,0)$, with $(X,T)$ the subshift of
Theorem~\ref{th:four}(3) and $U=[1]$. Its square acts as $T$ on each level and
$F$ exchanges levels. This gives minimality, and every invariant
probability has equal level masses with the unique $T$-invariant
law on each level. The set $U\times\{0\}$ cannot return at odd
times or at a time $2r$ with $r\in R_*$. Starting on either level,
among the first eight positions, numbered $0$ through $7$, the four
visits to level zero sample four consecutive $T$-iterates. One
of them belongs to $U\times\{0\}$.
\end{proof}

The number eight is necessary for this particular $D$, by its
chromatic number. The best possible cover size among all
$2$-large examples is a separate question.

\addtocontents{toc}{\protect\tocgroup{Theorem B. Successive distal ranks}}
\section{Two central graphs for a distal extension}\label{sec:statement}

Fix $n\ge1$ and set $N=n{+}1$. Our witness is a tower of compact
group extensions over an odometer. Its top group has an $\SU(2)$
coordinate denoted by a star. Let $J$ multiply that coordinate by
$-I_2$ and leave all others fixed. We shall take
\begin{equation}\label{eq:answer}
 D^{\rm dist}_n=\bigl\{t\ge1:\sup_{x\in X}\|(T^t x)_*+x_*\|_{\rm op}<1/2\bigr\}.
\end{equation}
If $x,T^t x$ both lie in $U=\{x:\|x_*-I_2\|_{\rm op}<1/4\}$, the
norm in \eqref{eq:answer} exceeds $3/2$. This gives the negative
conclusion immediately. The task is to make the powers near $J$
supply the required measurable configurations.

\subsection{How the two kinds of rank are related}
For an ergodic law on a topological tower, each isometric step is a
compact extension of probability systems. Here is a direct verification.
Disintegrate the law over the base as $\nu_z$ and write $d_z$ for
the invariant fiber metrics. The kernels
$K_m(y,y')=(1-md_z(y,y'))_+$ on each fiber define a measurable family
of compact self-adjoint integral operators commuting with the dynamics
between fibers. The spectral subspaces for eigenvalues of absolute
value at least $1/l$ give invariant modules of finite rank. Indeed
the squared Hilbert--Schmidt norm is at most one, so each rank is at
most $l^2$. Spectral projections are measurable by bounded functional
calculus. As $l$ varies these subspaces span the closure of the range.
For instance, projecting a countable dense family of continuous
functions and applying fiberwise Gram--Schmidt gives measurable
orthonormal frames, with zero vectors discarded. Sections with bounded
coefficients in these frames are dense in the corresponding $L^2$
subspaces by truncation. Finite sums of the resulting modules still
have finite rank. Thus it suffices that the ranges together be dense,
by the finite-rank criterion in \cite[Theorem 11.3.3 and Exercise 11.3]{JK}.

Normalize each kernel average by the integral of $K_m(y,\cdot)$
against $\nu_z$. This denominator is positive on the support of the
fiber law and is invariant almost everywhere, hence constant almost
everywhere by ergodicity. For a continuous function the normalized
averages tend to that function on the fiber support, by compatibility
of the fiber metric. Bounded convergence gives convergence in $L^2$.
At inverse limits the pullbacks of earlier factors generate the limit.
Thus the conversion preserves the upper bound on the rank, including
for a distal tower without a finite bound.

The same recurrence conclusion passes from ergodic systems to a law
whose almost every ergodic component has the stated property. For a
positive set $A$ a positive family of components gives $A$ positive
measure. Fix a list of polynomials and a lower bound on the time.
Each such component admits one of the countably many candidate times.
One time works on a positive family, and integration gives the assertion.
This also explains why the proof below can use ergodicity throughout.

\subsection{The finite problem}
A graph here is a finite directed graph. We use the chromatic number
of its underlying undirected graph. For a label function $\alpha$,
write $\Delta\alpha=\alpha(b)\alpha(a)^{-1}$ on the edge $a\to b$.
Both graphs in the next lemma act by central translations. This lets
us install all the labels at the same lower level of the tower.

\begin{lemma}[Two central graphs]\label{lem:joint}
For integers $q,m\ge2$ and $\delta>0$ there are graphs $G_1,G_2$ of
chromatic numbers exceeding $q$, finite products $L_1,L_2$ of special
unitary groups, labels $\alpha_i:V(G_i)\to Z(L_i)$, and a continuous
$f:L_1\times L_2\to S^3$ such that
\begin{equation}\label{eq:joint}
 \|f(\Delta\alpha_1\,u,\Delta\alpha_2\,v)-\zeta_m f(u,v)\|<\delta
\end{equation}
for all $u,v$ and every pair of directed edges, one from each graph.
\end{lemma}

We prove the lemma in Sections~\ref{sec:height}--\ref{sec:jointproof}.
The first graph advances one array index, while the second rotates
the values of all the arrays. The central realization of the first
operation will use two complex coordinates for each phase.
By Lemma~\ref{lem:center} and uniform continuity, if $c$ is central
of order $m$ in a finite product of special unitary groups, we can
instead take $f$ with values in that product and require
\begin{equation}\label{eq:jointgroup}
 f(\Delta\alpha_1\,u,\Delta\alpha_2\,v) f(u,v)^{-1}
 \quad\text{arbitrarily close to }c .
\end{equation}
We use bi-invariant metrics on these groups. For $c=1$ a constant
map and constant labels on complete graphs suffice.

\section[Central translations in a tower]{The tower and its central translations}\label{sec:tower}
Write $B=\widehat{\Z}$ for the inverse limit of the finite cycles
with addition by one, and put
\[
 X=B\times K_2\times\cdots\times K_N,\qquad
 K_j=\prod_{a=1}^\infty\SU(p_a),
\]
where every integer $\ge2$ occurs infinitely often among the $p_a$
and $p_1=2$. We call the individual group coordinates of each $K_j$
its slots. On $B$ use the translation-invariant ultrametric
given by the first factorial modulus of disagreement. Use summably
weighted bi-invariant metrics of bounded diameter on the group factors
and a product metric $d$ on $X$. For homeomorphisms use the complete
metric $d_{\mathrm H}$ of uniform convergence of maps and inverses.

\subsection{Finite changes of coordinates}
Start with $F_j=1$ at every level. At a finite stage $F_j$ is a
continuous function of $b,x_{j-1}$, using only a finite quotient
of $B$ and finitely many slots of $K_{j-1}$, with values supported
on finitely many slots of $K_j$. At level two only $b$ is used. Write
\[
 \Psi(b,x_2,\ldots,x_N)=\bigl(b,(F_j(b,x_{j-1})^{-1}x_j)_{2\le j\le N}\bigr),
 \qquad T_F=\Psi^{-1}D\Psi ,
\]
where $D$ adds one on $B$ and fixes all groups. The inverse of
$\Psi$ is computed in increasing order of $j$. For $r\in\Z$, the
output of $T_F^r$ has base $b+r$ and group coordinates
\begin{equation}\label{eq:tri}
 x_j'=F_j(b+r,x'_{j-1})F_j(b,x_{j-1})^{-1}x_j .
\end{equation}
Every multiple of a common period of the $F_j$ in $b$ therefore acts
identically on the physical group coordinates.

At a stage we replace $F_j$ by $F_j f$ on the right. The new
multiplier reads only $b$ and a finite block of \emph{fresh} slots
of $K_{j-1}$, meaning slots never previously used as inputs or outputs
or reserved as targets. The block may be empty. Outputs of $f$ may
use old slots. Every slot mentioned in a stage is subsequently
unavailable as a fresh input.

In the old coordinates $\Psi$, the new change is left multiplication
at level $j$ by $f^{-1}$ evaluated on the same base and fresh slots.
Those slots have identical physical and old coordinate values and
are fixed by $D$. Thus sufficiently small one-step variation of $f$
in $b$ makes the new transformation and its inverse as close to the
old ones as desired, by uniform continuity of $\Psi^{-1}$. This also
controls any prescribed finite list of iterates.

\subsection{Translations that remain fixed}\label{sec:stable}
For $c\in Z(K_j)$ of finite support, as soon as its slots are reserved put
\begin{equation}\label{eq:J}
          J_{j,c}=\Psi^{-1} L_{j,c}\Psi,
\end{equation}
where $L_{j,c}$ multiplies coordinate $j$ on the left by $c$.
This homeomorphism is unchanged by every later modification.
In the current coordinates a new multiplier reads only the base
and fresh slots, which $L_{j,c}$ fixes. When the output is at
level $j$, centrality gives commutation there as well. Each slot
is eventually reserved, for example by reserving the first $s$
slots of every level before stage $s$. A slot first used as a
fresh input is reserved \emph{after} that change.

At fixed $j$ the maps $J_{j,c}$ form a countable locally finite abelian
group, as one sees by evaluating any finite list at a common later
stage. They commute with all subsequent $T_F$. At the top level
$J_{N,c}$ is simply physical multiplication by $c$.

\subsection{The schedule and convergence}
Schedule infinitely many stages for each finite-support central target
at each level, including the identity, and infinitely many averaging
stages at each level. For level two schedule each pair of a target
and an item of Lemma~\ref{catalogue} infinitely often. These are
countably many requirements. At stage $s$ set $\epsilon_s=2^{-s}$,
$q_s=s+2$. Reserve the target before performing its stage.

\heading{The first group level.}
Given the item $(q,Y,o,d_Y,K,a,\eta)$ and the target $c$, choose
$P_0>s$ divisible by the old period and by a sufficiently large
factorial. Proposition~\ref{word} with the order of $c$ supplies
an odometer word of some period and a finite set $E_s\subset qP_0\N$,
with the property that for every $u\in K$ some $t\in E_s$ satisfies
$d_Y(a(u)^{t/q}o,o)<\eta$. Compose the word with the map of
Lemma~\ref{lem:center} for the support of $c$ to get the new
multiplier at level two. For $c=1$ use order two and the constant
map. We require
\begin{equation}\label{eq:task2}
 d_{\mathrm H}(T^t,J_{2,c})<\epsilon_s\qquad(t\in E_s).
\end{equation}
Indeed in old coordinates the new iterate adds $t$ to $b$, multiplies
the second coordinate by $f(b+t)f(b)^{-1}$, and fixes all others.
The base motion is small by divisibility. The ratio is uniformly
close to $c$ by \eqref{rotateword}, also giving the inverse estimate
by substitution. Uniform continuity of the old inverse coordinate
map now gives \eqref{eq:task2} with slack at this stage.
The separate estimate \eqref{slow} makes the change of the one-step
dynamics arbitrarily small. In the limit, for every nil-Bohr test
$W$, every neighborhood of $J_{2,c}$ contains $T^t$ for arbitrarily
large $t\in W$. This follows from \eqref{enough} and the repeated
schedule, with $\min E_s>s$.

\heading{Higher group levels.}
For a stage at $j>2$ place \emph{both} products $L_1,L_2$ of
Lemma~\ref{lem:joint}, with chromatic threshold $q_s$, in fresh
blocks of $K_{j-1}$. Append the multiplier $f(y)$ of \eqref{eq:jointgroup}
at level $j$, where $y$ is the pair of fresh blocks. Since $f$ has
no odometer dependence, the new change of coordinates commutes with
$D$ in the old coordinates. The finite-stage transformation itself is
unchanged. Reserve both blocks now. With $\gamma=\Delta\alpha_1\Delta\alpha_2$
in the two blocks, the newly defined $J_{j-1,\gamma}$ acts in the old
coordinates by
\[
 y\mapsto\gamma y,\qquad
 x_j^{\rm old}\mapsto f(\gamma y) f(y)^{-1}x_j^{\rm old}.
\]
All other old data are fixed. Choose the blocks far enough out to
make the first change negligible and the rotation error small enough
for uniform continuity of $\Psi^{-1}$. Uniformly over every pair of edges,
\begin{equation}\label{eq:taskj}
 d_{\mathrm H}\bigl(J_{j-1,\Delta\alpha_1}J_{j-1,\Delta\alpha_2},J_{j,c}\bigr)
 <\epsilon_s .
\end{equation}
Uniform closeness to the fixed homeomorphism $J_{j,c}$ suffices
for inverse closeness by uniform continuity of $J_{j,c}^{-1}$.
The relation is permanent. This is the reason both families of
labels can be used without adding another group level.

\heading{Passing to the limit.}
Require the change at each stage $s$ to have size $<2^{-s}$ in $d_{\mathrm H}$.
Having met the strict finite-time inequalities at this stage, choose
a radius $\rho_s>0$ about the map within which they persist.
Continuity of fixed iterates and stability of reserved translations
allow this. At each $t>s$ also require size $<2^{s-t-1}\rho_s$
for every previous $s$. The limit is a homeomorphism $T$ satisfying
all requirements. By \eqref{eq:tri} the multiplier at level $j$
is recovered by multiplying the output on the right by $x_j^{-1}$.
Dependence only on lower coordinates persists under uniform limits.
The inverse maps have the same triangular property, so each factor
transformation is a homeomorphism. This is a tower of isometric
extensions of rank at most $N$, counting the odometer as the first step.

\subsection{Averaging stages and strict ergodicity}
Let $\lambda$ be product Haar probability. Each $T_F$ preserves it
by triangularity, hence so does $T$. To force uniqueness, at an
averaging stage $s$ for level $j$ take $P$ divisible by the old
period and by $s!$. Append to $F_j$ a multiplier supported on
the first $s$ slots of $K_j$. On the cycle of order $MP$ use
\[
 g(b)=g_{\lfloor(b\bmod MP)/P\rfloor}.
\]
Choose the cyclic list $g_0,\ldots,g_{M-1}$ in the corresponding finite
product so its successive distances, including the closing step,
are arbitrarily small and its empirical law is arbitrarily close to
Haar. Indeed choose a finite list approximating Haar, join successive
points by finite chains in the connected group, and dwell at each
original point for the same sufficiently long time. Use the bounded
Lipschitz distance defined by tests with absolute value and
Lipschitz constant at most one.

For the new map, at times $aP$, $0\le a<M$, the lower group
coordinates and base residue modulo $s!$ are unchanged. At level $j$
the new physical values are
\[
 F_j(b,x_{j-1})\,g(b+aP)g(b)^{-1}F_j(b,x_{j-1})^{-1}x_j
\]
with $F_j$ the old function. The list is sampled up to fixed left and
right translations, which are isometries. Thus, uniformly in the
starting point, the empirical law of the lower data (base modulo $s!$
and the first $s$ slots of each lower group) and the first $s$ slots
at level $j$ is within $1/s$ of the product of the point mass on the
starting lower data and Haar on those $j$-slots. Choose the list with
error $<1/(2s)$ and preserve the $1/s$ estimate in the limit.
This condition is open in the transformation since only finitely
many iterates occur and the tests are uniformly Lipschitz.

Integrate these estimates against any $T$-invariant law and let
$s\to\infty$ along the stages for $j$. The truncation maps are
nonexpanding. On every fixed finite truncation the law at level $j$
is therefore Haar independently of the lower data, by bounded Lipschitz
tests. The base law is Haar by transitivity on every finite quotient.
Induction identifies the law with $\lambda$. It has full support,
and every nonempty closed invariant subset supports an invariant
probability. Thus $T$ is minimal and uniquely ergodic.

\section{Lifting simultaneous measurable returns}\label{sec:induct}
We prove a lifting lemma that will be used twice. The first application
selects two monochromatic edges in the graphs of Section~\ref{sec:statement}.
In the second application a sequence of powers in a compact group
serves the same purpose. We state both cases now so that the part
of the proof using finite rank is explicit.

\subsection{A return condition with a prescribed motion}\label{sec:motion}
Fix a homeomorphism $T$ of a compact metric witness space $X_{\rm w}$.
A test will ask that $T^t$ approximate some prescribed homeomorphism
while a second system supplies measurable returns at times depending
on $t$. We first arrange the time functions in a form stable under
the translations that enter the proof.

Write $[x]=\lfloor x+1/2\rfloor$. Call an integer expression
\emph{centered} if it is built from $t$ using sums, differences,
products and $[\sum_i c_iP_i]$ with real $c_i$. Each such expression
is admissible. A \emph{centered phase} is a finite real linear
combination of centered integer expressions. Products of phases expand
in the same form. A phase neighborhood is given by finitely many tests
\[
 \|\phi(t)\|_\T<\eta,\qquad\eta>0,
\]
on centered phases. For instance $\|P(t)/d\|_\T<1/d$ imposes $d\mid P(t)$.
Every phase neighborhood contains a nil-Bohr neighborhood of zero.
Indeed apply \cite[Proposition 7]{FarNil} to each expression and a
circle rotation, then use the triangle inequality and the product
of the finitely many nilsystems. In particular these tests have
simultaneous solutions in arbitrarily late positive tails.

It suffices to get returns for centered expressions with the freedom
to impose extra phase tests. Here are details of the reduction,
following \cite[Lemma 6]{FarNil}. An arbitrary integer generalized
polynomial is given, pointwise, by one of finitely many alternatives
$c+P$, $c\in\Z$ and $P$ centered. Expand sums and products, and
at a floor use the bounded integer remainder in
\[
 \lfloor b+\phi\rfloor=[\phi]+\lfloor b+\phi-[\phi]\rfloor .
\]
For an admissible polynomial the alternatives can be taken centered
on a phase neighborhood. Indeed multiplying an admissible input by
an unrestricted one gives alternatives $P(c+Q)$. For the shifted-floor
rule require $\|\phi\|_\T<\min(\theta,1-\theta)$ for each possible
argument without the constant. Then $\lfloor\theta+\phi\rfloor=[\phi]$
there. The remaining ideal operations follow by addition and negation.
Ask for returns along all alternatives simultaneously.

\begin{definition}\label{def:good}
A homeomorphism $d$ is \emph{good for} an ergodic test system
$(Y,\nu,R)$ if for every neighborhood $O$ of $d$ in
$\operatorname{Homeo}(X_{\rm w})$, every phase neighborhood $W$,
every $M\ge1$, every $\nu(A)>0$ and every finite list of centered
integer expressions $p_i$, there is $t\in W\cap\N$, $t\ge M$, with
\[
 T^t\in O,\qquad \nu\left(A\cap\bigcap_i R^{-p_i(t)}A\right)>0.
\]
The topology here is uniform convergence of maps and inverses.
\end{definition}

For each system the good motions form a closed set, since one can
first shrink $O$ around an approximating good motion. We will use
this observation in the cyclic case of the next lemma.

\begin{lemma}[Lifting through a compact extension]\label{lem:liftcompact}
Let $D$ be a countable group of homeomorphisms of $X_{\rm w}$ all
good for an ergodic system $(Z,\nu,S)$. Let $Y$ be an ergodic compact
extension of $Z$.
\begin{enumerate}
\item Suppose there are pairs of finite directed graphs with both
chromatic numbers tending to infinity and their vertices labeled
in $D$. If products of two directed label differences in the given
order, one per graph, converge uniformly over all pairs of edges to $J$,
then $J$ is good for $Y$.
\item Suppose $D=\langle T\rangle$, the positive powers are dense in
the closure of $D$, and for every element $k$ of a compact metrizable
group there are positive $s_j\to\infty$ with $T^{s_j}\to T$ and
$k^{s_j}\to1$. Then every member of $D$ is good for $Y$.
\end{enumerate}
\end{lemma}

A close pair in a limiting fiber need not give a positive intersection
of measurable sets. We will record the fiber multipliers that occur
on positive-measure parts of \emph{every} prescribed base set. The
difficulty with composing the corresponding times is already visible
for squares. If the first time is $t$, the second step must use
$s^2+2ts$ to reach $(t+s)^2$. Thus the list at the second step
depends on the first time. We embed these lists into one lattice of
rows. After passing to a compact quotient, the induced changes of
row will have trivial limiting action.

\subsection{Finite lists closed under translation}\label{sec:translists}
Adjoin the expression $t$ throughout so that the lattice below has
positive rank. From the requested centered expressions we will
construct a finite column $P=(P_1,\ldots,P_l)^{\mathsf T}$ of centered
expressions and a lower unitriangular integer matrix $A(t)$ whose
strictly lower entries are centered expressions. On a common phase
neighborhood, each requested expression agrees with a fixed integer
combination of the list. The identities we need are
\begin{equation}\label{eq:transidentity}
 P(t+s)=P(t)+A(t)P(s),\qquad A(t+s)=A(t)A(s).
\end{equation}
When we say an integer is \emph{sufficiently small in the phase tests},
we mean membership of such a neighborhood, with no bound on the
absolute value of the integer. The quantifier is essential. The
identities hold when $t$ passes finitely many centered phase tests
and then $s$ passes finitely many more, possibly depending on $t$.
We can also require \eqref{eq:transidentity} simultaneously for
finitely many lists.

For example, for the column $(t,t^2)^t$ the lower left entry of
$A(t)$ is $2t$. For $(t,[\alpha t],t[\alpha t])^t$ the last row is
$([\alpha t],t,1)$ when the two rounding errors are sufficiently
small. We now prove the general form, without assuming formal
independence of the expressions. Expand sums and differences by
linearity. For a product $FG$ use
\[
 (FG)(t+s)-(FG)(t)=F(t)\Delta G+G(t)\Delta F+\Delta F\Delta G,
 \qquad \Delta F=F(t+s)-F(t).
\]
Give an expression a degree by starting at one for $t$, adding degrees
for products and taking the maximum for sums and roundings. We claim
that the increment of $P$ is $P(s)$ plus terms $b(t)D(s)$ with
centered integer $b,D$ and $\deg D<\deg P$. The product formula
has exactly this form by induction.

For a rounding $P=[\phi]$ with $\phi=\sum_i c_iF_i$, write the
already expanded increment as
\[
 \phi(t+s)-\phi(t)=\phi(s)+\sum_{i,j} c_i b_{ij}(t)R_{ij}(s).
\]
Require $\|\phi(t)\|_\T<1/8$. Once $t$ is fixed, require
$\|\phi(s)\|_\T<1/8$ and
$\sum_{i,j}|b_{ij}(t)|\,\|c_i R_{ij}(s)\|_\T<1/8$. Finitely many
phase tests suffice. The total rounding error is then less than $3/8$,
and integrality of $b_{ij}(t)$ gives
\[
 P(t+s)-P(t)=P(s)+\sum_{i,j}b_{ij}(t)[c_i R_{ij}(s)] .
\]
This proves the claim. Add all the lower-degree expressions in $s$
to the list and expand their increments in turn. Degrees decrease at
each round, so we obtain a finite list.

\heading{Removing relations.}
We now arrange the matrix identity. Regard functions of $s$ as equal
if equal whenever some finite list of centered phase tests holds.
These germs are well defined since phase neighborhoods form a filter
base and each meets every positive tail. They are closed under the
iterated translation just used. More precisely if $t$ is sufficiently
small in the phase tests then for $s$ sufficiently small in the phase
tests depending on $t$, any prescribed test also holds at $t+s$.
This follows by the first expansion and by requiring smallness modulo
one of the finitely many real linear combinations in $s$ with $t$
fixed. Thus a germ relation persists under translation in this order.

The subgroup generated by the finite list of germs is a finitely
generated torsion-free abelian group. Use a basis adapted to the
saturated filtration by degrees in the list, taking integer
combinations of the list as representatives. Saturation means
intersecting with the rational span of each lower layer. For fixed
$t$ send each representative $F$ to the germ of $s\mapsto F(t+s)-F(t)$.
These increments induce an endomorphism of the group for all $t$ in
a suitable phase neighborhood. Indeed the kernel of the map from the
free abelian group on this finite list onto the germ group is finitely
generated. For each generating relation, the original linear combination
vanishes at $t$ and also at $t+s$ for $s$ sufficiently small in the
phase tests depending on $t$. Thus its increment vanishes as a germ.
Finitely many such requirements can be imposed at once. The lower-degree
expansion shows that this endomorphism acts as the identity on the
successive quotients. This persists under saturation because a
multiple of the difference already lies in the lower layer.
In basis coordinates the entries off the diagonal are integer
combinations of the former centered coefficients. This proves the
first identity in \eqref{eq:transidentity} for $t$ in a suitable phase
neighborhood and then for $s$ in a further one depending on $t$, with
every originally requested expression an integer combination on a
phase neighborhood.

To check the second identity, expand $P(t+s+u)$ in the two associations
for successively small $t,s,u$ in the phase tests. Subtracting gives
\[
 \bigl(A(t+s)-A(t)A(s)\bigr)P(u)=0
\]
as a germ in $u$, so independence of the basis germs forces the matrix
difference to vanish. When $u$ follows $s$, one may require $s+u$ to
lie in the finitely many neighborhoods required for the fixed $t$ by
the same filter property. We henceforth use this basis list.

\subsection{The attainable configurations}\label{sec:attainable}
Fix the extension in Lemma~\ref{lem:liftcompact}. By the compact
extension theorem and Mackey reduction we can work on an ergodic compact
group cover of this last extension, with skew action
$(z,u)\mapsto(Sz,C(1,z)u)$, group $K_0$ compact metrizable with
Haar measure. For the compact extension theorem and Mackey--Zimmer
reduction see \cite[Theorem 12.2.3, Lemma 12.2.5 and Proposition 12.3.1]{JK}.
More explicitly, start with the homogeneous skew product, take an
ergodic component of the full group skew product projecting to the
given ergodic law on the homogeneous extension, then apply the group
version of Mackey reduction to that component. The component projects
to the given law for almost every choice, by extremality of that law.
In the reduced coordinates its fiber law is Haar on a compact subgroup,
and the map onto the given extension still commutes with projection
to $Z$. This gives the required ergodic group cover over the same base.
Pull back the test set. We may use a compact Lie quotient $K$ to test
whether the cocycle is near the identity. Indeed, by Peter--Weyl
finitely many matrix representations detect any prescribed identity
neighborhood in $K_0$. The quotient skew product remains ergodic.
Denote the projected cocycle by $C$. Write $C(m,z)$ for the multiplier
at time $m$, so that $C(m+n,z)=C(m,S^n z)C(n,z)$. We fix versions on
a common invariant conull set. The quotient will be chosen to fit the
sections of the particular set under test.

Put $\Lambda=\Z^{1\times l}$, $p_a(t)=aP(t)$, $X=K^\Lambda$.
Let $\sigma_v x(a)=x(a+v)$. For a lower unitriangular integer matrix
$A$ put $\rho_A x(a)=x(aA)$. Thus $\rho_A\rho_B=\rho_{AB}$. Write
$R_t=\rho_{A(t)}$. In what follows, the image of a compact set under
$R_t$ is taken in the hyperspace of nonempty compact sets with
Hausdorff topology.

We use ultrafilters on $\N$ as in Hindman and Strauss~\cite{HindStrauss}.
A property holds for $p$-many $t$ when its set of parameters belongs
to $p$. We use the convention
\[
 B\in p+q\quad\Longleftrightarrow\quad
 \{t:\{s:t+s\in B\}\in q\}\in p .
\]
Thus $s$ may depend on $t$. This makes $\beta\N$ a compact right
topological semigroup. Every nonempty compact subsemigroup has a
minimal idempotent. For $d\in D$ use the following compact set
$\mathcal S_d$ of ultrafilters.
\begin{enumerate}
\item All tails and all centered phase neighborhoods belong to $p$,
and $p\text{-}\lim T^t=d$.
\item For every positive base set $B$ and finite $F\subset\Lambda$,
the times with a positive return of $B$ at zero and every $p_a(t)$,
$a\in F$, belong to $p$.
\end{enumerate}
These sets are nonempty. For finitely many positive base sets, take a
common positive set with a translate inside each of them. Such translates
exist by ergodicity, since the orbit saturation of each set is conull
and the choices of shifts are countable. Apply goodness of $d$ for
the base to this common set. Each successful intersection transports
to the original sets by the corresponding fixed shifts. Compactness of
the ultrafilter space now applies to the family of requirements. Each
condition is closed in the ultrafilter space. The inclusion
$\mathcal S_d+\mathcal S_{d'}\subset\mathcal S_{dd'}$ follows from
\eqref{eq:transidentity}. Given a first return at $t$, require a return
of its positive success set at $p_{aA(t)}(s)$ for $a\in F$. The
phase conditions are preserved by the translation argument of
Section~\ref{sec:translists}. Uniform convergence in the witness is
preserved by continuity of multiplication in the homeomorphism group.

For $p\in\mathcal S_d$ define the set $E_p\subset X$ of attainable
configurations. A configuration $x$ belongs to $E_p$ precisely when
the following holds. For every finite $F\subset\Lambda$ containing
zero, every $\epsilon>0$, and every positive base set $B$, for
$p$-many $t$ there is a positive-measure set of $z\in B$ such that
for every $a\in F$
\begin{equation}\label{eq:attain}
 S^{p_a(t)}z\in B,\qquad
 d_K(C(p_a(t),z),x(a)x(0)^{-1})<\epsilon .
\end{equation}
Use a bi-invariant metric. These are closed conditions on $x$ when
all tolerances are used.

\heading{Nonemptiness and symmetries.}
For a given finite list $B_i$ and accuracy, choose integers $k_i$
and a common positive $B$ with $S^{k_i}B\subset B_i$ and $C(k_i,\cdot)$
uniformly close to $1$ on $B$, modulo null sets. To do so intersect
$Z$ times a small ball at $1$ with the orbit saturations of the
products of $B_i$ and the same ball. Each saturation is conull by
ergodicity of the group extension. One tuple of shifts gives positive
intersection, and projection of the positive sections works. For
every successful return of $B$, transport its multipliers by
\[
 C(m,S^{k_i}z)=C(k_i,S^m z)C(m,z)C(k_i,z)^{-1}.
\]
Thus the same approximation works on each $B_i$ up to the chosen
error. For each of the $p$-many first returns on $B$, a finite cover
of $K^F$ by arbitrarily small balls gives one ball containing the
tuple on a positive-measure part of the return set. The ultrafilter
selects one such ball for $p$-many times. We may take its center to
have identity in slot zero by using the subspace of normalized tuples.
This proves finite satisfiability to arbitrary precision. Taking closures
with half the requested tolerances and using compactness gives
$E_p\ne\varnothing$.

Right multiplication by constant configurations preserves
\eqref{eq:attain}. Replacing $z$ by $S^{p_v(t)}z$ and testing the
translated list together with $0$ and $v$ gives $\sigma_v E_p=E_p$.
Also $E_p$ is invariant under left multiplication by constants.
For the latter it suffices to realize conjugation of every tuple by
any $k\in K$. Given $B$, ergodicity between base times a small ball at
$1$ and $B$ times a small ball at $k$ supplies a shift $j$ and positive
base set $B'$ with $S^j B'\subset B$ and $C(j,z)$ close to $k$ there.
Use the displayed formula on returns of $B'$. This proves the claimed
conjugation invariance.

\heading{Composing the two returns.}
For a compact nonempty $L\subset X$ and $p\in\bigcup_d\mathcal S_d$ write
\[
 R_pL=p\text{-}\lim_t R_t L
\]
in the hyperspace. This operation commutes with set products and
inversion, preserves inclusion, and takes shift-invariant compact sets
to shift-invariant ones. For $p,q\in\bigcup_d\mathcal S_d$, equation
\eqref{eq:transidentity} gives $R_{p+q}=R_pR_q$ on compact sets.
This equality uses continuity only for the inner limit with $t$
already fixed. No continuity of $R_p$ on the hyperspace is asserted.

The fundamental inclusion is
\begin{equation}\label{eq:compose}
 E_p\,(R_pE_q)\ \subset\ E_{p+q}.
\end{equation}
Fix $x\in E_p,\ y\in R_pE_q$, a positive base set $B$, a window
$F$ and an accuracy. For $p$-many $t$ there is a positive subset
$B_t$ of $B$ witnessing \eqref{eq:attain} for $x$, and at the same
time some $y_t\in E_q$ has $R_ty_t$ close to $y$ on $F$. Use the left
and right symmetries to take the second configuration to be
$x(0)y_t x(0)^{-1}$. With $t$ fixed, apply \eqref{eq:attain}
for $q$ to the base set $B_t$ and the rows $aA(t)$, $a\in F$.
For $q$-many $s$ we get a positive set of $z$ with both $z$ and
all $S^{p_{aA(t)}(s)}z$ in $B_t$.

Indeed put $m=p_a(t)$, $n=p_{aA(t)}(s)$. By \eqref{eq:transidentity}
the desired time is $m+n$. On the selected set the cocycle identity
gives, to arbitrarily small error,
\begin{align*}
 C(m+n,z)&=C(m,S^nz)\, C(n,z)\\
 &\simeq x(a)x(0)^{-1}\bigl(x(0)y(a)y(0)^{-1}x(0)^{-1}\bigr)\\
 &=(xy)(a)(xy)(0)^{-1}.
\end{align*}
The shifted point $S^nz\in B_t$ is essential for the first multiplier.
By bi-invariance the errors add. This proves \eqref{eq:compose}.

\subsection{A common idempotent and the cosets}
Choose a minimal idempotent $e$ of the compact semigroup
$\mathcal S_1$. Set
\[
 \mathcal G_d=e+\mathcal S_d+e,\qquad
 \mathcal G=\bigcup_{d\in D}\mathcal G_d .
\]
These nonempty sets are disjoint for different $d$, by uniqueness
of the limit in the witness. Their union is a monoid with identity $e$
and has a surjective homomorphism $\pi:\mathcal G\to D$. The fiber
$\mathcal G_1$ is a group by the minimal idempotent theorem
\cite[Chapter 2]{HindStrauss}. In fact $\mathcal G$ is a group, even
when $D$ is infinite cyclic. Write its operation multiplicatively.
For $g\in\mathcal G_d$, take any $h\in\mathcal G_{d^{-1}}$. Then
$gh,hg\in\mathcal G_1$, so $h(gh)^{-1}$ and $(hg)^{-1}h$ are
respectively a right and a left inverse of $g$. They coincide.
No topology on this algebraic group will be needed.

The identity configuration belongs to $E_e$. For any finite list
apply admissible polynomial IP recurrence in the full compact extension
to $B$ times a small ball at $1$. A set is IP if it contains all
nonempty finite sums from an infinite sequence of positive integers.
Every member of an idempotent ultrafilter is IP, and a set meeting
every IP set must belong to that ultrafilter. Thus the good times
belong to $e$. Here we use the IP recurrence theorem of Bergelson,
H{\aa}land Knutson and McCutcheon~\cite{BHKM}, also a consequence
of \cite[Theorem 1.1]{ZK}. Taking the zero polynomial as one of
the times, the fiber positions in the ball force the multipliers
to be close to $1$. This argument is used only at the idempotent.

For $g\in\mathcal G$ define
\[
 H=R_eE_e,\qquad L_g=R_eE_g,\qquad H_g=R_gH .
\]
Applying \eqref{eq:compose} and then $R_e$ gives
\[
 L_g\subset E_g,\qquad L_g\,R_gL_h\subset L_{gh},\qquad R_eL_g=L_g .
\]
Indeed $E_e(R_eE_g)\subset E_g$, and $1\in E_e$. For the second
inclusion apply $R_e$ to $E_gR_gE_h\subset E_{gh}$ and use
$R_eR_g=R_gR_e=R_g$. In particular $H=L_e$ is a nonempty closed
subsemigroup of the compact group $X$, hence a subgroup. It contains
every constant configuration and is shift-invariant. So is the
subgroup $H_g$. The relations give
\[
 HL_g\subset L_g,\quad L_g H_g\subset L_g,\quad
 L_g(R_gL_{g^{-1}})\subset H,\quad (R_gL_{g^{-1}})L_g\subset H_g .
\]
For the last relation apply $R_g$ to the reverse product. Choosing
any $b_g\in L_g$ and any member of $R_gL_{g^{-1}}$, the last two
inclusions put $L_g$ inside a single right coset of $H$ and a single
left coset of $H_g$. The first two give equality, hence
\begin{equation}\label{eq:bothcosets}
 L_g=Hb_g=b_g H_g,\qquad H_g=b_g^{-1}Hb_g .
\end{equation}
We next show $H_g=H$ and that reindexing fixes every such coset in
the ultrafilter limit. The conjugating configuration in
\eqref{eq:bothcosets} need not be constant.

\subsection{Fixing the subgroup}
We use the descending chain condition and the finite type theorem
of Kitchens and Schmidt \cite[Theorem 3.2 and Corollary 3.8]{KitSch}.
For each closed shift-invariant subgroup $H'\le K^\Lambda$ there is
a finite window $F\subset\Lambda$ such that
\[
 x\in H'\quad\Longleftrightarrow\quad
 \pi_F(\sigma_v x)\in\pi_F H'\quad\text{for every }v\in\Lambda,
\]
where $\pi_F$ restricts a configuration to $F$. The descending chain
condition is for closed shift-invariant subgroups, with no assumption
of normality.

\heading{Nearby subgroups.}
If $U\le K^F$ is closed and contains the diagonal copy of $K$, then
every closed subgroup $V$ containing that diagonal and contained in
a sufficiently small neighborhood of $U$ is contained in $U$. Here
is a proof. On the homogeneous manifold $K^F/U$ use the quotient of
a bi-invariant Riemannian metric. The $V$-orbit of the origin is in
a small ball. The function $z\mapsto\int_V d(z,vU)^2\,dv$ is
$V$-invariant and has a unique minimum near the origin, fixed by $V$.
Indeed one may restrict to the component of the origin, preserved
by $V$ for small enough error. Outside three times the radius the
function exceeds its value at the origin. In a sufficiently small
convex normal ball the squared distance to every point of the smaller
ball has positive definite Hessian, by smoothness near the diagonal.
Thus there is a unique minimizer, also when the component is a point.
Write it as $\exp(X)U$ with $X$ small and perpendicular to
$\operatorname{Lie} U$. The diagonal fixes it, so uniqueness of the
slice coordinate gives $\operatorname{Ad}(k)X=X$ for every diagonal
$k$. Hence each component of $\exp X$ is central in $K$, and the
stabilizer of this point is exactly $U$. This proves the assertion
for disconnected groups too.

Consequently when shift-invariant subgroups containing the constants
converge in the hyperspace to such a subgroup $H'$, they are
eventually contained in $H'$. Apply the preceding paragraph on its
determining window, then translate the window. From $R_g H=H_g$
and $R_{g^{-1}}H_g=H$ obtain
\[
 R_t H\subset H_g\quad(g\text{-many }t),\qquad
 R_s H_g\subset H\quad(g^{-1}\text{-many }s).
\]
For any such $t,s$, the automorphism $R_sR_t$ sends $H$ into itself.
Iteration gives a descending chain of shift-invariant subgroups,
since a lattice reindexing normalizes the shifts. By the descending
chain condition and invertibility it sends $H$ onto $H$. Both
displayed inclusions are equalities.

\heading{Congruences.}
Every subgroup of the group $\mathcal U$ of lower unitriangular
integer matrices is closed in the topology of entrywise congruence
modulo all integers. One elementary proof orders the strictly lower
positions by increasing distance from the diagonal. In the subgroup
with all previous entries zero the current entry is a homomorphism
to $\Z$. For a subgroup $B$ in this tail group its image is $d\Z$.
If a sequence in $B$ converges to an integer matrix in congruences,
the limit entry belongs to $d\Z$. When $d>0$, divide the entries by
$d$, which preserves congruence convergence by testing multiples of
$d$. Remove the corresponding powers of one fixed lift of $d$,
including from the limit. The powers converge in every finite
congruence quotient since their exponents do. When $d=0$ no removal
is needed. Induction in the next tail proves closedness. The
topology is metrizable, so sequences suffice. Cosets have the same
property. In particular, if $A(t)$ lies in a subgroup $B$ on an
ultrafilter and converges to $1$ in congruences, it lies on that
ultrafilter in every prescribed finite-index subgroup of $B$,
by excluding the other finitely many cosets.

Now $\{A\in\mathcal U:\rho_AH=H_g\}$ is a coset of the stabilizer
of $H$, and contains $A(t)$ for $g$-many $t$. Every entry below the
diagonal tends to zero modulo every positive integer by the centered
phase requirements on $g$. The coset contains $1$. We have proved
\begin{equation}\label{eq:fixH}
 H_g=H,\quad g\text{-}\lim R_tH=H,\qquad
 A(t)\in\Gamma:=\{A\in\mathcal U:\rho_AH=H\}\quad(g\text{-many }t).
\end{equation}

\subsection{Fixing the cosets}
Write $N=N_X(H)$ for the normalizer and let $L$ be the preimage
in $N$ of the common fixed group of the shifts on $N/H$. Thus
$H\triangleleft L$, and $L$ is a closed shift-invariant subgroup.
The quotient $Q=L/H$ is compact Lie. Indeed on a determining
window $F$ of $H$, the map
\[
 Q\longrightarrow (\pi_F L)/(\pi_F H)
\]
is an isomorphism. It is surjective, and if the window of $x\in L$
is in $\pi_F H$, then every translate has the same property because
$\sigma_v x\in xH$. This proves injectivity.

\heading{Torsion in the quotient.}
The identity component $Q^0$ is a central torus. In the finite-window
description take a tangent vector of $Q$ and lift it to
$\operatorname{Lie}(\pi_F L)$. Average the lift under conjugation
by diagonal $K$. This does not change its projection since the diagonal
belongs to $\pi_F H$. The average exponentiates to elements central
in $K^F$, proving the assertion. In particular each component
contains a torsion point. If $q^m\in Q^0$, multiply $q$ by a central
$m$-th root of $q^{-m}$ in $Q^0$. For each $m$ the set of solutions
of $x^m=1$ is finite since this holds in a torus and there are
finitely many components. The group $\Gamma$ preserves $L$, since
it preserves $H$ and normalizes the shifts. Its induced action on
each of these finite sets is trivial on a finite-index subgroup.
By \eqref{eq:fixH} and the congruence argument, the action of $R_t$
on each fixed torsion point is the identity for $g$-many $t$.

\heading{The connected component.}
Here congruences alone would be insufficient. The aim is to express
the differential of a reindexing on the quotient by ordinary
polynomials in the matrix entries. For this we will keep only finitely
many terms in a Taylor expansion in the shift variables. Put
$\mathfrak k=\operatorname{Lie}K$. For $B=H,L$ write
$V_B\subset\mathfrak k^\Lambda$ for the space of sequences whose
projection on every finite window $W$ lies in $\operatorname{Lie}(\pi_W B)$.
These are closed shift-invariant vector spaces. They project onto the
indicated Lie algebras because the finite-window group maps are onto,
hence so are their differentials, and we can exhaust the lattice by
finite windows. Differentiating the determining-window isomorphism gives
\[
 V_L/V_H\simeq\operatorname{Lie}Q.
\]
For the kernel, if a vector projects into $\operatorname{Lie}(\pi_F H)$,
exponentiate it at every real parameter coordinatewise. The resulting
elements of $L$ are in $H$ by the window isomorphism. This is precisely
membership in $V_H$. Shifts are trivial on the quotient and the
isomorphism intertwines the induced reindexings.

Let $M=\R[\Lambda]\otimes\mathfrak k^*$, the finite-coordinate
functionals, and $I$ the augmentation ideal in the Laurent polynomial
ring $\R[\Lambda]$. Let $B_H,B_L$ be the respective annihilators of
$V_H,V_L$ in $M$. They are submodules, and
\[
 (\operatorname{Lie}Q)^*=B_H/B_L,\qquad IB_H\subset B_L .
\]
In fact a functional on the quotient lifts through its finite-window
realization to a finite-coordinate functional vanishing on $V_H$,
with ambiguity exactly $B_L$. The inclusion follows since each shift
minus the identity takes $V_L$ into $V_H$. For some fixed $m$,
\begin{equation}\label{eq:artinrees}
 B_H\cap I^m M\ \subset\ IB_H .
\end{equation}
This is Artin--Rees. Explicitly the graded module
$\bigoplus_{j\ge0}(B_H\cap I^jM)u^j$ is a submodule of the finite
Rees module of $M$ over the Noetherian ring $\R[\Lambda][Iu]$.
Taking $m$ greater than the degrees of finite homogeneous generators
proves \eqref{eq:artinrees}.

Thus the tangent dual is a subquotient of the finite-dimensional
space $M/I^m M$ for the reindexings in $\Gamma$. On finite-coordinate
functionals the pullback sends a slot $a$ to $aA$, so on this space
its matrix entries are polynomials in the entries of $A$. Indeed
in variables $z_i=1+w_i$ each monomial $z^{aA}$ is expanded by the
binomial formula modulo terms of degree at least $m$ in $w$, including
for negative exponents. Choosing fixed lifts and linear projections
shows the same polynomial assertion for the tangent dual and its
transpose on $\operatorname{Lie}Q$, for $A\in\Gamma$. At the identity
matrix the action is the identity.

Use lattice coordinates on the Lie algebra of the central torus $Q^0$.
For each fixed vector, its displacement under this differential at
$A(t)$ has entries which are real centered phases, since the strictly
lower entries are centered and the constant term of the displacement
vanishes. The phase conditions on $g$ make these displacements tend
to zero modulo the lattice. Exponentiating and using the torsion
representatives proves
\begin{equation}\label{eq:fixcosets}
 g\text{-}\lim_t \rho_{A(t)}q=q\qquad(q\in Q),
\end{equation}
where the action on the quotient is used on the member of $g$
specified by \eqref{eq:fixH}. No uniform convergence over $q$ is needed.

Each $L_h$ from \eqref{eq:bothcosets} is a shift-invariant coset of
$H$ in its normalizer, hence represents a point of $Q$. By
\eqref{eq:fixcosets}, $R_g L_h=L_h$, since taking a coset as a compact
subset is continuous. It follows from $L_g R_g L_h\subset L_{gh}$
and nonemptiness that the map $g\mapsto L_g$ into $Q$ is a
homomorphism. The attainable set contains the entire coset by
$L_g\subset E_g$.

\subsection{Selecting a simultaneous fiber return}
\begin{proof}[Completion of the proof of Lemma~\ref{lem:liftcompact}]
Fix the positive set $A$ in the full $K_0$-extension, pulling it back
from the homogeneous extension. Choose a positive base set $B$ on
which the fiber sections $A_z$ are all within $\delta$ in measure of
a fixed measurable $A_*\subseteq K_0$ of Haar measure $b>0$, with
$2(k+1)\delta<b$. To do so, first bound the section measures below
by a positive number on a positive set, then choose $\delta$ with
that lower bound in place of $b$. Cover the sections in the separable
measure algebra by countably many balls of radius $\delta/2$ and
use an actual section in a ball of positive preimage as center.
Here $k$ includes all requested alternatives.

Choose an identity neighborhood in $K_0$ on which left translation
moves $A_*$ by less than $\delta$ in measure, using continuity
of translation on $L^1$. Choose the compact Lie quotient $K$ in
Section~\ref{sec:attainable} so that an identity neighborhood in
$K$ pulls back inside this neighborhood. Apply the construction
above with this quotient. We will choose the successful subset of
$B$ last.

Let $F$ contain zero and all rows needed for the requested expressions.
By openness of $L\to Q$, there is an identity neighborhood $V$ in
$Q$ such that each coset in $V$ contains a configuration with
$x(a)x(0)^{-1}$ sufficiently close to $1$ for all $a\in F$. Here and
below take enough slack for a further error in \eqref{eq:attain}.
Write $\psi(g)=L_g\in Q$. For a desired witness neighborhood $O$
we need only find $g\in\mathcal G$ with
\begin{equation}\label{eq:chooseg}
 \pi(g)\in O,\qquad\psi(g)\in V.
\end{equation}

\emph{Graph case.} Cover $Q$ by finitely many sets so small that
the product of two directed differences of same-cell pairs belongs
to $V$. Choose a sufficiently late pair of graphs, with both
chromatic numbers exceeding the cover size and all paired products
in $O$, a neighborhood of $J$. For each vertex choose a lift of
its label through $\pi$ and use as its color a cell containing the
image under $\psi$. A monochromatic edge in each graph gives the
required $g$ by taking the product of the two lifted differences.
Both maps in \eqref{eq:chooseg} are homomorphisms, so the two
conditions hold for that same product.

\emph{Cyclic case.} Choose $h\in\mathcal G$ with $\pi(h)=T$ and
apply the hypothesis to $k=\psi(h)$ in $Q$. For every fixed $a\in\N$,
\[
 \pi(h^{as_j})=T^{as_j}\longrightarrow T^a,\qquad
 \psi(h^{as_j})=k^{as_j}\longrightarrow 1 .
\]
This gives \eqref{eq:chooseg} for every neighborhood $O$ of $T^a$.
The passage from positive powers to $D$ follows by closedness of
the set of good motions and density of the positive powers.

In either case a representative $x$ as above belongs to $L_g\subseteq E_g$.
Condition \eqref{eq:attain} holds for $g$-many times on the chosen
$B$. Intersect with the extra phase tests, the row identities of
Section~\ref{sec:translists}, the lower time bound and the witness
condition $T^t\in O$, all belonging to $g$. For a resulting $t$, on
a positive-measure set of base points all the relevant sections lie
over $B$, and the multipliers in $K_0$ move $A_*$ by less than
$\delta$ in measure. Each translated section therefore differs from
$A_*$ by less than $2\delta$ in measure. The intersection in each such
fiber has measure at least $b-2(k+1)\delta>0$. Integrating proves
the lemma.
\end{proof}

\subsection{Completion of the finite-rank separation}
We now prove Theorem~\ref{thm:main}, subject only to Lemma~\ref{lem:joint}.
At level two every $J_{2,c}$ is good for every rank-one ergodic
system. Indeed such a system is a compact rotation. To make the
measure of a simultaneous intersection positive, it suffices to
move the given set by less than $\nu(A)/(k+1)$ in measure at each
of the $k$ times. Finitely many characters test a sufficiently
small neighborhood of the identity in the rotation group. If a
character takes the translating element to $e(\alpha)$, its test
at time $p_i(t)$ is a centered phase test on $\alpha p_i(t)$.
The intersection with all the additional tests contains a nil-Bohr
neighborhood. The level-two schedule \eqref{eq:task2} supplies
arbitrarily large parameters there with $T^t$ as close to $J_{2,c}$
as prescribed. This includes the one-point system and the identity target.

Assume at level $j-1$ that all finite-support translations are good
for every ergodic system of rank at most $j-2$. Fix a system of
rank at most $j-1$ and view its last step as a compact extension,
allowing trivial steps. Apply Lemma~\ref{lem:liftcompact}(1) to
the group of translations at level $j-1$. Relation \eqref{eq:taskj}
supplies precisely its graph hypothesis for each $J_{j,c}$. Thus
these motions are good one rank higher. Induction reaches $j=N$.

In particular $J$, multiplication by $-I_2$ in the first top slot,
is good at rank $n$. Every sufficiently close positive power belongs
to $D_n^{\rm dist}$ by \eqref{eq:answer}, and the reduction in
Section~\ref{sec:motion} gives the admissible families. The open
set specified after \eqref{eq:answer} has positive product Haar
measure. If the witness had measurable rank at most $n$, taking
$q_1(t)=t$ would contradict its nonreturn. Its measurable rank is
at most $n+1$ by Section~\ref{sec:statement}, so both the measurable
and topological ranks are exactly $n+1$.

\section{An array and a local height}\label{sec:height}
We now prove the finite input for Theorem~\ref{thm:main}. The array
below will be used in two different ways. Where its values stay away
from zero we can normalize them and use their rotations. Near an
address at which some entry is small we will instead use a real
function that counts the signed steps of the first graph to high
accuracy. The probability estimate has to be uniform enough for
the dimension of the output to be chosen before the prime governing
the second graph.

\subsection{Approximating a scalar rotation by a central translation}
\begin{lemma}\label{lem:scalar}
For any angle $\theta$ in turns and any $\eta>0$ there are a finite
product $L$ of special unitary groups, $c\in Z(L)$, and continuous
$w:L\to S^3\subset\C^2$ with
\[
 \|w(cg)-\exp(2\pi i\theta)w(g)\|<\eta .
\]
\end{lemma}
\begin{proof}
In the proof of Lemma~\ref{lem:nearflip} take $p,p+1$, $M=p(p+1)$,
$c=(\zeta_p I_p,\zeta_{p+1} I_{p+1})$, and replace the starting
frequency by $k$ nearest $M\theta$. With $z,y$ the first columns
indexed from zero, take
\[
 F_j=\sum_{a+b=j}z_a^{u_j}y_b^{v_j},\quad 0\le j\le 2p-1,\qquad
 (p+1)u_j+pv_j\equiv k+j\pmod M
\]
with positive exponents. At the sum of the first two nonzero indices
only one term is nonzero. Distinct frequencies give
$\sum|F_j(g)|^2\le A(g)^2$ with
$A(g)=\max_{0\le t<M}|\sum_j F_j(c^tg)|>0$.
For $a=\sum F_j/A$, Cauchy--Schwarz yields
\[
 |a(cg)-\exp(2\pi i\theta)a(g)|\le 2\pi(2p)^{3/2}/M=o(1).
\]
Take continuous $\varphi:[0,1]\to[0,1]$ equal to one up to $1/2$
and zero at $1$. Put
\[
 h(g)=\sum_{t=0}^{M-1}\prod_{s=1}^t\varphi(|a(c^{-s}g)|).
\]
The empty product is one. Every orbit contains a point with $|a|=1$,
so $h(cg)=1+\varphi(|a(g)|)h(g)$. Normalize
$(a(g),(1/2-|a(g)|)_+\exp(2\pi i\theta h(g)))$. The squared norm
before normalization is at least $1/8$. Write
$\varepsilon_p=2\pi(2p)^{3/2}/M$. The second coordinate rotates
exactly in phase wherever its old modulus is positive. Its modulus
changes by at most $\varepsilon_p$, including at a zero. The total
error before normalization is at most $\sqrt{2}\varepsilon_p$, and
after normalization it is at most $8\varepsilon_p$. Take $p$ large
enough.
\end{proof}

For a cyclic grid of length $l$, use $\theta=1/l$ and label $t$ by
$c^t$ on representatives $0,\ldots,l-1$. An edge displacement including
a wrap acts with error at most $l\eta$, by telescoping also for
negative powers. The labeling need not be a homomorphism. Choose
$\eta$ after the grid and all desired accuracies have been fixed.

\subsection{The array estimate with sphere coordinates}
Fix an exception budget $d$, index size $D$, graph radius $K_1$
and height tolerance $0<\epsilon<1$. The dimension $P$ below can
be chosen before the prime $p$. For fixed prime $p$, let $\omega$ be
a nontrivial $p$-th root, $M$ a large multiple of $p$, and $l$ a
prime in $[M^2,2M^2]$. Use $M$ unit vectors $u_a$ in $\C^2$ and
$M/p$ unit vectors $y_b$ in $\C^p$. An address is a tuple $v=(u,y)$
of these vectors, with the maximum distance. A move with labels
$e,b\in\{-1,0,1\}$ acts by
\[
 u_a\mapsto\zeta_l^e u_a,\qquad y_i\mapsto\omega^b y_i,
\]
except that at most $d$ of the first vectors may be reset arbitrarily
and at most $d$ of the second may receive arbitrary $p$-th root
multipliers. Permit a further perturbation of size $M^{-10}$ in
maximum distance, and include reverses. The reverse of a perturbed
move is of this form too. We claim that one can find a continuous
vector array $F(v,t)\in\C^P$, $t\in[-D,D]\cap\Z$, with the
following two properties.
\begin{enumerate}
\item Uniformly on allowed moves, whenever the indices are in range,
$\|F(v',t-e)-\omega^b F(v,t)\|=o(1)$ as $M\to\infty$.
\item Let $\mathcal B=\{v:\min_t\|F(v,t)\|\le1\}$. On the closed
$K_1$-neighborhood of $\mathcal B$ in the move graph there is a
real function $h$ such that, on every move within that neighborhood,
\begin{equation}\label{eq:height}
 |h(v')-h(v)-e|\le\epsilon .
\end{equation}
\end{enumerate}
No continuity of $h$ is required. The first error tends to zero with
$p$ fixed, and the height tolerance is fixed before $p$ is chosen.

For the array use
\[
 F(u,y,t)=M^{-1/4}\sum_{a=1}^M\sum_{h=1}^2
 |u_{a,h}|\,L_{a,h}\left(\frac{l}{2\pi}\arg u_{a,h}+t\right)y_{\lceil a/p\rceil}.
\]
A zero component contributes zero. For each $(a,h)$ the independent
tables $L_{a,h}$ are $P\times p$ standard complex Gaussian matrices
at the integer sites, extended by linear interpolation and periodized
with period $l$.

With probability tending to one the operator norms of all table entries
are at most $\log M$. Indeed there are $2Ml$ independent matrices of
fixed size and the Gaussian tail of each entry is exponentially small
in $(\log M)^2$. On this event the array is continuous and has Lipschitz
constant $O(M^{3/4}l\log M)$. For the angular factor use that the smaller
modulus times the angular distance in radians is bounded by $\pi$ times
the complex distance. Thus
\[
 \|F(u',y',t-e)-\omega^b F(u,y,t)\|=o(1)
\]
uniformly on moves when both indices occur. Indeed at most $d+pd$
rows have exceptions, the modulus weights sum to at most two per row,
and the angular advance cancels the index shift on all untouched rows.

\subsection{Ruling out walks with large drift}
Call the elements of $\mathcal B$ bad addresses. The drift of a walk
is the sum of its $e$-labels. Suppose a closed walk in the specified
neighborhood has absolute drift greater than $\epsilon$ times its
length. Repeat and orient it so that a segment of length
\[
 H_0=\left\lfloor\frac{M}{10(d+1)(K_1+1)}\right\rfloor
\]
has drift $>\epsilon H_0$, by averaging starting positions.
Mark its first visits to the drift levels $jA_0$, $0\le j<J$, with
\[
 A_0=2(K_1+D)+5,\qquad J=1+\lfloor\epsilon H_0/(2A_0)\rfloor .
\]
At each mark take a separate walk of length at most $K_1$ to a bad
address and choose an index at which the norm is at most one. There
are at most $d(H_0+K_1J)<M/2$ rows whose first vector is reset
anywhere in this record.

\heading{Counting records.}
Round initial vectors and first-vector resets to sphere nets of
mesh $M^{-10}$, retaining all scalar multipliers exactly and omitting
the perturbations. The error remains $O(M^{-9})$ since scalar motions
are isometries. The Lipschitz estimate and $l\le 2M^2$ make the change
in every array test $O(M^{3/4}l\log M\cdot M^{-9})=o(1)$, so each
recorded test has norm at most two. The nets have at most $M^{44}$ and
$M^{22p}$ points respectively. There are at most $M^{66M}$ initial
records, and each move has at most $M^{60(d+1)}$ descriptions for
large $M$, counting exceptional positions, reset vectors and root
labels. There is no factor depending on $p$ in the exponent counting
a move. A reset of a first vector uses a net in $\C^2$, and an
exceptional second vector retains its direction up to one of $p$
scalar rotations. The marks are determined by the main path. Including
lengths and indices on the branches gives at most $M^{CM}$ records
for a constant $C$ independent of $p$ and $P$, for instance
$C=500(d+1)(K_1+1)$ for all sufficiently large $M$.

\heading{The probability for one record.}
For one fixed record condition only on the tables of reset rows.
On any remaining row, in either component of positive modulus, the
arguments at the marks differ from the original phase in grid units
by $jA_0$ plus an integer of absolute value at most $K_1+D$.
Hence the interpolation sites are disjoint between marks, including
modulo $l$. Each of these differences of grid indices has size $O(M)$,
whereas $l\ge M^2$. The two component tables are independent. Their
combined variance factor is at least $(|u_{a,1}|^2+|u_{a,2}|^2)/2=1/2$.
In fact the two interpolation weights at a site sum to one and their
squares sum to at least $1/2$. Each vector $y_{\lceil a/p\rceil}$
has norm one, so evaluating a Gaussian row on it preserves the
variance. At least $M/2$ first rows remain, and the squared scale of
the array is $M^{-1/2}$. Thus at each mark each output coordinate has
conditional variance at least $\sqrt{M}/4$, independently across marks
and coordinates. A translated Gaussian of this variance hits a disk
of radius two with probability at most $16/\sqrt{M}$. Consequently
the probability that all $J$ recorded norms are at most two is bounded
by $(16/\sqrt{M})^{PJ}\le M^{-PJ/3}$ for large $M$. This estimate is
unconditional, since the bound does not depend on the values in the
reset rows. The norm bound on the tables was only used to deduce the
existence of a successful rounded record from a walk. Choose $P$ so
large that $PJ/3>(C+1)M$ for large $M$, which is possible before $p$
is chosen. The union bound and norm bound give the required tables.

\heading{Recovering the height.}
Give each directed move within the neighborhood cost $e+\epsilon$.
There are no negative closed walks. In each component fix a root
and let $h$ be the infimum of costs of paths from it. A fixed
reverse path bounds each infimum below. Appending the move and
then using its reverse gives \eqref{eq:height}. This finishes the
array estimate.

\section{Simultaneous rotations}\label{sec:jointproof}
We prove Lemma~\ref{lem:joint}. The first graph has to select one
axis and advance its index. To keep all its labels central we first
implement an interpolation parameter by a point of $S^3$. This lets
us use Lemma~\ref{lem:scalar} for that parameter as well as for the
rows of the array.

\subsection{The interpolation parameter}
Recall the scalar interpolation of Lemma~\ref{interp}. With desired
order $m_1$ and arbitrarily small error it takes an array of unit
three-sphere vectors on $[-B-2,B+2]\cap\Z$ and a clock of period $2B$.
If the clock advances nearly by $e$ and the entries at $t-e$ match the
old ones at $t$ up to the prescribed input rotation and a sufficiently
small error, the output rotates by the prescribed output rotation to the
desired accuracy. The rotation exponent $b$ and shift $e$ independently
take values $0,\pm1$.

First choose a sphere map $S^7\to S^3$ of output order $m_1$ by
Lemma~\ref{sphere}. Use its input order as desired output order of
the scalar interpolation. For $w\in S^3\subset\C^2$ use the same
scalar interpolation twice, with parameters $2B\arg(w_h)/(2\pi)$,
$h=1,2$. Concatenate the answers weighted by $|w_h|$, with zero
terms omitted, and apply the sphere map. The input has norm one.
The comparison holds if $w'$ is sufficiently close to
$\exp(2\pi i e/(2B))w$. Indeed, terms with modulus small at either
endpoint cost at most twice the cutoff plus the change of moduli.
On the remaining annulus the phases are uniformly continuous.
Choose the scalar output tolerance first using continuity of the
sphere map. All these choices precede the choice of the number of axes.

\subsection{Choosing the number of axes}
We specify the order of the choices. Use $\Phi_0:S^7\to S^3$ from
Lemma~\ref{sphere} with output order $m$ and input order $m_1$.
Take $\kappa<\delta/6$, and choose a comparison tolerance $\rho_1$
so that inputs within $20\rho_1$ have outputs within $\kappa$.
Choose an integer $R_0$ with $\pi/(2R_0)<\rho_1$. Use the sphere-clock
interpolation just obtained as $I_1$ with order $m_1$ and error
$\rho_1$. Write $m_2,B_1,c_1$ for its input order, half-period
and a sufficient comparison tolerance. Choose a grid of spacing $1/L$
on a circle of period $2B_1$, with an integer $L\ge3$ sufficiently
large for the corresponding angular error to be below $c_1/2$.

Write $W$ for the graph on $r$ copies of this grid whose arcs are
the possible steps of the following walk. We use a random step that
advances a uniform axis by one and adds independent errors $0,\pm1/L$
of probabilities $1/2,1/4,1/4$ on all axes. For a frequency
$k\in(\Z/(2B_1 L)\Z)^r$ the averaging eigenvalue is
\[
 \left(\frac1r\sum_{a=1}^r\exp(2\pi i k_a/(2B_1))\right)
 \prod_{a=1}^r\cos^2(\pi k_a/(2B_1 L)).
\]
Its real part is bounded below by $-\cos^r(\pi/(2B_1 L))$.
Indeed if at most half of the frequencies are nonzero the average
of the axis phases has nonnegative real part. Otherwise the error
factors $\cos^2(\pi k_j/(2B_1 L))$ give the stated bound. For
sufficiently large $r$ the lower bound exceeds $-1/(2q)$. Pair an
independent set's indicator with its step average. Splitting off the
constants gives $0\ge u^2-u(1-u)/(2q)$ for its density $u$, so the
graph $W$ has chromatic number $>q$. For each coordinate use
Lemma~\ref{lem:scalar} with $\theta=1/(2B_1 L)$ and $2B_1 L\eta<c_1/2$.
Thus even when an edge crosses the end of the grid, its total error,
including the grid perturbation, is $<c_1$. Each edge remembers one
generating axis. Complete the scalar interpolations $I_2,\ldots,I_r$
with output orders $m_a$, input orders $m_{a+1}$, tolerances $c_a$,
widths $B_a$ and errors $\rho_a=c_{a-1}/2$ for $a\ge2$. Set
$D=\max(B_a+2)$, $K_1=rR_0$, and
$\epsilon<\min(\min_a c_a,\rho_1/(4\pi r))$.

For each $1\le i\le r$ take a sphere map $\Psi_i:S^{4i-1}\to S^3$
of output order $m_{i+1}$, with a common input order $s$. A common
multiple can be used by taking coordinatewise powers followed by
normalization. Fix $\lambda>0$ sufficiently small that concatenating
$i$ vectors of norm at most one, at least one of norm one, normalizing
and applying $\Psi_i$ takes input errors $<\lambda$ per block after
rotation by $\zeta_s^b$ to errors $<c_i/2$ after rotation by
$\zeta_{m_{i+1}}^b$. This follows from compactness.

\subsection{The two graphs}
Write $H_j,V_j$ for the first and second graphs on axis $j$. Choose
the axes in order $r,\ldots,1$, so the later graphs are known when
making the choices on axis $j$. Choose the integer $Q_j$ so that
\begin{equation}\label{eq:graphlists}
 Q_j>\max\left\{q^{|W|\prod_{i>j}|H_i|},q^{\prod_{i>j}|V_i|}\right\}.
\end{equation}
Here $|G|$ denotes the number of vertices. The exponents count the
entries of color lists. We must allow for all possible lists of $q$
colors. Set $d_j=3Q_j$. Choose the array dimension $P_j$ as above.
Use Lemma~\ref{sphere} to map $S^{2P_j-1}$ to $S^3$ with output
order $s$. Extend by multiplying the answer on the unit direction
by $\min(1,\|z\|)$, setting the value at zero to zero. Choose the
prime $p_j$ and a nontrivial root $\omega_j$ so that rotation by
$\omega_j$ approximates the required input rotation within the
tolerance of this map. The radial extension is uniformly continuous.
Indeed the radial coordinate is capped at one, and when both norms
are bounded below, the distance of the unit directions is bounded by
twice the original distance divided by that lower bound. To compare
scalar rotations apply uniform continuity on the unit sphere and
multiply by the capped radius. This gives the angular estimate even
on unbounded inputs. For $M_j$ sufficiently large, the compressed
array $Z_j$ then satisfies
\[
 \|Z_j(v_j',t-e_j)-\zeta_s^b Z_j(v_j,t)\|<\lambda.
\]
Take $M_j$ divisible by $p_j$ with $M_j/p_j>d_j$, and take $l_j$
prime in $[M_j^2,2M_j^2]$. Take $H_j$ on $(\Z/l_j)^{M_j}$ with
advance one except at most $d_j$ coordinates and $V_j$ on
$(\Z/p_j)^{M_j/p_j}$ with the advance representing $\omega_j$ except at
most $d_j$ coordinates. Both chromatic numbers exceed $Q_j$ by
Lemma~\ref{lem:hamming}. For the first, use one central model per
row at precision below $M_j^{-10}/(2l_j)$. For each second coordinate
use the first column of $\SU(p_j)$ and label the residue $v$ by
$\zeta_{p_j}^v I_{p_j}$. The prescribed advance is the nonzero residue
$d$ with $\zeta_{p_j}^d=\omega_j$.

The full first graph $G_1$ has vertices in $W\times\prod_j H_j$,
where we identify graphs with their vertex sets. It uses an edge
of $W$ of axis $a$ and an edge in $H_a$, keeping all other first
coordinates fixed. The second graph $G_2$ on $\prod_j V_j$ uses all
second edges simultaneously. Their labels are the products of the
indicated central labels in the corresponding distinct blocks.
To see the chromatic bound, in a $q$-coloring of the first graph
color each vertex of the first axis by the entire list of colors on
the clock and later axes. By \eqref{eq:graphlists} there are fewer
lists than the chromatic number of $H_1$. Choose an edge with equal
lists and freeze its source. Continue axis by axis. At the resulting
tuple any one axis can be changed to its remembered target without
changing the clock colors. Choose a monochromatic clock edge to
specify that axis. For the second graph omit the clock and change
all remembered sources to their targets in reverse order, using
equality of lists on every later tuple.

\subsection{Combining the levels}
Work on the product of the $r$ parameter spheres and all the array
variables. Write $v=(w,v_1,\ldots,v_r)$, $w=(w_1,\ldots,w_r)$,
$w_i\in S^3$. In the maximum metric allow moves with $b=1,e_a=1,e_j=0$
for $j\ne a$, or their inverses, with the specified array tolerances
and $\|w'_j-\exp(2\pi i e_j/(2B_1))w_j\|<c_1$ for every $j$.
Include all sufficiently small moves with zero labels. For example
all pairs at distance less than $\min(c_1,\min_j M_j^{-10})/2$ can
be included with zero labels. Every actual simultaneous pair of central
edge differences projects to an allowed move. In each move
$\sum_j e_j=b$, including the reverse and the zero cases. Write
$\mathcal B_j$ for the bad set on axis $j$,
$\mathcal D_i=\bigcap_{j\le i}\mathcal B_j$, and set
\[
 \ell(v)=\max\bigl(\{0\}\cup\{i-\dist_{\rm gr}(v,\mathcal D_i)/R_0:1\le i\le r\}\bigr),
 \qquad E_k=\{v:|\ell(v)-k|<1\}.
\]
An unreachable set has infinite distance. A move changes $\ell$ by at
most $1/R_0$. If $v\in E_k$ with $k\ge1$, some $\mathcal D_i$,
$i\ge k$, is within graph distance $rR_0=K_1$. Projection onto each
axis $j\le k$ gives an allowed path to a bad address. Thus all the
heights for $j\le k$ are available and satisfy \eqref{eq:height}
on moves within $E_k$. If $k<r$, membership in $\mathcal D_{k+1}$
would imply $\ell(v)\ge k+1$. Therefore at least one of the first
$i=k+1$ arrays has norm greater than one at every index before
compression. Concatenate the first $i$ compressed arrays at independent
indices, normalize and apply $\Psi_i$. Eliminate $t_1,\ldots,t_i$
in that order with $I_i,\ldots,I_1$, using the heights for the first
$k$ parameters and the sphere clock of axis $i$ last. For clarity,
the initial $i$-variable array has entries
\[
 \Psi_i\left(\frac{(Z_1(v_1,t_1),\ldots,Z_i(v_i,t_i))}
 {\|(Z_1(v_1,t_1),\ldots,Z_i(v_i,t_i))\|}\right).
\]
The denominator is at least one. On a move inside $E_k$, subtract
the shifts $e_j$ from the indices. The comparison error after rotation
by $\zeta_{m_{i+1}}^b$ is $<c_i/2$. At step $a=i+1-j$ use the index
interval of $I_a$, with $h_j(v_j)$ reduced modulo $2B_a$ if $j<i$,
and $w_i$ if $j=i$. The input error is $<c_a$ by the preceding
interpolation and the parameter error is $<c_a$ by the height or
sphere condition. The remaining indices are still shifted by their
respective $e_j$. The resulting unit vector $g_k$ rotates by
$\zeta_{m_1}^b$ to within $\rho_1$ on a move inside $E_k$. At $k=r$
use instead
\[
 g_r(v)=\exp\bigl(2\pi i\textstyle\sum_j h_j(v_j)/m_1\bigr)(1,0).
\]
The same bound follows from $\sum_j e_j=b$.

Weight $g_k$ by $\cos(\pi(\ell-k)/2)$ on $E_k$ and by zero outside,
using separate parity blocks in $\C^2\oplus\C^2$. Each block gets
at most one term, the squared weights sum to one, and on any move
each weight changes by at most $\rho_1$. The total comparison error
is at most $8\rho_1$, including appearing and disappearing terms.
Applying $\Phi_0$ gives error below $\kappa$. Average the resulting
possibly discontinuous function at the centers of a finite partition
of unity on sufficiently small balls. The zero-labeled moves ensure
a change of at most $\kappa$, and normalizing costs at most another
$\kappa$. The resulting continuous function differs from the original
one by at most $2\kappa$ at both ends of a move, so its rotation
error is at most $5\kappa<\delta$. Pull it back by the central models
and first-column maps. This proves Lemma~\ref{lem:joint} and completes
the proof of Theorem~\ref{thm:main}.\hfill$\square$

\addtocontents{toc}{\protect\tocgroup{Theorem C. All distal systems and a zero-entropy witness}}
\section[A zero-entropy witness]{A zero-entropy witness with prescribed near returns}\label{sec:nearreturns}

We turn to Theorem~\ref{th:distal}. We will approximate the first
power of a homeomorphism $T$ uniformly by powers $T^s$ at times
$s$ that also pass rotation tests. For the measurable conclusion we
strengthen the latter tests to include arbitrary finite-step nilsystems.
This will start the lifting argument with all centered phase conditions
available. The additional requirement can be imposed in the same
periodic word used to obtain the rotation estimates.

Write $A_0=S^3\subset\C^2$ with Haar probability $\lambda$ on the
unit quaternions. Write $R_q z=\zeta_q z$ for left multiplication.
On $\Omega=A_0^\Z$ let $T$ denote the left shift. We seek a strictly
ergodic $X\subseteq\Omega$, and finite nonempty sets $D_j\subseteq\N$,
such that, writing $\Delta(h)=\max_{x\in X}|x_h-x_0|$, we have
\begin{align}
 |x_1-x_0|&>1\quad(x\in X),\label{eq:sepadj}\\
 \min D_j&\longrightarrow\infty,\qquad
 \max_{s\in D_j}\Delta(s-1)\longrightarrow0,
     \label{eq:nearstep}\\
 \forall\beta\in\T^j\quad&\min_{s\in D_j}\|s\beta\|_\infty<2^{-j}.
     \label{eq:nearbohr}
\end{align}
We will also ensure that for every nil-Bohr neighborhood $W$ of zero,
\begin{equation}\label{eq:nearnil}
 D_j\cap W\ne\varnothing\quad\text{for infinitely many }j .
\end{equation}
The set in Theorem~\ref{th:distal} will be
\begin{equation}\label{eq:distset}
 S=\{t\ge1:\Delta(t-1)<1/4\}.
\end{equation}
Condition \eqref{eq:nearnil} lets us return a given nilsystem point
arbitrarily late. The more uniform condition \eqref{eq:nearbohr} is
convenient for the compact groups arising as we climb a distal tower.

\subsection{Averaging independently of the initial phase}

\begin{lemma}\label{lem:uniformloop}
Given a finite list $\mathcal L\subset C(A_0,\R)$ and $\epsilon>0$
there is a continuous $a:A_0\to A_0$ such that for all $w,z\in A_0$ and
$F\in\mathcal L$,
\[
 \left|\int_0^1 F(w a(e(t)z))\,dt-\int_{A_0} F\,d\lambda\right|
 <\epsilon .
\]
\end{lemma}
\begin{proof}
The continuous map from $\T^3$ to $A_0$ given by
\[
 Q(s,t,u)=\left(\sqrt{2\|s\|_{\T}}\,e(t),
               \sqrt{1-2\|s\|_{\T}}\,e(u)\right)
\]
sends Haar probability to $\lambda$. Indeed, writing the two radii as
$\cos\theta,\sin\theta$, $0\le\theta\le\pi/2$, the surface element
is proportional to $\cos\theta\sin\theta\,d\theta\,dt\,du$.
Thus the first squared radius is uniform on $[0,1]$ and independent
of the two uniform phases.

Let $v=(1,\sqrt2,\sqrt3)$ and take
$a_L(z)=Q(L\operatorname{Re}(z_1+z_2^2)v\bmod\Z^3)$.
For each nonzero $k\in\Z^3$ we have $k\cdot v\ne0$ and
\[
  \int_0^1 e\big(L(k\cdot v)p_z(t)\big)\,dt\ \longrightarrow\ 0,
  \qquad
  p_z(t)=\operatorname{Re}\big(z_1e(t)+z_2^2e(2t)\big),
\]
uniformly in $z$. Indeed along any proposed counterexample with $L\to\infty$
we may pass to a subsequence with $z$ convergent. The functions $p_z$
converge in $C^2$ to a nonconstant trigonometric polynomial, since
the two frequencies are distinct and the coefficients cannot both
vanish. Outside small intervals about the finitely many zeros of its
derivative, integration by parts gives $O(1/L)$ with a constant
depending on the intervals. Take their total length arbitrarily small.
Now use trigonometric approximation on $\T^3$, with a finite uniform net
of the compact family $\{F(wQ(\cdot)):w\in A_0,F\in\mathcal L\}$.
Left invariance of $\lambda$ gives the lemma for large $L$.
\end{proof}

\subsection{Simultaneous nilsystem and rotation tests}
\begin{lemma}\label{lem:onestep}
Fix an item $(a_0,Y,o,d_Y,K,a,\eta)$ of Lemma~\ref{catalogue},
writing $a_0$ for its dilation. Given integers $q\ge4,\ j\ge1$,
numbers $B,\tau>0$ and a finite $\mathcal L\subset C(A_0,\R)$,
there are an integer $q'>q$, a continuous $P:A_0\to A_0$ and a
finite nonempty $D\subseteq a_0\N$ with $\min D>B$ satisfying
\begin{align}
 \forall(u,\beta)\in K\times\T^j\quad
 \exists s\in D:\quad &d_Y(a(u)^{s/a_0}o,o)<\eta,
       &&\|s\beta\|_\infty<2^{-j},\label{eq:rootnil}\\
 &|P(R_{q'}^s z)-R_qP(z)|<\tau
       &&(s\in\{1\}\cup D),\label{eq:rootshift}\\
 &\left|\frac1{q'}\sum_{t=0}^{q'-1}F(P(R_{q'}^t z))
       -\int_{A_0}F\,d\lambda\right|<\tau
       &&(F\in\mathcal L)\label{eq:rootavg}
\end{align}
for every $z\in A_0$ in the last two estimates.
\end{lemma}
\begin{proof}
Use Lemma~\ref{sphere} for a map $\Phi:S^7\to S^3$ with input order
$b$ and output order $q$. Choose $0<\delta<1/10$ so that inputs
within $6\delta$ have outputs within $\tau/2$. Choose $P_0>B$
divisible by $b$. Apply Proposition~\ref{word} with order $b$,
accuracy $\delta$, dilation $a_0$ and the compact family on
$Y\times\T^j$ with translation
\[
 (a(u),a_0\beta),\qquad (u,\beta)\in K\times\T^j,
\]
based at $(o,0)$. Take the maximum of the two metrics rescaled by
$\eta^{-1}$ and $2^j$, with radius one. The proof of the proposition
uses only compactness of the family and Lemma~\ref{vertical}, so it
applies directly to this product. After $s/a_0$ steps the torus
coordinate is $s\beta$. We obtain \eqref{eq:rootnil} and a word of
period $p$ satisfying \eqref{slow} and \eqref{rotateword}. Both $p$
and every $s\in D$ are multiples of $b$.

Interpolate the word at $v/p$ on the circle by straight segments, then
normalize, obtaining $Z:\T\to S^3$. Before normalization the norm is
at least $1-\delta$. Translation by $s/p$ preserves the interpolation
parameter, so convexity and normalization give
\[
 |Z(t+1/p)-Z(t)|<3\delta,\qquad
 |Z(t+s/p)-\zeta_b Z(t)|<3\delta\quad(s\in D).
\]
For $z_i=r_i e(t_i)$ put
\[
 W(t)=e((p/b)t)Z(t),\qquad P_0^\sharp(z)=\Phi(r_1W(t_1),r_2W(t_2)).
\]
Zero radii contribute zero blocks, giving continuity. On advancing by
$1/p$ the scalar picks up $\zeta_b$. On advancing by $s/p$ for $s\in D$
the scalar is unchanged and $Z$ picks up that rotation. The weighted
input error is $<3\delta$ since $r_1^2+r_2^2=1$. The estimate
\eqref{eq:rootshift} follows with $P_0^\sharp,p,\tau/2$ in place of
$P,q',\tau$.

Take an averaging map $a_*$ in Lemma~\ref{lem:uniformloop} with
tolerance $\tau/3$. For a large integer $M$ put
\[
 q'=Mp,\qquad E_M(z)=(r_1 e(Mt_1),r_2 e(Mt_2)),\qquad
 P(z)=P_0^\sharp(E_M z)a_*(z).
\]
The last product is quaternionic. We have $E_M R_{q'}^s=R_p^s E_M$,
and $a_*$ varies by less than $\tau/2$ under the finitely many
prescribed shifts for large $M$, since $D$ is already fixed.
Right multiplication commutes with left scalar multiplication,
so bi-invariance gives \eqref{eq:rootshift}. Write $t=u+lp$
with $0\le u<p,\ 0\le l<M$. For fixed $u$ the first factor is
constant in $l$, say $w$. The average over $l$ therefore samples
$F(wa_*(e(l/M)R_{q'}^u z))$. Its difference from the integral in
Lemma~\ref{lem:uniformloop} tends uniformly to zero by uniform
continuity on the compact parameter space, even though $w$ may
depend on $M$. Average over $u$ to obtain \eqref{eq:rootavg}.
\end{proof}

\subsection{Passage to an invariant compact set}
Choose a uniformly dense sequence $(\varphi_i)_{i\ge1}$ of real
continuous cylinder functions on $\Omega$, with $\varphi_i$ depending
only on $[-l_i,l_i]$. Put $q_1=4$, $p_1=\id_{A_0}$. At stage $j$ write
\[
 W_j(z)_t=p_j(R_{q_j}^t z)\quad(t\in\Z),\qquad X_j=W_j(A_0).
\]
These sets are nonempty, compact and shift invariant. Let
$\epsilon_j=2^{-j-6}$ and choose $0<\gamma_j<\epsilon_j$ so that a
change of at most $\gamma_j$ in each coordinate of the defining window
of any $\varphi_i,\ i\le j$, changes its value by less than $\epsilon_j$.
Take $N_j\ge q_j+\max_{i\le j}l_i$ larger than all previously chosen
times in $D_1,\ldots,D_{j-1}$. Choose $0<\tau_j<\epsilon_j$ so that
inputs within $N_j\tau_j$ have $p_j$-images within $\gamma_j$.

Use the $j$th item of Lemma~\ref{catalogue}, with every item repeated
infinitely often. Apply Lemma~\ref{lem:onestep} with $q=q_j,\ B=N_j,
\tau=\tau_j$ and $\mathcal L=\{\varphi_i\circ W_j:i\le j\}$. Denote
the outputs by $q_{j+1},P_j,D_j$ and set $p_{j+1}=p_j\circ P_j$.
Condition \eqref{eq:rootnil} gives \eqref{eq:nearbohr}, and together
with \eqref{enough} gives \eqref{eq:nearnil}. Moreover
\begin{align}
 \max_{|t|\le N_j}|W_{j+1}(z)_t-W_j(P_j z)_t|&<\gamma_j,\label{eq:frozenword}\\
 \max_{s\in D_j}|W_{j+1}(z)_s-W_j(P_j z)_1|&<\gamma_j.\label{eq:longjump}
\end{align}
Indeed the one-step error adds at most $|t|$ times before applying
$p_j$. Negative steps follow by substitution since $R_{q_j}$ is an
isometry. At a large selected time $s$ we use \eqref{eq:rootshift}
directly. In particular the error does not grow with $s$.

Take a subsequential Hausdorff limit $X'$ of the $X_j$ in $\Omega$.
It is nonempty, compact and invariant in both directions. For $x\in X'$,
\[
 |x_1-x_0|\ge\sqrt{2}-2\sum_j\epsilon_j>1,\qquad
 \max_{s\in D_j}|x_s-x_1|\le 2\sum_{k\ge j}\epsilon_k .
\]
For the first inequality start with $|R_4z-z|=\sqrt{2}$. For the second
use both estimates at the transition $j$ to $j+1$, after which every
window includes $s$ and $1$. The comparisons involve only finitely
many coordinates for each fixed $j$ and therefore pass to the limit.

\heading{Why all invariant probabilities agree.}
Write $A_M\varphi=M^{-1}\sum_{t=0}^{M-1}\varphi\circ T^t$ and
$c_{ij}=\int_{A_0}\varphi_i(W_j(z))\,d\lambda(z)$. For $i\le j$,
\[
 \sup_{X_{j+1}}|A_{q_{j+1}}\varphi_i-c_{ij}|\le 2\epsilon_j .
\]
Use \eqref{eq:frozenword} with $R_{q_{j+1}}^t z$ in place of $z$,
at cost $\epsilon_j$ per summand. Equation \eqref{eq:rootavg} accounts
for the other $\epsilon_j$ after averaging. At every later transition
$k\ge j+1$ the whole window of the average fits in $[-N_k,N_k]$.
Thus it is compared to the same average at a \emph{single} point
of $X_k$ at cost $\epsilon_k$. Passing to the limit gives
\[
 \sup_{X'}|A_{q_{j+1}}\varphi_i-c_{ij}|
 \le 2\epsilon_j+\sum_{k>j}\epsilon_k .
\]
Integrate against two invariant probabilities on $X'$ and subtract.
Fixing $i$ and letting $j\to\infty$ proves equality by density.
An invariant probability exists by compactness. Its support $X$
is minimal since every nonempty closed invariant subset supports an
invariant probability. Hence $X$ is strictly ergodic. By shift
invariance the bound on $|x_s-x_1|$ gives \eqref{eq:nearstep},
and all four requirements now hold.

\subsection{Entropy and failure of recurrence}
Fix $x^*\in X$ and put $U=\{x\in X:|x_0-x^*_0|<1/4\}$. For $t\in S$ we have
\[
 |x_t-x_0|\ge |x_1-x_0|-|x_t-x_1|>3/4.
\]
But $x,T^t x\in U$ would give $|x_t-x_0|<1/2$.
This proves the nonreturn for the set \eqref{eq:distset}.

For any $s_j\in D_j$ write $b_j=s_j-1$. By shift invariance
$|x_{u+b_j}-x_u|\le\Delta(b_j)$ for all $u\in\Z$, $x\in X$.
It follows that $T^{b_j}\to\id$ uniformly in the product metric
and $b_j\to+\infty$. For any invariant probability $\mu$ and
finite measurable partition $\mathcal Q$,
\[
 h_\mu(T,\mathcal Q)\le H_\mu(T^{-b_j}\mathcal Q\mid\mathcal Q)
 \longrightarrow 0
\]
for $j$ sufficiently large. The inequality retains just the symbol
$b_j$ steps back in the conditioning past. Uniform rigidity gives
$f\circ T^{b_j}\to f$ in $L^1(\mu)$ first for continuous functions
and then by approximation for all atom indicators. The joint
probability tables tend to a diagonal table, and conditional entropy
is continuous on finite probability tables. The variational principle
\cite{Walters} gives $h_{\rm top}(T)=0$.

Finally, if $\lambda$ is a measurable eigenvalue, choose $s_j\in D_j$
with $\lambda^{s_j}\to1$ by \eqref{eq:nearbohr}. Rigidity in $L^2$,
proved by the same approximation, gives $\lambda^{s_j-1}\to1$.
Thus $\lambda=1$, so the unique invariant probability is weakly mixing.

\section{Measurable and pointwise returns in distal systems}\label{sec:pointwise}
Let $G$ be the closure of the powers of $T$ in $\operatorname{Homeo}(X)$.
Since $T^{s_j}\to T$ for any choices $s_j\in D_j$, every positive
tail is dense in $G$. Indeed $T^{s_j-1+a}\to T^a$ for each fixed
$a\in\Z$. Uniform convergence to a homeomorphism on a compact space
gives uniform convergence of the inverses.

For each element $k$ of a compact metrizable group one can choose
$s_j\in D_j$ with $k^{s_j}\to1$. The closure of the cyclic group
generated by $k$ is compact abelian. Its continuous characters separate
points, so finitely many of them test a given neighborhood of the
identity. Use \eqref{eq:nearbohr} on their values at $k$, padding with
zeros, and then use a decreasing neighborhood basis. In particular
the cyclic hypothesis of Lemma~\ref{lem:liftcompact}(2) holds.

\clearpage
\subsection{Measurable returns at all distal ranks}
\begin{proposition}\label{prop:allmotions}
Every $g\in G$ is good in the sense of Definition~\ref{def:good}
for every ergodic distal probability system.
\end{proposition}
\begin{proof}
Start at the point. Every phase neighborhood contains a nil-Bohr
neighborhood by Section~\ref{sec:motion}. By \eqref{eq:nearnil}
and \eqref{eq:nearstep} there are arbitrarily large $s$ in that
neighborhood with $T^s$ arbitrarily close to $T$. Thus $T$ is good
for the point.

At the point the good motions form a semigroup. For a desired
neighborhood of $dd'$, choose neighborhoods of $d,d'$ whose product
lies in it. For a prescribed phase neighborhood $W$,
Section~\ref{sec:translists} gives a phase neighborhood $W_0$ such
that each $t\in W_0$ admits a phase neighborhood $W_t$ with
$t+W_t\subseteq W$. First choose $t\in W_0$ for $d$ above the lower
time bound. Then choose $s\in W_t\cap\N$ for $d'$. Then $T^{t+s}$
meets the product requirement. This proves the assertion at the point
first for the positive powers and then by closedness for $G$.

Now use induction along a distal tower. At each successor step
Lemma~\ref{lem:liftcompact}(2) applies to $D=\langle T\rangle$
by the observation preceding the proposition. Closedness gives all of $G$.

For a limit stage write $(Y,\nu,R)$ for the limit and $\mathcal F_\alpha$
for the earlier factor algebras. Fix $\nu(A)>0$, $k$ requested times,
and $0<\delta<1/(k+1)$. Since the earlier algebras generate the limit,
their conditional expectations of $1_A$ converge in $L^1$ to
$1_A$. Thus at some earlier stage
\[
 B=\{\EE(1_A\mid\mathcal F_\alpha)>1-\delta\}
\]
has positive measure. Apply the inductive assertion to $B$, with the
desired witness neighborhood, phase tests and lower bound. Writing
$m_0=0,\ m_i=p_i(t)$ for the resulting integer times, the set
$C=\bigcap_{i=0}^k R^{-m_i}B$ has positive measure. On $C$ every
$\EE(1_{R^{-m_i}A}\mid\mathcal F_\alpha)$ exceeds $1-\delta$,
by invariance of the factor. Consequently
\[
 \nu\left(C\cap\bigcap_{i=0}^k R^{-m_i}A\right)
 \ge (1-(k+1)\delta)\nu(C)>0 .
\]
This bound works regardless of the size of the return in the earlier
factor, which is why a high conditional density was imposed before
choosing $t$.
\end{proof}

Apply the proposition to $g=T$. The condition
$\max_{x\in X}|(T^t x)_0-(Tx)_0|<1/4$ is a neighborhood test at
$T$, and by shift invariance is exactly $t\in S$ for positive $t$.
The reduction to centered expressions and the component argument
in Section~\ref{sec:statement} prove Theorem~\ref{th:distal}(1).
For a minimal distal system use Furstenberg's structure theorem
\cite{FurDistal} and the compactness argument of Section~\ref{sec:statement}
for any ergodic invariant law. Its full support gives the open-set
assertion.

\clearpage
\subsection{Simultaneous returns of prescribed distal points}
Pointwise recurrence fixes the base point in advance. For all minimal
systems Glasscock and Le \cite[Theorem A]{GLpoint} characterize
this by the condition that for every syndetic $B\subseteq\N$ some
finite $F\subset S$ meets $B-B'$ for every syndetic $B'\subseteq B$.
See also their study of dynamically syndetic sets and idempotent
filters \cite{GLsyn}. For distal systems every IP set gives pointwise
recurrence. The converse fails, as discussed in \cite{KLMPR} and
\cite[Question 1.3 and Theorem C]{GLpoint}.

\begin{proposition}\label{prop:liftpoints}
If $(Y,R)$ is minimal distal, $y\in Y$ and $g\in G$, there are
$n_i\to+\infty$ with $T^{n_i}\to g$ and $R^{n_i}y\to y$.
\end{proposition}
\begin{proof}
Use the distal structure theorem \cite{FurDistal}. The assertion
for the point is tail density. At an inverse limit any neighborhood
contains the pullback of a neighborhood at a single earlier stage.
It remains to pass through one isometric extension.

Let $\pi:(Y,R)\to(Y_0,R_0)$ be that extension, $b=\pi(y)$,
$F=\pi^{-1}(b)$, and $K$ the compact group of isometries of $F$
for its fiber metric. Consider the closed subset of $G\times K$
\[
 \mathcal D=\{(a,u):\exists n_i\to+\infty,\ T^{n_i}\to a,\
 R^{n_i}|_F\to u\ \text{uniformly as maps into }Y\}.
\]
Closedness follows by diagonal selection with the integer at step $i$
exceeding $i$. This set projects onto $G$. Indeed apply induction
to $b$ and $a$. The restrictions $R^{n_i}|_F$ are equicontinuous
as maps into $Y$. On the compact same-fiber relation, sufficiently
small fiber distance implies small ambient distance uniformly in the
fiber. Arzelà--Ascoli gives a uniform subsequential limit taking values
in $F$ since $R_0^{n_i}b\to b$. Continuity of the fiber metric
makes the limit an isometry. An isometric embedding of a compact
metric space into itself is onto, since iterating a point at positive
distance from its image would give an infinite separated sequence.

The set $\mathcal D$ is a semigroup. Given $(a,u),(a',u')$ with
realizing sequences $n_i,m_j$, first fix $i$ and let $j\to\infty$.
Then $R^{n_i+m_j}|_F$ converges uniformly to $R^{n_i}\circ u'$.
Since $u'(F)\subseteq F$, these maps in turn converge uniformly to
$u\circ u'$ as $i\to\infty$. A diagonal choice realizes $(aa',uu')$.

Choose $(T,k)\in\mathcal D$ and the positive $s_j$ above with
$k^{s_j}\to1$. Its powers give $(T^{s_j},k^{s_j})\to(T,1)$.
By closedness and tail density $G\times\{1\}\subseteq\mathcal D$.
Evaluate at $y$ to finish the induction.
\end{proof}

Apply the proposition with $g=T$ to the orbit closure of $(y,\ldots,y)$
under $R\times R^2\times\cdots\times R^\ell$. This product is distal,
so its orbit closures are minimal \cite{FurDistal}. Uniform convergence
$T^{n_i}\to T$ gives $n_i\in S$ eventually. This proves
Theorem~\ref{th:distal}(2), completing the proof of the theorem.
The same argument allows signed linear multiples, or even distinct
distal systems and points.

\clearpage
\section[Jointly intersective ordinary polynomials]{Jointly intersective ordinary polynomials}\label{sec:polynomial}
\markboth{21. Polynomial configurations in distal systems}{}
Theorem~\ref{th:distal}(1) includes ordinary polynomials vanishing
at zero. There is a further conclusion for ordinary polynomials
when the constant terms need not vanish. Call $p_1,\ldots,p_k\in\Z[t]$
\emph{jointly intersective} if for every $m\ge1$ some $b\in\Z$
satisfies $m\mid p_i(b)$ for every $i$. For instance $p_1(t)=t-1$
and $p_2(t)=(t-1)^2$ pass this test. We retain a separate averaging
argument for this class. It compares polynomial configurations on
prescribed shifts with their ordinary interval averages.

\subsection{A criterion for placing the averaging times}
For the system of Section~\ref{sec:nearreturns} set
\[
 V_r=\{v\in\N:v\ge r,\ \Delta(v)<2^{-r-2}\}\quad(r\ge1).
\]
Then $1+V_1\subset S$. Shift invariance gives
$\Delta(v+w)\le\Delta(v)+\Delta(w)$. Also, for any $|\lambda|=1$
we may choose $s_j\in D_j$ with $\lambda^{s_j}\to1$ and have
$s_j-1\in V_r$ for all sufficiently large $j$ at each fixed $r$.
Thus the sets decrease, are nonempty and have $\min V_r\to\infty$, with
\begin{align}
 V_{r+1}+V_{r+1}&\subseteq V_r,\label{eq:Vsum}\\
 \forall\lambda\in\C,\quad |\lambda|=1&\ \Longrightarrow\
       \exists v_r\in V_r:\ \lambda^{1+v_r}\to1.
       \label{eq:Vphase}
\end{align}
In particular if $\lambda^v\to1$ uniformly for $v\in V_r$ as
$r\to\infty$, then $\lambda=1$. These are the only properties
of the $V_r$ used below.

A weight on a set is a finitely supported probability on it.
Write $R^m f=f\circ R^m$ and take inner products linear in the first
variable. Our averages will be compared in norm, allowing integration
against any fixed bounded function.

\begin{proposition}\label{prop:polyweights}
Let $(Y,R)$ be minimal distal and $\nu$ an ergodic invariant
probability. For $p_i\in\Z[t]$ and $f_i\in L^\infty(\nu)$ put
\[
 F(n)=\prod_{i=1}^k R^{p_i(n)}f_i,\qquad
 L_F=\lim_{M\to\infty}\frac1M\sum_{h=1}^M F(h)
       \quad\text{in }L^2(\nu).
\]
For every $a\in\Z,\ r\ge1$ and $\epsilon>0$ there is a weight
$w$ on $a+V_r$ with
\[
             \left\|\sum_n w_n F(n)-L_F\right\|_2<\epsilon .
\]
One weight works for any prescribed finite list of these tests,
even on different systems.
\end{proposition}

The simultaneous assertion will be indispensable in the induction.
The averaging polynomials may have arbitrary constant terms. We recall
existence and uniformity of the indicated limit below.

\subsection{One generator of a distal action}

We use the usual measure-theoretic notion of a distal action:
a tower from the point with compact extensions at successor
stages and generated joins at limits. We recall three standard
facts in the form needed below. An ergodic invariant probability
on a topologically distal system gives a distal action
\cite[\S2.5]{MRR}. A factor of an ergodic distal action is distal
\cite[Proposition~3.14]{ITs}. In the ergodic case a compact
extension has a model with fiber a compact homogeneous space $K/L$
with its invariant probability, on which the fiber maps act by
translations from $K$ depending measurably on the base point
\cite[\S1]{ITD}. The spaces here are standard probability spaces
and the acting groups will be $\Z$ and $\Z^2$.

\begin{lemma}\label{lem:onelinear}
Let $D,B$ be commuting invertible probability-preserving
transformations generating a jointly ergodic distal action on
$(Z,\xi)$. Write $P_B$ for projection onto the $B$-invariants.
For $g\in L^2(\xi)$ and each $r$, there are weights $\alpha$ on
$V_r$ making
\[
                  \left\|\sum_h\alpha_h B^h g-P_Bg\right\|_2
\]
arbitrarily small, simultaneously for any finite list of tests.
Neither $D$ nor $B$ need be ergodic on its own.
\end{lemma}

\begin{proof}
Let $C_r$ be the norm-closed convex hull of $\{B^h g:h\in V_r\}$.
These are decreasing, nonempty and weakly compact. Write $u_r$
and $u$ for the points of least norm in $C_r$ and $\bigcap_r C_r$,
respectively. Then $\|u_r\|\uparrow\|u\|$, by taking a weak cluster
point and using weak lower semicontinuity. For $v\in V_{r+1}$
we have $B^v u\in C_r$ by \eqref{eq:Vsum}, applied to
$u\in C_{r+1}$. The midpoint of $u$ and $B^v u$ belongs to $C_r$.
The parallelogram identity gives
\[
 \sup_{v\in V_{r+1}}\|B^v u-u\|_2^2
         \le 4(\|u\|_2^2-\|u_r\|_2^2)\longrightarrow0 .
\]
On the factor generated by all $D^iB^j u$, the same uniform
convergence holds for every $L^2$ function. Indeed it holds
first for these translates by commutation, then for bounded
Lipschitz functions of finitely many of them, and finally by
density, since all powers are isometries. By \eqref{eq:Vphase}
the only $B$-eigenvalue on this factor is $1$.

We claim $B$ acts trivially there. Otherwise, in a distal tower
for this factor, take the first stage on which $B$ acts
nontrivially. This cannot be a limit stage. In the homogeneous
model for the successor step, $B$ fixes the base, so acts on the
fibers by translations. By Peter--Weyl, $L^2(K/L)$ is spanned by
countably many finite-dimensional $K$-invariant spaces. On some
one of these, the unitary matrix $M(z)$ of the $B$-translation
is different from the identity on a positive-measure set of base
points $z$. Otherwise all the translations would act trivially on
fiber functions almost everywhere.

Let $N(z)$ represent the $D$-translation, taking the representation
by pullback under the inverse translation. Commutation gives
$M(Dz)=N(z)M(z)N(z)^{-1}$. Now $D$ is ergodic on the base
because $B$ fixes it. Hence the characteristic polynomial of $M(z)$
is constant almost everywhere and has a root $\lambda\ne1$.
The projection onto its $\lambda$-eigenspace is measurable: use a
polynomial in $M(z)$ taking value $1$ at $\lambda$ and $0$ at the
other distinct eigenvalues. Applying it to a suitable fixed basis
vector gives a nonzero measurable field of fiber functions, of
bounded $L^2$ norm. This is an eigenfunction for $B$ with
eigenvalue $\lambda^{-1}$ in our pullback convention, a
contradiction.

Thus $u=P_Bu=P_Bg$, where the last equality holds because all of
$C_r$ projects to $P_Bg$. Approximating $u$ in $C_r$ proves the
lemma. For several tests take the convex hull in the finite Hilbert
direct sum using the same $h$ in every coordinate. The estimate for
$u$ then holds on each coordinate separately, so the argument with
the generated factor applies in each of the original systems.
\end{proof}

\subsection{A joining for the polynomial parameter}

We give the details connecting Lemma~\ref{lem:onelinear} to
polynomials. Moving constant terms into the functions and
multiplying together functions with identical remaining exponents,
we may assume that the $p_i$ are distinct, nonconstant and vanish
at zero. Any constant exponent gives a fixed bounded multiplier,
which can be put back after approximation, since multiplication
by it is bounded on $L^2$.

We use the polynomial norm convergence and characteristic factor
theorems in the forms recorded by Huang, Shao and Ye
\cite[\S2.9 and Theorems~2.24 and~4.1]{HSYpoly}. First,
\begin{equation}\label{eq:ordinaryuniform}
       \sup_{b\in\Z}\left\|\frac1M\sum_{h=1}^M F(b+h)-L_F\right\|_2
             \longrightarrow0 .
\end{equation}
Indeed any intervals of increasing lengths form a F{\o}lner
sequence, and interleaving with the original intervals identifies
the limit. Second, if the polynomials are nonconstant and pairwise
distinct modulo constants and some input is orthogonal to
$\mathcal Z_\infty$, then $L_F=0$. Here $\mathcal Z_\infty$ is
the join of the finite-step Host--Kra factors; it has a minimal
pro-nilsystem model, that is, an inverse limit of minimal
nilsystems.

On $\Omega=(Y^k)^\Z$ let $B$ be the left shift and $D$ act
diagonally by $R$. Write $z_{i,t}$ for the $(i,t)$ coordinate.
Define
\[
  (\omega_y)_{i,t}=R^{p_i(t)}y,\qquad
  \xi=\lim_{N\to\infty}\frac1N\sum_{n=1}^N
               (y\mapsto B^n\omega_y)_*\nu .
\]
For products of continuous coordinate functions, convergence follows
by integrating \eqref{eq:ordinaryuniform}. Their span is uniformly
dense in $C(\Omega)$, proving weak convergence. The law $\xi$ is
$B$-invariant by averaging and $D$-invariant since
$D\omega_y=\omega_{Ry}$. Each marginal is $\nu$. Consequently for
$G(z)=\prod_i f_i(z_{i,0})$ we have
\begin{equation}\label{eq:cylinderpoly}
  \langle B^hG,B^lG\rangle_\xi
    =\lim_{N\to\infty}\frac1N\sum_{n=1}^N
       \langle F(n+h),F(n+l)\rangle_\nu .
\end{equation}
This works also for bounded measurable inputs: approximate them
in $L^2(\nu)$ by uniformly bounded continuous functions and
telescope the products. The common marginals bound the errors
independently of all times. The argument applies to any two finite
cylinder products.

\heading{Joint ergodicity.}
For a continuous cylinder product $H$ put $H_n(y)=H(B^n\omega_y)$,
and write $L_H$ for the ordinary $L^2(\nu)$ limit of its averages.
For two such products $H,J$ the mean ergodic theorem gives
\begin{align*}
 \langle P_B H,J\rangle_\xi
 &=\lim_{M\to\infty}\lim_{N\to\infty}\frac1N\sum_{n=1}^N
       \left\langle\frac1M\sum_{h=1}^M H_{n+h},J_n\right\rangle_\nu\\
 &=\langle L_H,L_J\rangle_\nu .
\end{align*}
Indeed \eqref{eq:ordinaryuniform} allows replacement of the inner
average by $L_H$ with error tending to zero uniformly in $n$,
after which one averages $J_n$. Since the left side equals
$\langle P_B H,P_B J\rangle_\xi$, the map $P_B H\mapsto L_H$
extends to an isometry from the $B$-invariants into $L^2(\nu)$.
It carries $1$ to $1$ and intertwines $D$ and $R$. Ergodicity of
$R$ now implies joint ergodicity of $D,B$.

\heading{A distal factor, not necessarily the whole joining.}
Retain in full all coordinates with $p_i(t)=a_i t$. For the
remaining coordinates retain only their projections to the minimal
pro-nilsystem model $(Z,Q)$ of $\mathcal Z_\infty$. This defines
a factor $\mathcal H$: coordinate projections are defined
simultaneously almost everywhere since the number of coordinates
is countable and every marginal is $\nu$.

In each linear sequence $z_{i,t}=R^{a_i t}z_{i,0}$ almost surely,
by construction. Its action is therefore modeled on $Y$ by
$(u,v)\mapsto R^{u+a_i v}$. For the nonlinear indices $I$ the
projected law is carried by the closure of
\[
  \left\{\big(Q^{p_i(n+t)}z\big)_{i\in I,t\in\Z}:
                         n\in\Z,\ z\in Z\right\}.
\]
Indeed its integrals against cylinder products are the same limits
as in the definition of $\xi$, now evaluated on this factor.
By Huang, Shao and Ye \cite[Theorem~5.5(1)]{HSYtop}, this
closure is a minimal pro-nilsystem under the joint action of the
diagonal and the shift. We omit this component if $I$ is empty.
Each displayed model is topologically distal, as is their product:
a distinct pair is distinguished in at least one component.
Thus the joint law on $\mathcal H$ is an ergodic invariant law on
a distal model, so Lemma~\ref{lem:onelinear} applies.

\subsection{Orthogonality of the omitted terms}

We claim that, for any $r$ and $\eta>0$, there is a weight
$\alpha$ on $V_r$ such that
\begin{equation}\label{eq:polyshift}
       \left\|\sum_h\alpha_h B^h G-P_B G\right\|_{L^2(\xi)}<\eta ,
\end{equation}
again simultaneously for finitely many tests. Expand each nonlinear
input as $\EE(f_i\mid\mathcal Z_\infty)$ plus its orthogonal
remainder. Write the expansion as $G=G_0+\sum_j H_j$ where
$G_0$ uses all projections and thus belongs to $L^2(\mathcal H)$.
The projection $P_B$ on that subspace agrees with its restriction
from the full space by the mean ergodic theorem.

In $H_j$ mark a nonlinear coordinate $i$ with input orthogonal
to $\mathcal Z_\infty$. By \eqref{eq:cylinderpoly} the correlation
$\langle B^h H_j,H_j\rangle_\xi$ is computed by averaging integrals
with polynomial lists $p_s(n+h)$ and $p_s(n)$. The marked
$p_i(n+h)$ cannot agree modulo constants with any other exponent
in its own list. For each $s$ it can agree modulo constants with
$p_s(n)$ for at most one $h$. Indeed, if
$p_i(n)=c n^d+c'n^{d-1}+\cdots$, the coefficient of $n^{d-1}$
in $p_i(n+h)$ is $dch+c'$, and $d\ge2$. Outside the resulting
finite exceptional set, combine all other coincidences. The marked
input survives and is still orthogonal after any constant shift.
The characteristic factor theorem therefore gives
\[
       \langle B^h H_j,H_j\rangle_\xi=0
          \quad\text{for all but finitely many } h .
\]
In particular $P_BH_j=0$. This argument would fail for a marked
linear term, which is the reason for retaining the linear
coordinates in full.

Choose a weight $\gamma$ on $V_{r+1}$ for $G_0$ with error
$<\eta/2$ by Lemma~\ref{lem:onelinear}. Choose $M$ points of
$V_{r+1}$ with all nonzero pairwise differences outside all the
exceptional sets. This is possible successively, since $V_{r+1}$
is unbounded. For their uniform weight $\rho$ the average of $H_j$
has norm $\|H_j\|_2/\sqrt M$ by orthogonality. Take $M$ large
enough that the sum of these norms is $<\eta/2$. The convolution
$\alpha=\gamma*\rho$ works in \eqref{eq:polyshift}: its support
lies in $V_r$ and the two commuting averages are contractions
fixing invariants. For several tests take the union of the
exceptional sets and use the simultaneous form of the lemma.

\subsection{Comparing weighted and interval averages}

\begin{proof}[Proof of Proposition~\ref{prop:polyweights}]
We start with $a=0$. Use the normalized lists above. At each
positive degree count the number of different leading coefficients
among polynomials of that degree. The type is this vector of
counts read from the highest degree down, padded by leading zeros.
With the maximum degree bounded, lexicographic order is
well-founded. Induct on the maximal type in a finite list of
tests. Constant tests impose no restriction.

Fix $\delta>0$. Choose one weight $\alpha$ on $V_{r+1}$ as in
\eqref{eq:polyshift} with error $<\delta$ for every test. Choose
$M$ so large that for all tests
\[
 \left\|\frac1M\sum_{h=1}^M B^h G-P_BG\right\|_2<\delta ,
 \qquad
 \sup_n\left\|\frac1M\sum_{h=1}^M F(n+h)-L_F\right\|_2<\delta .
\]
This uses the mean ergodic theorem and \eqref{eq:ordinaryuniform}.
Set $b_h=\alpha_h-M^{-1}\ind_{[1,M]}(h)$. Then
$\sum_h|b_h|\le2$ and $\|\sum_h b_h B^hG\|_2<2\delta$.

For $h,l$ in the finite support of $b$, consider
\[
 C_{h,l}(n)=\langle F(n+h),F(n+l)\rangle_\nu .
\]
Choose a polynomial $q$ of smallest positive degree in the list
for $F$. Apply $R^{-q(n+l)}$ to the whole integrand, without
changing the integral. The exponents are now
\[
       p_i(n+h)-q(n+l),\qquad p_i(n+l)-q(n+l).
\]
Above degree $\deg q$ the leading coefficients are unchanged,
even though each appears twice. At degree $\deg q$ the set of
coefficients is translated by minus the leading coefficient of
$q$, and zero drops out. Thus the type decreases strictly.
Combining exponents modulo constants expresses $C_{h,l}$ as the
integral of a smaller-type test times a bounded fixed function.
This is why we compare two shifted products, not a shifted product
and its limit.

By induction and \eqref{eq:cylinderpoly} there is a single weight
$\beta$ on $V_{r+1}$ such that
\[
  \left|\sum_n\beta_n C_{h,l}(n)
                -\langle B^hG,B^lG\rangle_\xi\right|<\delta^2/4
\]
for every required pair and original test. Indeed the second term
is the ordinary average of $C_{h,l}$, and we can take the finitely
many norm tolerances small enough to absorb the fixed multipliers
by Cauchy--Schwarz. Expanding the squared norms gives
\begin{align*}
 \sum_n\beta_n\left\|\sum_h b_h F(n+h)\right\|_2^2
 &\le \left\|\sum_h b_h B^h G\right\|_2^2
        +\frac{\delta^2}{4}\left(\sum_h|b_h|\right)^2
 <5\delta^2 .
\end{align*}
By Cauchy--Schwarz and our choice of $M$,
\[
    \left\|\sum_{n,h}\beta_n\alpha_h F(n+h)-L_F\right\|_2
                  <(\sqrt5+1)\delta .
\]
The weight $\beta*\alpha$ is supported on $V_r$ by
\eqref{eq:Vsum}. Choosing $\delta$ sufficiently small completes
the induction, including the restoration of fixed multipliers.
For arbitrary $a$ apply the result to $F(n+a)$, whose ordinary
limit is unchanged by \eqref{eq:ordinaryuniform}, and translate
the weight by $a$.
\end{proof}

\heading{Returning to open sets.}
Let $U$ be nonempty and open in a minimal distal system. Choose an
ergodic invariant probability $\nu$. Its support is all of $Y$, so
$\nu(U)>0$. For a jointly intersective family $p_1,\ldots,p_k\in\Z[t]$,
take $f_i=1_U$. The polynomial theorem of Bergelson, Leibman and
Lesigne \cite[Theorem~1.4]{BLL} gives
$\langle L_F,1_U\rangle_\nu>0$. Apply
Proposition~\ref{prop:polyweights} with $a=1$ and error smaller
than half this number. Some $n$ in the support of the weight then satisfies
\[
 U\cap\bigcap_{i=1}^k R^{-p_i(n)}U\ne\varnothing .
\]
Since $n\in 1+V_r\subset S$ and $r$ is arbitrary, this gives the
additional ordinary polynomial conclusion for the same set $S$.
Testing a singleton in a finite cycle shows why joint intersectivity
is necessary for a conclusion in all minimal distal systems.

\subsection{Why the pointwise assertion stops at linear polynomials}
Can the open-set assertion for polynomials and the pointwise
assertion for multiples be combined? They cannot, even if we
replace $S$ by $\N$. The obstruction for squares follows from
Pavlov's interpolation construction
\cite[Theorem~4.1 and Corollary~5.1]{Pavlov}. Prescribe a last
coordinate away from zero eventually and exclude the finitely
many early iterates using the irrational base coordinate. See
also the distal interpolation question in
\cite[Question~8.4]{KLMPR}. Here is a direct version which controls
every square in a single skew product.

\begin{proposition}\label{prop:squarepoint}
There is a strictly ergodic distal homeomorphism $R$ of $\T^2$
with $R^{n^2}(0,0)=(n^2\alpha,1/2)$ for all $n\ge1$.
\end{proposition}
\begin{proof}
Choose $1,\alpha,\beta$ rationally independent. We construct a
continuous real $f$ on $\T$ and put
\[
                  R(x,y)=(x+\alpha,y+\beta+f(x)).
\]
Let $t_i=i^2,\ i\ge0$, and take $1=a_0<a_1<\cdots$ with
$t_i-t_{i-1}\ge 2^j$ for all $i\ge a_j$. In block $j$, where
$a_j\le i<a_{j+1}$, correct the previous values by a coboundary
$f_j=g_j(\cdot+\alpha)-g_j$ as follows. Write $G=\sum_{l<j}g_l$.
Prescribe real numbers $c_{t_i}\in[-1/2,1/2]$ with
\[
       c_{t_i}\equiv \tfrac12-t_i\beta-G(t_i\alpha)+G(0)
                                \pmod1 .
\]
At $t_{a_j-1}$ and $t_{a_{j+1}}$ prescribe zero. Interpolate
linearly, sample at the integers and extend by zero outside these
endpoints. Thus $|c_{u+1}-c_u|\le2^{-j}$ everywhere.

Put $L=t_{a_{j+1}}$. Choose a continuous bump $0\le\psi\le1$
with $\psi(0)=1$ supported in an arc so short that its translates
by $u\alpha,\ -1\le u\le L+1$, are disjoint with total length
$<2^{-j-2}$. Set
\[
  g_j(x)=\sum_u c_u\psi(x-u\alpha),\qquad
  f_j(x)=\sum_u(c_{u+1}-c_u)\psi(x-u\alpha).
\]
These finite sums have the required coboundary relation and
$\|f_j\|_\infty\le2^{-j}$. We have $g_j(u\alpha)=c_u$ throughout
$0\le u\le L$, even at nodes with zero coefficients. Thus no
previously prescribed value changes.
The sum $f=\sum_j f_j$ is continuous. Telescoping gives
\[
  t_i\beta+\sum_{u=0}^{t_i-1} f(u\alpha)
   =t_i\beta+\sum_j\big(g_j(t_i\alpha)-g_j(0)\big)
   \equiv\tfrac12\pmod1\quad(i\ge1),
\]
since all blocks after the one containing $i$ contribute zero.

The support lengths are summable, so $g=\sum_j g_j$ is finite
almost everywhere for circle Haar measure and
$f=g(\cdot+\alpha)-g$ on an invariant conull set.
Every invariant law projects to Haar measure on the base.
Thus $(x,y)\mapsto(x,y-g(x))$ conjugates it there to an invariant
law of translation by $(\alpha,\beta)$, necessarily Haar measure
on $\T^2$. The inverse fiber translation preserves Haar measure
by Fubini, so Haar is the only invariant law for $R$. Its full
support implies minimality, since any proper nonempty closed
invariant set would carry an invariant probability. The base
distance and, for points over one base point, the fiber distance
are preserved, proving distality.
\end{proof}

The neighborhood $\T\times(-1/4,1/4)$ of the origin misses every
positive square iterate of that point. This does not contradict
the open-set result: the initial point in an open-set return is
chosen as part of the configuration.

\addtocontents{toc}{\protect\tocgroup{Theorem D. Prescribing the number of ergodic measures}}
\section[Forcing many ergodic measures]{How to force many ergodic measures}\label{sec:records}

We start afresh with Theorem~\ref{main}; the letters for the
parameters and the auxiliary system are local to this proof. For
a singleton $\Prof$ use the odd positive integers and the alternating
two-cycle. Every minimal system carries an ergodic probability, so
both assertions follow. Assume from now on that $|\Prof|\ge2$.

\paragraph{Idea of the proof.}
Call $p\in\Prof$ a profile. To distinguish profiles we ask successively for
individual bits, repeating each question infinitely often. For each profile
we must be able to ask \emph{all} its questions of a single ergodic
measure. We arrange simultaneous tests for the first $m$ answers and
make the errors summable. This avoids selecting a component of large
weight, which would not work at the countable threshold.
The witness, on the other hand, must compare only opposite answers to
the \emph{same} question. It can therefore use a fixed finite alphabet.
The full profile is carried by a sequence of auxiliary states which
eventually agree almost surely. The last part of the proof shows why no
extra ergodic measures are hidden in the auxiliary coordinates.

\paragraph{Plan and dependencies.}
It is helpful to distinguish three parts of the proof.
\begin{enumerate}
\item A \emph{record} is an integer displacement together with extra information.
Two suitably separated records giving opposite answers to the same
question produce a forbidden distance. In any minimal system avoiding
these distances the two answers are distinguishable by closed
relations on $X^2$. We specify finite graphs that force an ergodic law
with each prescribed list of answers.
\item We construct the integers and graphs
(Section~\ref{sec:build}) and a fixed finite palette
(Sections~\ref{sec:carry}--\ref{sec:phases}). The color changes on
each forbidden distance. We need the more precise rule in
Lemma~\ref{lem:color} about a \emph{single} record, too.
\item We pass to a compact extension of the space of colorings.
To exclude extra measures we show first that one profile determines
at most one invariant law, then match this profile with the one in
the first part of the proof. Finally we show that coding one color
by ones and all the others by zeros preserves the distinction between
the laws (Sections~\ref{sec:law}--\ref{sec:identify}).
\end{enumerate}

The finite constructions draw on the graph and sphere methods
of \cite{finite,four} and the circle of Hamming estimates in
\cite{LWYZ}. We prove the finite ingredients for this theorem in
Appendices~\ref{tools}--\ref{app:local}. In particular, the argument
for Theorem~\ref{main} does not use the torus lemma,
Proposition~\ref{word} or the conclusion of Theorem~\ref{th:four}.

\subsection{Records and pairs of graphs}
Write $k_i=1+v_2(i)$, where $v_2(i)$ is the exponent of 2 in $i$.
Thus $k_i\le i$ and each integer $k\ge1$ occurs infinitely often.
A record consists of a signed integer $d$, an interval of ranks $[i,l]$
with $i<l$, and a bit $a\in\bits$. We say that it answers question $k_i$
with $a$. Distinguish different records even if their numbers agree.
Use the set
\begin{equation}\label{eq:R}
 R=\{|d-d'|: l<i',\ k_i=k_{i'},\ a\ne a'\},
\end{equation}
where the records in the formula are $(d,[i,l],a)$ and $(d',[i',l'],a')$.
We will ensure that all these differences are nonzero. In this proof
$R=R(\Prof)$. For instance the question indices start
$1,2,1,3,1,2,1,4$. A record starting at $2$ and ending before
$6$ can be paired with one starting at $6$ if their bits differ;
a record starting at $3$ cannot be paired with one starting at $6$.
This use of separated intervals prevents interference between the
two later coding operations.

Write $\graph(T^d)=\{(x,T^dx):x\in X\}$. For a minimal system $(X,T)$ define
\[
 F_{k,a}=\bigcap_{u=1}^{\infty}\overline{
  \bigcup_{\substack{k_i=k,\ i\ge u\\\text{records answering }a}}
            \graph(T^d)} \ \subseteq X^2 .
\]
The union uses all right endpoints for the permitted left endpoints.
These sets are closed and invariant under $T\times T$.

\begin{lemma}\label{lem:cross}
If $R$ fails recurrence in $(X,T)$, then
$F_{k,0}\cap F_{k,1}=\varnothing$ for every $k$.
\end{lemma}
\begin{proof}
Suppose instead that $M$ is a nonempty minimal subsystem of this
intersection. Both coordinate projections are onto. Fix a nonempty open $U$,
and choose a compact $C\subset U$ with nonempty interior.
The closed set
$E=\mathrm{pr}_1(M\cap(X\times C))$ has interior: finitely many translates
of $M\cap(X\times\mathrm{int}\, C)$ cover $M$, so finitely many translates
of $E$ cover $X$. A finite union of closed sets of empty interior
cannot cover $X$. The relation $M$ meets $\mathrm{int}\,E\times U$ by
the definition of $E$. By $F_{k,0}$ choose a record $d$ with bit zero
and $k_i=k$ such that $O=\mathrm{int}\,E\cap T^{-d}U$ is nonempty.
Now $M$ meets $O\times U$, so by $F_{k,1}$ there is a record $d'$ with
bit one, $k_{i'}=k$, $i'>l$, and $O\cap T^{-d'}U\ne\varnothing$.
The two hits in $U$ differ by $|d-d'|\in R$. Notice that the second
approximation is taken only after the end of the first interval is known.
Since $U$ was arbitrary, $R$ would be recurrent in $(X,T)$.
\end{proof}

\subsection{Simultaneous finite tests}

We now give the criterion which will force many measures.
The graphs in a test come in pairs. Large chromatic number on the
first side will let us change a coordinate without changing a long
binary list. Small independence ratio on the second side will turn
this fact into a measure estimate. We call the first coordinates
\emph{high} and the second ones \emph{auxiliary}.
Let $L_i$ be positive integers and $\sum_i\eta_i<\infty$, $\eta_i>0$.
For every $p\in\Prof$ and $m\ge1$ require one diagram for the roles
$i=1,\ldots,m$ with answers $a_i=p(k_i)$. It suffices to build one
diagram per occurring length-$m$ prefix, since $k_i\le m$.
A diagram consists of finite directed graphs $X_i,Y_i$ with nonempty
vertex sets, and an integer label $P$ on the product of all these sets.
Write $\mathcal Y=\prod_{i\le m}Y_i$, using a graph name also for its
vertex set. Chromatic numbers and independence numbers refer to the
underlying undirected graphs; $\alpha(Y)$ is the largest cardinality
of an independent set in $Y$. The conditions are:

\begin{enumerate}
\item For every $i$ require
\begin{equation}\label{eq:sim}
  \chi(X_i)> 2^{m^3|\mathcal Y|\prod_{i<j\le m}|X_j|},
  \qquad \alpha(Y_i)/|Y_i|\le\eta_i .
\end{equation}
\item Whenever only $x_i$ and $y_i$ change, each along an arc of its
graph, $L_i+\Delta P$ must be a record with left endpoint $i$ and answer
$a_i$. Here and below $\Delta$ denotes the new value minus the old.
\end{enumerate}

\begin{proposition}\label{prop:force}
Suppose the diagrams exist. For any minimal system $(X,T)$ and
every $p\in\Prof$ there is an ergodic probability $\mu$ on $X$ with the
following property: for each $k$, every weak limit of
\begin{equation}\label{eq:graph}
 (\mathrm{id},T^{L_i})_*\mu,\qquad i\to\infty,\quad k_i=k,
\end{equation}
is supported on $F_{k,p(k)}$. In particular a minimal system witnessing
nonrecurrence for $R$ has at least $|\Prof|$ ergodic measures.
\end{proposition}

\begin{proof}
Fix $p$ and $x\in X$. Let $D_i$ consist of the numerical values of all
records with left endpoint $i$ and bit $p(k_i)$. Take a countable basis of
open rectangles $V\times W$ in $X^2$. For each $i$ list the basis
rectangles missed by all graphs for $D_i$. For one such rectangle the
set
\[
 E=\{s\in\Z:T^s x\in V,\ T^{s+L_i}x\in W\}
\]
has no difference in $D_i-L_i$: if $s,s+d-L_i\in E$, then
$(T^s x,T^{s+d}x)\in V\times W$.

Use the diagram for $m$. At each high tuple $\mathbf x=(x_1,\dots,x_m)$
make one binary list: for every $\mathbf y\in\mathcal Y$, for every
$i\le m$, and for up to the first $m$ rectangles on its list, record
membership in $E$ for the $m$ consecutive integers beginning at
$P(\mathbf x,\mathbf y)$. There are at most $m^3|\mathcal Y|$ bits.
Color $X_1$ by these lists for all choices of the later high coordinates.
By \eqref{eq:sim}, the ends of some arc have identical lists; freeze
the source of this arc and remember its target. Continue with $X_2$
and so on. Each equality already obtained remains true for all
subsequent choices since it included every later tuple. At the resulting
tuple we can change any \emph{one} high coordinate to its remembered
target without altering the list.

For each tested $E$ of role $i$, fixed word position and fixed other
auxiliary coordinates, the successful $y_i$ form an independent set.
Indeed if two successes form an arc, transfer the second success
to the remembered target in $X_i$. The label difference would then
belong to $D_i-L_i$. Thus the empirical measure
\[
 \lambda_m=\frac1{m|\mathcal Y|}
 \sum_{\mathbf y\in\mathcal Y}\sum_{s=0}^{m-1}
       \delta_{T^{P(\mathbf x,\mathbf y)+s}x}
\]
gives each tested $V\cap T^{-L_i}W$ mass at most $\eta_i$.
Take a weakly converging subsequence with limit $\lambda$ as $m\to\infty$.
For a continuous $f$ the two endpoints of each interval give
$|\int(f\circ T-f)\,d\lambda_m|\le2\|f\|_\infty/m$. Thus $\lambda$
is invariant. Each fixed rectangle on a fixed list is tested once $m$
exceeds both its index and its role. Since $V\cap T^{-L_i}W$ is open,
its mass under $\lambda$ is at most the lower limit of the
corresponding masses. This is one measure for all $i$.

Write $\lambda=\int\mu\,d\tau(\mu)$ for its ergodic decomposition.
For each basis rectangle $B=V\times W$ let $J_B$ be the set of $i$
for which $B$ was on the list, not just the finite sublist. Then
\[
 \int\sum_{i\in J_B}\mu(V\cap T^{-L_i}W)\,d\tau(\mu)
 \le\sum_i\eta_i<\infty .
\]
There are only countably many $B$. Choose one ergodic component for
which every one of these series converges. If a point is outside
$F_{k,p(k)}$, some basis rectangle about it misses all graphs defining a
sufficiently late tail. Its $J_B$ contains all sufficiently large $i$
with $k_i=k$. Its masses under \eqref{eq:graph} tend to zero. By
openness it has zero measure in any weak limit. This proves the support
claim.

Two profiles differing at $k$ cannot share a component with the asserted
properties in a nonreturn system. Otherwise any subsequential limit in
\eqref{eq:graph}, which exists by compactness, would be supported on two
disjoint relations by Lemma~\ref{lem:cross}. Hence the components chosen
for distinct profiles are distinct. The null sets above are handled for
one fixed profile at a time; no uncountable intersection of conull sets
is being taken.
\end{proof}

\section{Constructing the records}\label{sec:build}

We must now meet two requirements at once. Proposition~\ref{prop:force}
favors a large collection of displacements, so that many relations in
a nonreturn system are forced to behave differently. A proper finite
coloring favors few constraints. Our construction gives a record
three effects, all of which can be read in the same integer:
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Location & Effect & Purpose\\
\midrule
Rank $i$ & Low digit changes & Read one bit\\
Ranks $i,\ldots,l-1$ & Selected mask steps & Exclude a wrong answer\\
Rank $l$ & A high edge & Supply the answer at the end\\
\bottomrule
\end{tabular}
\end{center}
We first describe the finite groups and the schedule. The last
subsection gives the actual integers, using the Chinese remainder
theorem. The table describes additions without carries;
Section~\ref{sec:carry} takes care of all other additions.

\subsection{A rank has a profile and a bit}
At each rank $t$ we choose a profile $p_t\in\Prof$ and a bit
$\rho_t\in\bits$. For a rank used by role $i$ of a diagram, require
$\rho_t=p_t(k_i)$. The two pieces of information have different jobs:
$\rho_t$ says which of two high-coordinate tests reads this rank,
whereas $p_t$ tells us how this rank answers \emph{every} question.
It is not required that $p_t(k_j)=\rho_t$ for other $j$.

At $t$ the actual channels are
\[
 \mathcal I_t=\{(a,i):a\in\bits,\quad 1\le i\le t,\quad a\ne p_t(k_i)\}.
\]
Thus there are $t$ of them. A channel carries a mask, meaning an additional
finite cyclic coordinate. For each $i$ fix
\[
 B_i=q_i=2^{i+5},\qquad \beta_i=B_i^{-1},\qquad
 \eta_i=2/B_i+1/(q_i-1).
\]
The $B_i$ possible kinds of mask steps are called bands; $q_i$ is the
size of a separate low graph. Note $\sum_i\eta_i<\infty$.

\paragraph{The local data we use.}
Apply Lemma~\ref{lem:local} in Appendix~\ref{app:local} with these
channels, band counts $B_i$, spectral tolerances $\beta_i$, and any
fixed ordering of the channels (e.g.\ by $i$). We recall precisely what we need. At each rank $t$ there is a
cyclic high group $H_t$ of order $c_t$ with a directed Cayley graph
of arbitrarily prescribed chromatic lower bound. There is a cyclic
group $Y_{a,i,t}$ for each actual channel, with allowed translations
in each band. All group orders at the rank can be pairwise coprime
and avoid any prescribed finite list of primes. The whole tuple of
addresses determines a unit quaternion $P_t$ and a bad event at $t$.
We call a bad rank a \emph{trigger}. We require probability
less than $2^{-t-3}$ for a trigger under independent uniform addresses.
For each actual $(a,i)$ and $j\le B_i$ there is an angle
$\theta_{a,i,j,t}\in[0,\pi/2]$ and a complex unit $U_{a,i,j,t}$.
The angle and unit depend only on the high coordinate and this
channel. For inactive $(a,i)$ with $i\le t$ set $\theta=0$, $U=1$.
They have no mask.

The short list below suffices for the construction. The terminology
\emph{horizontal} means that the high coordinate changes while all
the masks are fixed; \emph{vertical} means that a single mask changes
by its prescribed step with the high coordinate fixed. For any prescribed
small $\delta_t>0$ the properties are:
\begin{enumerate}
\item A high edge, in either direction, changes each angle and unit by
less than $\delta_t$; $\|P'_t+P_t\|<\delta_t$ if either end is not bad.
\item A band-$b$ mask step in one channel fixes all other channels'
angles and units. In this channel the angles through $b$ and the units
before $b$ stay fixed. The $b$th unit is multiplied, to error $<\delta_t$,
by a prescribed root of unity (the inverse on a reverse step).
Later angles move by $<\delta_t$; later units move by $<\delta_t$
whenever the corresponding angle is positive at either end.
\item If the moving band's angle is not $\pi/2$, this mask step fixes
$P_t$ exactly and neither end is bad.
\item For the same channel at any nonempty finite set of its actual ranks,
choose one common uniform band and then independent uniform allowed
steps of that band at the ranks. Every complex eigenvalue of the
averaging operator is within $2/B_i$ of $[0,1]$.
\end{enumerate}
The roots and the precision $\delta_t$ are set in
Section~\ref{sec:phases}, using only the rank indices and finitely many
fixed continuous maps, before choosing the local groups. In particular
the orders of the masks can depend on the chromatic lower bound.

\subsection{Scheduling a whole diagram without circular choices}

Run through $m=1,2,\ldots$. For each occurring prefix of length $m$,
pick a representative $p\in\Prof$ and give its diagram one batch
of $m$ consecutive new ranks $l_1<\cdots<l_m$, with $l_1>m$. Insert
unused ranks before a batch as necessary. At every rank in this batch
put $p_{l_j}=p$, and at the rank $l_i$ of role $i$ put
$\rho_{l_i}=a_i=p(k_i)$. Unused ranks have arbitrary profiles and bits
and are fully constructed with chromatic threshold 3.

Let $X_i$ be the high graph at $l_i$. Give role $i$ the auxiliary set
\begin{equation}\label{eq:lowset}
 Y_i=[q_i]\times \prod_{\substack{i\le u<l_i\\p_u(k_i)\ne a_i}}Y_{a_i,i,u},
 \qquad [q]=\{0,\ldots,q-1\}.
\end{equation}
The crucial point is that \emph{all} the factors in \eqref{eq:lowset}
are known before starting this batch. Even if a rank $l_j<l_i$ in the
batch has $\rho_{l_j}\ne a_i$, it has $p_{l_j}(k_i)=a_i$, so is not
a factor. This is why a rank needs a profile, not just its own bit.

On $[q_i]$ choose uniformly a different label. Independently take a
common uniform band for all mask factors and apply independent allowed
steps in that band. The directed arcs of $Y_i$ are the possible
transitions. An empty product is a singleton with the identity
operator. The mask operator is diagonal in characters and has
eigenvalues of modulus at most one and real part at least $-2/B_i$.
On the first factor the eigenvalues are $1$ and $-1/(q_i-1)$.
Consequently the self-adjoint part of the product transition operator
is bounded below by $-\eta_i$. For an independent set of proportion
$u$, the inner product of its indicator with its transition average is
zero. Splitting off constants gives $0\ge u^2-\eta_i u(1-u)$, as needed.

Choose the local groups at ranks $l_m,\ldots,l_1$ in this
\emph{reverse} order, imposing exactly the chromatic threshold
in \eqref{eq:sim}, whose right side is now known at each choice.
Avoid all prime divisors of 10, earlier available radices and all
groups already chosen, including in this batch. The precision choices
in Section~\ref{sec:phases} do not involve group sizes.
Only now choose the digit radices for the batch, in \emph{increasing}
order of ranks, coprime to all mask orders known up through the
whole batch. Future mask orders avoid all these radices. Thus all
mask orders are pairwise coprime and coprime to every radix.
Write $A_t$ for the product of mask orders at ranks strictly below $t$
(empty product $1$).

Here is a check on the order of choices. Increasing $|X_i|$ can
increase the sizes of masks created at $l_i$. But these masks occur
in none of the graphs $Y_j$ of this batch. They will matter only when
the next batch is started. This is what permits a backward choice of
chromatic numbers followed by forward choices of digit sizes.

\subsection{Integer routing}

At each rank $t$ choose a low digit $w_t$, structural digit $\xi_t$, and
randomizing digit $d_t$, in that order with respective radices $V_t,Q_t,F_t$;
write
$D_0=1$, $D_t=D_{t-1}V_t Q_t F_t$. Digits of an integer are read by Euclidean
division, including for negative integers. At rank $t$ the high address is
$\xi_t\bmod c_t$. The address for a mask of order $f$ at $t$ is $\lfloor
z/D_t\rfloor\bmod f$ for integer $z$. We use the Chinese remainder theorem to
identify each product of
coprime cycles with a single cycle. In particular, the mask of order
$f$ means the entire cyclic group of one channel. Equivalently,
for each integer $z$ the digits are uniquely specified by
\[
 z\equiv \sum_{t=1}^k D_{t-1}\bigl(w_t+V_t\xi_t+V_tQ_td_t\bigr)
              \pmod {D_k}\qquad(k\ge1)
\]
with each digit in the range starting at zero and ending one below
its radix. They are functions of $z$; the graph vertices used for
labels are a separate set of variables.

Choose $M_t\ge1000$ divisible by $A_t$ and congruent to 1 modulo 5. Set
$L_t=D_{t-1}M_t$. Choose positive multiples $N_{t,h}$ of $5A_t$ for types $h=0,1$
as follows. In increasing order of $h$ put
\[
 B^*_{t,h}=10+M_t+\sum_{v<h} 2q_t N_{t,v},
 \qquad N_{t,h}>10^5 B^*_{t,h}.
\]
Make $V_t$ greater than $10^5\,2^t(q_t N_{t,1}+M_t)$, and $Q_t$ greater than
$10^5\,2^t c_t A_t$. Make the coprimality choices specified above.
The radix $F_t$ is chosen by the list construction of
Section~\ref{sec:law}, with the same coprimality.

For role $i$ write $l=l_i$, $a=a_i$. Label
$(x,b,v)\in X_i\times Y_i$ (where $b$ is the low label and $v$
is the tuple of masks) by
\[
   T_i(x,b,v)=D_{i-1}N_{i,a} b+
                  128D_{l-1}V_l\,u(x,v).
\]
Here $0\le u<c_l A_l$ is determined by
\[
 128u\equiv x\pmod{c_l},\qquad
 128(D_{l-1}V_l/D_t)u\equiv v_f\pmod f
\]
for every earlier mask $f$ at rank $t<l$. In this equation $v_f$ is the indicated
component of $v$ for the masks in $Y_i$ and zero elsewhere. All coefficients are
invertible modulo their respective moduli. Here $c_l$ is odd and coprime to
$A_l$, so the simultaneous solution exists and is unique by the Chinese remainder
theorem. Take the diagram label
$P=\sum_{i\le m}T_i$. Use precisely the records
\[
 (L_i+\Delta T_i,\ [i,l_i],\ a_i)
\]
over pairs of arcs of $X_i,Y_i$ in all the diagrams. In particular
$L_i$ is independent of the diagram; the low ranks $i\le m$ were
already constructed before this batch began.

A record changes the addressed low digit by the signed coefficient
$M_i+N_{i,a}(b'-b)$, congruent to 1 modulo 5. Its size is between $N_{i,a}/2$ and
$2q_i N_{i,a}$. The signed structural coefficient $128\Delta u$ is nonzero, of
absolute value at least 128 and less than $128c_l A_l$. A reversed record negates
both. Each coefficient is less in absolute value than $1/1000$ of its
own radix. For the structural coefficient this uses
$128/(10^5\,2^l)<1/1000$. The places are distinct for a difference
in \eqref{eq:R}. Each term below the highest place has magnitude
less than one thousandth of that place, and there are only three
such terms. Thus the highest term dominates; every distance is nonzero.

Provided there are no carries or borrows, a record acts on its structural address
by the prescribed high arc. Its low part does nothing to masks at $t<i$ by
divisibility by $A_i$ and changes no quotient at $t\ge i$. Its structural part
acts by exactly the indicated vertical steps on the earlier masks by the
congruences; masks at or beyond $l$ are unchanged. The reverse statement holds
for a subtracted record. Thus the phase argument applies since the local motions
are Cayley motions from arbitrary initial addresses.

\section[Detecting carries]{Detecting carries, including opposite wraps}\label{sec:carry}

A carry may invalidate the preceding description of the addresses.
A separate finite part of the color will guarantee that, whenever
it agrees at the endpoints, the digit calculation involved no carry.
A single count of wraps would not suffice: a carry at one of the
two records might cancel a borrow at the other.

Fix a cutoff $N$, retaining ranks $1,\ldots,N$. We use four vectors
with entries in $\Z/11\Z$, two for structural digits and two for low
digits. Each vector has ten components, indexed by $j=1,\ldots,10$.
We add the contributions over all the indicated ranks. No tag is
assigned to an individual rank in the final palette. For radix $Q$ and strip
width $w$ in a given component use the function
\[
 f_{Q,w,j}(u)=
 \begin{cases}
 0 & u<w\ \text{or}\ u\ge Q-w,\\
 -1 & w\le u<\lfloor(0.3+0.03j)Q\rfloor,\\
 1 & \lfloor(0.3+0.03j)Q\rfloor\le u<Q-w .
 \end{cases}
\]
Give each structural type $a=0,1$ its own vector with widths $2j$, summing only
over ranks with $\rho_t=a$. For each scale $h$ give a vector summing over
\textbf{all} low digits, using at $t$ the widths $w=3j B^*_{t,h}$. Add also a
vector $\kappa_t$ in the full tag group
$H=(\Z/11\Z)^{40}$ at each rank, depending only on $d_t$.
Section~\ref{sec:law} specifies this vector. Here we use only that a
unit step in $d_t$ changes at most one component of $\kappa_t$ and
that $d_t=0$ and $d_t=F_t-1$ give the same vector.

\begin{lemma}[Carry test]\label{lem:carry}
If the total carry tags agree at two integers differing by a single signed record
or by the difference of two records from \eqref{eq:R}, then neither carry nor
borrow occurs, provided the truncation includes the record or records in
question.
\end{lemma}
\begin{proof}
Process the two or four intended moves in place order, absorbing any incoming
unit into the coefficient at an intended digit. At each unintended digit there is
at most a unit step. A full unit wrap changes no raw tag, and a terminal
nonwrapping unit changes at most one component per vector by the separation of
the ten cuts and widths. There are at most four such terminals because each chain
is started at an intended digit. A chain escaping beyond the truncation makes no
further contribution. It therefore suffices to find five components in one vector
which change by a nonzero amount before accounting for unintended digits.

In a structural wrap both endpoints are near opposite ends. Their distances from
the nearer ends, counted from 0 and $Q-1$, sum to the absolute effective
coefficient minus one. At least one is outside all ten strips since the effective
coefficient is at least 127 in magnitude. Both digits lie in the outer
$1/100$ portions of the range. At least one has distance $\ge63$
from its near end, whereas the largest structural strip has width
$20$. Every component changes by one or two units, nonzero modulo 11. The other
structural movement, if present, is of a different type. So no structural wrap
can occur.

For a single low movement, a wrap changes all components at its own scale as
well: both endpoints lie near opposite ends and their distances from these ends
sum to at least $N_{i,a}/2-2$, greater than twice the largest strip width. Thus
the single-record case is proved.

Let $h<k$ be the two low movement types, irrespective of chronology. At scale $k$
the smaller movement changes at most one component: its effective absolute size
at its own rank $t$ is below $B^*_{t,k}$, so on wrapping both endpoints lie
inside all strips and otherwise at most one threshold is crossed. A wrap of the
larger movement changes every scale-$k$ component by one or two by the same
opposite-ends argument, since its effective magnitude at its rank $t$ exceeds
$100 B^*_{t,k}$. Thus it cannot wrap.

Further, neither endpoint of the larger motion can lie in any scale-$h$ strip at
its rank. Otherwise that endpoint belongs to \textbf{all} scale-$k$ strips and
the other endpoint to none, since the larger motion does not wrap and is small
compared with the radix. Again all ten scale-$k$ entries change. Thus at scale
$h$ the larger nonwrapping movement can affect only an interior cut, at most one
component. A wrap of the smaller motion would affect all ten scale-$h$
components, impossible. All intended digits therefore move without wrapping.
There is no other way for a carry chain to start, which proves the claim.
\end{proof}

\section{The finite coloring and the single-record rule}\label{sec:phases}

All colors below are computed at a cutoff $N$. The palette does not
depend on $N$. In addition to separating the forbidden distances
we keep track of what one record alone can do. This additional
information will identify the invariant measures.

Here is a guide to the notation for the coloring. We use $t$ for a
rank, $i$ for the left endpoint of a record and $l$ for its right
endpoint. The symbols $a$ and $j$ index a bit and a band, respectively.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Data & Role\\
\midrule
$p_t,\rho_t$ & Fixed profile and horizontal bit at rank $t$\\
$w_t,\xi_t,d_t$ & Low, structural and randomizing digits\\
$P_t$ & Local quaternion tested on a high edge\\
$b_s$ & Profile selected by the first trigger from rank $s$ onward\\
$W_{a,i,j,u}$ & State obtained from later ranks in one band\\
$C_{a,1},G_{a,1}$ & Outputs for high edges and for mask steps\\
$J$ & Carry tags and finite labels of the outputs\\
$Z$ & Additive tag that records the selected bit\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The two uses of a rank}

A record of bit $a$ with interval $[i,l]$ makes a horizontal
change at the rank $l$ with $\rho_l=a$. Its vertical changes, all
in the same band and direction, are in channel $(a,i)$ at exactly
the ranks
\[
 t\in[i,l)\quad\text{such that }p_t(k_i)\ne a .
\]
We call the collection of these vertical changes the \emph{mask
segment}. It may be empty. In a forbidden
difference the intervals are strictly ordered and their bits are
different. We use the carry detector first, so it suffices to analyze
these motions and the low-digit changes without carries.

For each $(a,i)$ fix a finite number of bands $B_i$ independent of $t$.
For each triple $(a,i,j)$, $1\le j\le B_i$, write $t_u=i+u-1$ for $u\ge 1$,
including the ranks where this channel is absent. Assign $m_0=2$ and successive continuous
maps on the corresponding spheres, by Lemma~\ref{sphere}, with $\zeta_m=\exp(2\pi i/m)$:
\[
\Phi_u:S^7\longrightarrow S^3,\quad\Phi_u(\zeta_{m_u}v)=\zeta_{m_{u-1}}\Phi_u(v).
\]

Use complex scalar multiplication on the left of each quaternion.
We regard a complex number $U$ as the quaternion $U+0\mathbf j$.
Thus a pair of quaternions of squared norms adding to one is a
point of $S^7\subseteq\C^4$.
All maps and orders for one triple may be picked successively
before the finite local lemma; only the prefix through $t$ is needed
at rank $t$. In the finite lemma the order requested at rank $t_u$ for
this channel's band $j$ is $m_u$. Write $U_{a,i,j,t}$, $\theta_{a,i,j,t}$
for its complex unit phase and angle, $P_t$ for the rank's high
quaternion. A bad trigger at $t$ means that \textbf{all} local statuses
are below 2. The profile of
such a trigger is $p_t$, not its horizontal bit $\rho_t$. Inactive
channels have $\theta=0$, $U=1$ and play no part in deciding whether
a rank is bad.

Choose $p_*\in\Prof$ once. At a cutoff $N$, for $s\le N$ let $b_s\in\Prof$ be
the profile of the first trigger in $[s,N]$, or $p_*$ if there is none.
Every question consults this same sequence, but it reads just one bit:
the low digit at $s$ uses $b_s(k_s)$.

\subsection{Quaternion output and precision choices}

All $W,C,G$ states are unit quaternions. There will be right
randomizers $h_{a,i,j,t}$ for the local channels and bands including
dummy channels at rank $t$, and $c_{a,t},g_{a,t}$ for every $a$ at
rank $t$. For the
proper-coloring argument we only need that these values stay fixed
when the randomizing digits do not change. In particular this is
the case for every step remaining after Lemma~\ref{lem:carry}. Use identity terminal states after the cut:
$C_{a,N+1}=G_{a,N+1}=1$ and $W_{a,i,j,N-i+1}=1$ for $i\le N$.
For each triple set, backwards from the last $t_u\le N$,
\[
W_{u-1}=\Phi_u(\sin(\theta_t)U_t,\cos(\theta_t)W_u)\,h_t,\qquad t=t_u.\label{eq:W}\tag{W}
\]

Here and below $W$ has suppressed indices $(a,i,j)$. Put
\[
\begin{aligned}
 C_{a,t}&=P_t^{\mathbf1_{\{\rho_t=a\}}} c_{a,t}C_{a,t+1},\\
 G_{a,i}&=\left(\prod_{1\le j\le B_i}W_{a,i,j,0}\right)g_{a,i}G_{a,i+1}.
\end{aligned}\label{eq:CG}\tag{CG}
\]

Use increasing order of $j$. The quaternion parts of the finite
color are the indices and signs of the coordinates of largest absolute value in $C_{a,1}$
and $G_{a,1}$ for both $a$, taking the first index in a tie. If two unit
quaternions have the same index and sign, their sum has norm
at least 1. Multiplication on either side is isometric and $-1$
is central.

Here is the error schedule, including why infinite repetitions
do not require refining an old finite gadget. For each rank $t$
put $e_t=2^{-t-6}$, so $\sum_t e_t<1/32$. Divide $e_t$ equally among
all $(a,i,j)$ with $i\le t$. For each such triple choose an input
error tolerance so that at $t=t_u$ changing a single pair
$(\theta_t,U_t)$ so that both entries move by less than this
tolerance changes $W_0$ by less than its share of $e_t$. The same
holds if both angles are zero with arbitrary phases. Indeed
use uniform continuity of the composition from $u$ back to 1,
allowing all earlier angles, phases and right randomizers and
the arbitrary input $W_u$, on compact domains. The tolerance also
works when all or some of the phases are multiplied by their
prescribed roots. Take the local lemma's precision $\delta_t$ below
all the finitely many tolerances and below $e_t$. This schedule is
independent of all later positions. Take its bad probability
bounds summable, allowing also for digit-rounding errors.

\textbf{Horizontal changes.} Under a high edge at rank $t$ each local
phase and angle moves by less than $\delta_t$, in either direction.
The total error in all $G_{a,1}$ is at most $e_t$ by \eqref{eq:W}, \eqref{eq:CG}
and telescoping. The same estimate holds for a simultaneous
set of horizontal changes, with errors summed over the moved
ranks. For $C_{a,1}$ a single horizontal change of type $a$ gives
an error less than $\delta_t$ from negation if either endpoint
at that rank is not bad. All other $C$'s are unchanged.

\textbf{Vertical changes.} Consider just one segment $(a,i)$ of a step,
in band $b$, with the high coordinates fixed. Only $G_{a,1}$ can
change among the $G$'s. For $j<b$ all data in \eqref{eq:W} are unchanged.
For $j>b$ the angles change by less than $\delta_t$, and the phases
either do the same or have zero coefficient at both endpoints.
Thus the sum of all the $j>b$ errors is bounded by the shares
above, even on a segment of arbitrary length.

For $j=b$, the angles are fixed and at every moving rank the phases
advance within $\delta_t$ of their prescribed multipliers or all
their inverses.
If at \textbf{any} shifted rank the angle in band $b$ is $\pi/2$, then
$W_{a,i,b,0}$ at the second endpoint is within the sum of its
error shares of the negative of the first endpoint. In fact
through this full-angle rank the moving ranks together with all
dummy ranks from $i$ constitute a prefix of this triple's recursion.
At the full angle the tail
is irrelevant. Replace the second endpoint phases on this
prefix by the ideal rotations of the first, at the cost just
bounded. Starting at the full angle, equivariance in \eqref{eq:W}
gives the exact rotation of each earlier $W$, ending at $-1$.
Right multiplication by $h_t$ commutes with all these \textbf{left}
rotations. At a dummy rank, the first input vanishes, so the
rotation of the second input alone suffices for equivariance.
The same proof uses inverse rotations in the reverse
direction. Equation \eqref{eq:CG} and centrality of $-1$ prove that
the distance of the new $G_{a,1}$ from the negative of the old one
is then bounded by the sum of $e_t$ over the moving ranks.
If there is no full angle anywhere in the segment, the local
lemma gives the other conclusion: at \textbf{each} rank in that
segment both $P_t$ and the bad indicator stay exactly fixed, and
neither endpoint is bad there. In fact a bad endpoint implies
full angle for every moving band in every channel at that rank.

\subsection{What a record does to a color}

Use $\evec_0,\evec_1$ for the two standard basis vectors in
$\mathbb F_5^2$. In addition to the carry tags and the signed
quaternion labels, retain the finite tag
\begin{equation}\label{eq:tag}
 Z=\sum_{s=1}^N\bigl(z_s+w_s\evec_{b_s(k_s)}\bigr)\ \in\mathbb F_5^2 ,
\end{equation}
where $z_s$ is supplied by the randomizing digit at $s$. Call the
tuple of \emph{all} the tags other than $Z$ the auxiliary color $J$.
The final color is $(J,Z)$. Neither the profiles nor the unrounded
quaternions belong to this finite palette.

\begin{lemma}\label{lem:color}
At any cutoff containing the records being used, the following hold
at every integer starting position.
\begin{enumerate}
\item For one signed record $(d,[i,l],a)$, either $J$ changes
under addition of $d$, or $\Delta Z=\evec_a$.
\item The final color changes under addition of any difference of
two records in \eqref{eq:R}.
\end{enumerate}
\end{lemma}
\begin{proof}
Apply the argument to either one record or the ordered difference.
Assume the auxiliary colors at the two endpoints coincide; otherwise
there is nothing to prove. Lemma~\ref{lem:carry} excludes all carries.
The addresses at the two endpoints can be compared by performing the
horizontal changes first and the vertical segments second. This is
a comparison in the product of finite address spaces, not an assertion
that intermediate integer steps have no carries.

If a full angle occurs in any moving band, then $G_{a,1}$ detects
it: the other segment, if any, has a different bit and does not
affect that $G$. Comparing first after the high changes and then after the mask
steps, the triangle inequality gives total distance from negation at most $2\sum_t e_t<1$. This contradicts
equality of the signed labels. Thus every vertical change leaves both
$P_t$ and the trigger indicator fixed and neither endpoint at a moving
vertical rank is bad. If either endpoint at a high rank were not bad,
the corresponding $C_{a,1}$ would detect the horizontal change there,
since the other high rank, if any, has the other bit. Therefore each
high rank is a trigger at both endpoints.

It follows that the entire trigger pattern is unchanged. For a record
with interval $[i,l]$ we have a trigger at $l$ with $p_l(k_i)=a$.
Every earlier trigger in that interval also answers $k_i$ with $a$:
a rank answering otherwise would have been in the moving mask segment
and so cannot be bad. Consequently $b_i(k_i)=a$. This conclusion
makes no assertion about the other coordinates of $b_i$.

The randomizers are unchanged. Since $M_i\equiv1$ and
$N_{i,a}\equiv0\pmod5$, the contribution to $\Delta Z$ of the low
digit is $\evec_a$ for the signed record as defined, and $-\evec_a$
for its subtraction. In a difference the total is
$\evec_a-\evec_{a'}\ne0$. The same reasoning works for empty mask
segments. This proves both claims.
\end{proof}

\section[Uniqueness at a fixed profile]{A compact witness with no extra ergodic measures}\label{sec:law}

It would now be easy to produce a minimal system avoiding $R$: just
take a limit of the colorings and then a minimal subsystem. There is
nothing in that argument, however, to prevent many different ergodic
laws with the same answers. The unused randomizing digits are for
this purpose. Their effect will be studied by averaging over
permutations that are, piece by piece, powers of the shift. Such
permutations preserve every invariant probability, including those
we have not yet identified.
\subsection{Randomizing lists, including the carry tags}

Use the rank order $w_t$ (low digit), $\xi_t$ (structural digit), $d_t$
(randomizing digit) of the earlier mixed-radix construction,
of radices $V_t,Q_t,F_t$. To distinguish the cumulative integer
place from the high quaternion $P_t$, write
\[
D_0=1,\quad D_t=D_{t-1}V_tQ_tF_t.
\]

The high address at $t$ is the residue of $\xi_t$ in its cyclic group.
For every individual cyclic mask of order $f$ at rank $t$ the address
at integer time $k$ is
\[
\lfloor k/D_t\rfloor\bmod f.
\]

Recall that the mask orders are pairwise coprime.
We imposed the additional convention of coprimality with
\emph{every} radix to make the description of the base by residues
particularly simple. The finite local lemma allows avoiding all
earlier prime divisors. Let $A_t$ be the product of all mask orders at
ranks strictly before $t$. All radices can be chosen large enough
to retain summability of bad probabilities: the structural
residue law at rank $t$ differs from uniform by at most the order
of the high group divided by $Q_t$.

Recall the group $H=(\Z/11\Z)^{40}$ of carry tags; their raw values
at rank $t$ are functions of $w_t$ and $\xi_t$. Include in the total
carry tags an extra summand $\kappa_t$ in $H$ from digit $d_t$. At $d_t$ take
a product list with the following slots:

\begin{itemize}
\item the elements $z_t$ of the finite additive group in \eqref{eq:tag}, once
  each;
\item a cyclic list of values of $\kappa_t$ in $H$ that runs equally often through
  every element and changes in at most one coordinate at a time;
\item a separate list of unit quaternions for \textbf{every} $h,c,g$ at
  this rank, including dummy channels, approximating normalized
  Haar measure as specified below.
\end{itemize}

For $\kappa_t$ enumerate the Cartesian product in reflected order and
then return in the reverse order including both ends. In detail,
for one coordinate use any enumeration, and on adding a coordinate
run through the previous enumeration for each new value, in
alternating directions. This gives the required path, which
followed by its reverse is cyclic. Put this slot fastest in
the product list. With $J_t$ the total length of the full Cartesian list (including repeats), choose
\[
F_t=A_tJ_t+1.
\]

Require $J_t$ divisible by all the mask orders known through the entire batch
containing $t$ (an unused rank counts as its own batch), and
at least $2^t$, by repeats of full lists. This ensures the
relevant coprimality, including with the current mask orders.
Use list index $\lfloor d_t/A_t\rfloor$ on the first $A_t J_t$ digits,
assigning the initial list value at the one extra digit. Thus
an ordinary unit change of a randomizing digit affects at most
one carry-tag component and a wrap between the two ends affects
none. This allows including these randomizers in the carry
test with the same budget of terminal units. They need not
satisfy any quaternion or $Z$ stability during carries, since
those tags are used only once carries have been excluded.

For each $t$ choose a mesh tending to zero so fine that perturbing
the $h_{a,i,j,t}$ input by less than twice this mesh changes \textbf{any}
earlier $W$ frontier in that triple, down through $W_0$, by less
than $2^{-t}$, uniformly in other parameters. Only finitely many
old compositions are involved, with compact domains, and $C,G$
need no extra accuracy under multiplication by unit quaternions.
Choose the product of the uniform empirical measures of the
quaternion slots at $t$ to admit a coupling with independent Haar
quaternions in which with probability $>1-2^{-t}$ every coupled
pair has distance less than the mesh. Such finite lists follow
by finite partitions of small diameter and rational approximation
of their masses to arbitrarily small total variation, assigning
one representative per part. Use the union bound over all
slots. Repeating lists does not affect these couplings.

\subsection{Compact extension and forced time-zero data}

At cutoff $N$ record the full bi-infinite names of all finite
colors and their underlying coordinates at every integer time:
all the digits and masks, $b_s$, every $W,C,G$ state, and the totals
$Z$ and the carry vector including its randomizers. Pad unused
coordinates by fixed values. The alphabet before projection is
a countable product of compact metrizable spaces. Take the
intersection, over $L$, of closures of the unions of all shift
orbits of cutoff names with $N\ge L$. Denote this extension by $(\Omega,T)$. It is compact, nonempty and
invariant. Every point is a limit of shifted names with cutoff
tending to infinity. Finite colors remain proper for every
prescribed distance since the corresponding inequalities are
closed and hold at all sufficiently large cutoffs. The single-record implication
of Lemma~\ref{lem:color} passes to the limit as well; these assertions involve
finite labels, not continuity of rounding.

Consider a shift-invariant probability on this extension. The
joint law of the digits and masks (the \textbf{base}) at time zero
is uniquely determined: independent uniform digits and independent
uniform masks, all mutually independent. Indeed to read digits
and masks through $k$, combine the residue modulo $D_k$ with those
modulo the mask orders through $k$. A mask residue at a rank $t\le k$
and the digits through $t$ determine the residue of the integer
modulo that mask order by
\[
\text{integer}\equiv(\text{residue mod }D_t)+D_t(\text{mask address})\pmod f.
\]

Conversely these residues determine the mask, by invertibility.
All this passes to the extension on finite data. The combined
residue system is one cyclic orbit by coprimality and the Chinese
remainder theorem; the shift acts by adding one, so its law is
uniform. Triangular invertibility gives the claimed independence.
The randomizer values themselves are fixed functions of digits.

Almost surely the trigger sequence has only finitely many bad
terms, by the summable estimates and Borel--Cantelli. More explicitly, under
\emph{any} invariant probability the chance
of a trigger anywhere from rank $i$ on is at most
\begin{equation}\label{eq:tail}
 \gamma_i=\sum_{t\ge i}(2^{-t-3}+c_t/Q_t)\longrightarrow0 .
\end{equation}
No independence of these events is needed. The finite
relations
\[
b_s=p_s\ \text{at a bad trigger},\qquad b_s=b_{s+1}\ \text{otherwise}
\]

hold in the extension by closedness, since each trigger depends only on finite
addresses. Evaluation $b_s\mapsto b_s(k_s)$ is continuous. Thus the $b_s$ have
one
eventual value $e\in\Prof$, since each $b_s$ is recorded in the compact space
$\Prof$. Under addition by one or any fixed integer $h$
the carries almost surely stop. To be explicit, at a cut $k$
where the residue mod $D_k$ plus $h$ lies in $[0,D_k)$, every digit
and mask of index $>k$ is unchanged, as are the $b_s$ above $k$ and
the tail $W,C,G$ states using only these ranks. These identities
hold first in the finite names, then for each fixed coordinate
on the clopen no-further-carry event in the limit. The probability
of the complementary event tends to zero (at most $|h|/D_k$ once
$D_k>|h|$). In particular $e$ is invariant modulo null sets and is
constant for an ergodic law. Fix this constant henceforth; it
and the base determine every $b_s$.

For later use, the same identities reconstruct all times almost surely
from the time-zero data. For any fixed shift choose such a cut.
Earlier masks and digits are prescribed by their residues, and
the unchanged frontier $W,C,G$ and $b$ states determine the earlier
states by recursion. Each additive total changes just by the
difference in its summands through the cut. These are identities
on finite data at every fixed cut. There are only countably many
shifts and cuts. It remains to check uniqueness in distribution
of the time-zero states and nullity of the boundaries of the
quaternion-to-finite-color maps, which are addressed next.

\subsection{Refresh proof for all suffix states}

At a rank $t$, within each residue class of $d_t$ modulo $A_t$ permute
the complete Cartesian list by permuting any chosen slots,
leaving the extra digit fixed. The map on the extension preserves
\textbf{every} invariant law. Indeed on each clopen piece prescribing
$d_t$ it is a fixed integer shift of size
\[
(\text{new }d_t-\text{old }d_t)D_{t-1}V_t Q_t.
\]

It maps that piece onto the corresponding new piece with the
inverse shift, and does not cause any carry into another digit.
Averaging these permutations is therefore legitimate. If the full list was
repeated, the repeat counter is simply another slot, which can be left fixed. All
masks
are preserved: the integer change is divisible by $D_s$ times the
mask order for $s<t$, and for $s\ge t$ no quotient past $D_s$ changes.
Thus every high quaternion, local angle and local phase as well
as every trigger stays fixed. A suffix entirely later than this
rank stays fixed, by the no-further-carry identities. Each chosen
randomizer slot becomes a uniform fresh entry of its list under
independent uniform permutations, except on the extra value
of probability $1/F_t$. The fixed slots retain their values
exactly, though the digit $d_t$ itself can change.

More explicitly, away from the extra digit write
$d_t=A_t h+b$ with $0\le b<A_t$, $0\le h<J_t$.
For fixed $b$ a slot permutation takes $h$ to $h'$, so the
shift amount is $D_{t-1}V_tQ_t A_t(h'-h)$. This explains both
why the masks of smaller index are preserved and why using the
same randomizing digit for different slots causes no unwanted
dependence in the averaging: the permutation acts on the positions
of the Cartesian list, not on its possibly repeated values.

\paragraph{First, the $W$ and $C$ states.}
For a fixed cut $k$ retain
the $C_{a,k+1}$ and the $W_{a,i,j,k-i+1}$ for $i\le k$; these $W$ states
are exactly those after processing the ranks above $k$, just before
applying the recursion at $k$. For example, the next application of \eqref{eq:W} is at
$u=k-i+1$, since $i+u-1=k$. These states together with the base
through $k$ determine every corresponding earlier state. In testing these
frontiers one may simultaneously include the base through any
fixed later rank $M$. At $t>\max(M,k)$, refresh just the $c_{a,t}$
slots and the $h_{a,i,j,t}$ for all $i\le k$. In a given old state
off the extra digit, the inputs at rank $t$ before these right
multiplications are fixed. For $C$ the multiplier occurs between two fixed factors;
left and right invariance of Haar measure give the same conclusion.
The fresh multipliers are coupled
to independent Haar, so the outgoing states at rank $t$ are
within the prescribed mesh of independent Haar states with
probability $>1-2^{-t}$. This comparison is valid conditionally
on the \textbf{whole} old state: translation of Haar by the fixed
incoming quaternion leaves Haar unchanged. Unrefreshed earlier
maps, including their right multipliers, then propagate these
states to the frontiers at $k$ with errors $\le 2^{-t}$ per coordinate
after reducing the mesh if necessary.

Consequently the expectation of any continuous test of the
retained data differs by $o(1)$, as $t$ tends to infinity, from
the following integral: sample the prescribed base, enter
independent Haar states at the outputs of rank $t$ for the
specified slots, and apply the recursions at ranks $t-1$ down
through $k+1$ to obtain the frontiers. This integral is common
to \textbf{all} the invariant laws under consideration; it need
not be independent of $t$. The errors follow by uniform continuity
for the fixed finite test and the probabilities $2^{-t}+1/F_t$.
There is no assumption that intervening $W$ maps preserve Haar.
Comparing any two laws and letting $t$ increase proves uniqueness
on every such frontier together with the base, hence for all
$W,C$ and the base jointly by the finite recursions. In particular
each $C_{a,1}$ is Haar marginally because multiplication in its
recursion is isometric and preserves Haar.

\paragraph{Next, the $G$ states.}
For fixed $k$ and $t>k$ refresh only the $g_{a,t}$
for every $a$. This leaves all $W,C$ exactly fixed, as well as all
base coordinates in any fixed test with indices below $t$.
The outgoing $G_{a,t}$ are now, up to the same coupling error,
independent Haar conditional on the old data, and propagation
to the $G_{a,k+1}$ uses only left multiplications by unchanged
quaternions. Hence these latter $G$ frontiers are jointly
independent Haar and independent of the base and $W,C$, by
testing any finite part of those data and sending $t$ to infinity.
The recursion reconstructs every earlier $G$, giving joint
uniqueness. Each $G_{a,1}$ is Haar marginally as well.

\paragraph{Finally, the two additive totals.}
Refresh only the slots $z_t$ and $\kappa_t$ jointly at a late
rank $t$. These add independent uniform group elements in place
of their old summands in the two additive totals, except on
the extra digit. No previously treated data change except
$d_t$ itself, which is beyond the given finite test. Passing to
the limit makes the additive totals jointly uniform independent
of all previously treated time-zero data. This also covers the
carry tags in fields or groups different from those of $Z$.

\paragraph{From the states to the names.}
The walls of the signed largest-coordinate partition are Haar
null in the three-sphere, and the finite labels agree with the
underlying coordinates off the walls by closed-limit evaluation.
Invariance gives this at all integer times at once. All color
names are therefore determined almost surely as claimed.  Hence
\begin{equation}\label{eq:unique}
 \#\{\mu\text{ invariant on }\Omega:\mu(e=p)=1\}\le1
                 \qquad (p\in\Prof).
\end{equation}
This applies even to nonergodic laws with a fixed eventual profile.
The proof only specified the common value of $e$ to read the $b_s$;
all other uniqueness tests used invariance alone.

\section[Identifying and coding the measures]{Identifying the ergodic measures and coding by one cylinder}\label{sec:identify}

Take a nonempty minimal subsystem $M\subseteq\Omega$. It exists by
compactness. Any nonempty time-zero color cylinder in $M$ has no return
in $R$, by Lemma~\ref{lem:color}. We already know from
Proposition~\ref{prop:force} that there are at least $|\Prof|$
ergodic measures. To identify them with the advertised topology we
need more: we must match the profile used to construct an ergodic
component with its eventual profile inside $M$.

\subsection{Reading a bit by the common lags}

Write $J,Z$ for the time-zero tags. Define two clopen relations on $M^2$:
\begin{align*}
 \mathcal D_a&=\{(x,y):J(x)=J(y),\ Z(y)-Z(x)=\evec_a\},\\
 \mathcal H_a&=\{(x,y):J(x)\ne J(y)\}\ \cup\ \mathcal D_a .
\end{align*}
Then $\mathcal D_a\cap\mathcal H_{1-a}=\varnothing$.
For every $k$ the single-record rule gives
$F_{k,a}\subseteq\mathcal H_a$, since every graph in the defining
union is contained in this closed relation.

\begin{lemma}\label{lem:read}
If an invariant law $\mu$ on $M$ has eventual profile $e=p$ almost
surely, then
\[
 (\mathrm{id},T^{L_i})_*\mu(\mathcal D_{p(k_i)})\longrightarrow1 .
\]
\end{lemma}
\begin{proof}
Add $L_i=D_{i-1}M_i$. Except on a set of measure $M_i/V_i$ the
digit $w_i$ increases by $M_i$ without a carry. No other digit
moves. Earlier masks are fixed because $A_i\mid M_i$, and the
quotients for all masks at or above rank $i$ are unchanged. Thus
every local angle, high quaternion, trigger, suffix state and
randomizer is unchanged on this event. This follows first for the
cutoff computations, then for the limit at each fixed $i$ on the
clopen no-carry event; it also holds for the finite quaternion labels
since those very labels are equal before taking limits.

There are only two low scales with ten components each, each raw
component having at most three interior jumps. A change of any carry
tag without a carry therefore costs probability at most
$60(M_i+1)/V_i$ by uniformity of $w_i$. These errors tend to zero
by our choice of $V_i$. Outside them, $J$ stays fixed and
$\Delta Z=M_i\evec_{b_i(k_i)}=\evec_{b_i(k_i)}$ in $\mathbb F_5^2$.
By \eqref{eq:tail}, $b_i=p$ except on a set of measure at most
$\gamma_i$. The conclusion follows.
\end{proof}

\subsection{Existence, uniqueness and continuity}

For $p\in\Prof$ choose an ergodic $\mu_p$ on $M$ by
Proposition~\ref{prop:force}. Its eventual profile is some fixed $q$.
For each $k$ a subsequential graph limit along $k_i=k$ is supported
both on $F_{k,p(k)}\subseteq\mathcal H_{p(k)}$ and, by
Lemma~\ref{lem:read}, on $\mathcal D_{q(k)}$. Hence $q(k)=p(k)$.
This holds for every $k$, so $q=p$. In view of \eqref{eq:unique}
these are all the ergodic measures on $M$, each represented once.

Suppose $p_j\to p$ in $\Prof$, and pass to any weakly convergent
subsequence $\mu_{p_j}\to\nu$. Fix $r$. For every $i$ the event
that $b_i$ agrees with $p$ on the first $r$ bits is clopen. It has
$\mu_{p_j}$-probability at least $1-\gamma_i$ for all sufficiently
large $j$ by \eqref{eq:tail}. This estimate passes to $\nu$.
As $i\to\infty$, $b_i$ is eventually equal to $e$ almost surely under
$\nu$, since $\nu$ is invariant. Therefore $e$ agrees with $p$ through
$r$ almost surely. Intersect over $r$ and apply \eqref{eq:unique} to
obtain $\nu=\mu_p$. Thus $p\mapsto\mu_p$ is continuous, and compactness
makes it a homeomorphism onto $\Erg(M,T)$.

\subsection{No collapse on the binary factor}

Choose a nonempty color cylinder $U$ in $M$ and put
$\pi(x)_n=\ind_U(T^nx)$. Its image $Y$ is a minimal binary subshift,
and $[1]$ is nonempty and has no return in $R$. Denote by
$F_{k,a}^M,F_{k,a}^Y$ the closed relations in the two systems.
Continuity and equivariance give
\[
 (\pi\times\pi)(F_{k,a}^M)\subseteq F_{k,a}^Y .
\]
Every subsequential graph limit for $\pi_*\mu_p$ along $k_i=k$
is the image of a corresponding limit upstairs: take a further
subsequence in the compact space of probabilities on $M^2$.
Consequently it is supported on $F_{k,p(k)}^Y$. If
$\pi_*\mu_p=\pi_*\mu_q$ and $p(k)\ne q(k)$ this contradicts
Lemma~\ref{lem:cross} on $Y$.

Conversely every ergodic probability on $Y$ is the image of an
ergodic probability on $M$ by the factor observation in
Section~\ref{sub:code}.
It follows that $p\mapsto\pi_*\mu_p$ is a continuous bijection from
compact $\Prof$ to $\Erg(Y,\sigma)$, hence a homeomorphism. This
completes the proof of Theorem~\ref{main}. \qed

\section[The separating sets]{The separating sets, explicitly}\label{sec:examples}

To summarize how to produce a set of integers, fix the parameter
space in the following table. Here $0^m$ denotes the all-zero word of
length $m$, and $e_{j,m}$ the length-$m$ word with its sole one at
position $j$. Take one batch per word in the middle column, in
lexicographic order, for $m=1,2,\ldots$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Set & Words at stage $m$ & Number of batches\\
\midrule
$R_n$ & $0^m,\ e_{j,m}$ for $1\le j\le\min(m,n)$ & $1+\min(m,n)$\\
$R_{\rm fin}$ & $0^m,\ e_{j,m}$ for $1\le j\le m$ & $m+1$\\
$R_{\rm ctbl}$ & all binary words of length $m$ & $2^m$\\
\bottomrule
\end{tabular}
\end{center}
Use the extension by zeros as the representative of a word, including
for the third row. For unused ranks we may use $p^{(0)}$ and bit zero;
also set $p_*=p^{(0)}$. For each batch take the labels
$T_i$ of Section~\ref{sec:build} and form the records
$(L_i+\Delta T_i,[i,l_i],p(k_i))$. Retain the absolute differences
specified by \eqref{eq:R} over the whole sequence of batches, not just
differences within a stage. These prescriptions need no listing of
uncountably many objects: the third row has finitely many tasks at
each stage. The choices of finite graphs and sufficiently large
integers are not unique, and no claim of an efficient algorithm is
intended.

For example, at $m=4$ the indices tested are $1,2,1,3$.
The prefix $0100$ asks for $0,1,0,0$ respectively. Its four high
ranks all carry the profile $0100\ldots$, including the three ranks
whose horizontal bit is zero. This is why the second test never uses
a mask created at a previous rank in this same batch. The fourth
coordinate of the prefix will be read later: its first test index is
$i=8$, and without bound there are further indices $i$ with $k_i=4$.

\roomforstatement
\begin{cor}\label{cor:final}
The following hold with the test classes in \eqref{eq:chain}.
\begin{enumerate}
\item For each $n\ge1$, $R_n\in\TR_n\setminus\TR_{n+1}$.
There is a witness with precisely $n+1$ ergodic probabilities.
\item $R_{\rm fin}\in\TR_{\rm fin}\setminus\TR_{\rm ctbl}$.
One witness has a convergent sequence of different ergodic
probabilities together with its limit as its entire ergodic boundary.
\item $R_{\rm ctbl}\in\TR_{\rm ctbl}\setminus\TR$.
Every minimal witness has continuum many ergodic probabilities.
One witness has Cantor space as its ergodic boundary.
\end{enumerate}
In each case the indicated witness is a minimal binary subshift and
the nonreturn occurs at a clopen one-symbol cylinder.
\end{cor}
\begin{proof}
The parameter spaces determined by the three rows are exactly the
spaces given after Theorem~\ref{main}. For the second row, a point
in the closure cannot have two ones, and the limit of the singleton
ones as their positions go to infinity is the all-zero point. For
the last row every branch occurs. Theorem~\ref{main} gives both the
universal lower bounds and the indicated witnesses. In the last case
the space of all probabilities on a compact metric space is itself
compact metrizable, so it has cardinality at most the continuum.
\end{proof}

$R_{\rm ctbl}$ works even when systems with finitely many ergodic
probabilities are included in the countable test. The middle example
fails on a system with \emph{exactly} countably infinitely many.
Thus neither separation depends on an ambiguity in the word
\emph{countable}.

\addtocontents{toc}{\protect\tocgroup{The zero-entropy conjecture and auxiliary results}}
\section[Testing on zero entropy]{Can one test only on systems of zero entropy?}\label{sec:entropyquestion}

A different restriction on the test systems is suggested by
Theorem~\ref{th:distal}. Its counterexample already has zero
topological entropy, so that theorem does not distinguish testing
on all minimal systems from testing just on the zero-entropy ones.

Let $\mathcal A$ be a translation-invariant family of nonempty
finite subsets of $\Z$; thus $F\in\mathcal A$ implies
$F+b\in\mathcal A$ for every $b\in\Z$. Call it good for
\emph{$\mathcal A$-topological recurrence} in a class if, for
every $(X,T)$ in the class and every nonempty open $U\subset X$,
some $F\in\mathcal A$ satisfies
\[
                          \bigcap_{a\in F}T^{-a}U\ne\varnothing .
\]
The translation convention does not change this test, since
translating $F$ just translates the intersection.

\begin{conj}[Sohail Farhangi]\label{conj:entropy}
Suppose there exists a fixed $n\ge1$ such that $|F|\le n$ for
every $F\in\mathcal A$. If $\mathcal A$ is good for the preceding
test in all minimal systems of zero topological entropy, it is
good in all minimal systems.
\end{conj}

There is no bound on the diameters of the sets. For
$\mathcal A=\{\{b,b+r\}:b\in\Z,\ r\in R\}$ this asks whether
testing a set of times $R$ for ordinary topological recurrence
on zero entropy suffices. The variational principle requires
\emph{every} invariant probability of the proposed witness to
have zero entropy. Finding just one such probability on a minimal
system would not suffice.

\subsection{The density analogy}

The conjecture is the topological counterpart of a positive
fact about density regularity. In the density test replace
nonempty open sets and nonempty intersections by positive measure
sets and positive measure intersections in invertible probability
systems, without a minimality requirement. For the unrestricted
test the correspondence with sets of positive upper Banach density
is discussed in \cite[\S3]{FJM}. We give the argument for the
entropy reduction, to indicate both the role of the cardinality
bound and the issue in trying to use the same argument topologically.

\begin{proposition}\label{prop:tail}
For fixed $n$, any invertible probability system $(X,\mu,T)$
and $A$ of positive measure admit a zero-entropy probability
system $(Y,\nu,S)$ and $D$ of positive measure such that
\[
 \nu\left(\bigcap_{t\in F}S^{-t}D\right)
       \le\mu\left(\bigcap_{t\in F}T^{-t}A\right)
                      \qquad (F\subset\Z,\ 1\le |F|\le n).
\]
In particular it suffices to check the density test at entropy zero.
\end{proposition}

\begin{proof}
Put $\alpha=\{A,X\setminus A\}$,
$\mathcal F_j=\sigma(T^{-i}\alpha:i\ge j)$ and
$\mathcal C=\bigcap_{j\ge1}\mathcal F_j$, working modulo null sets.
This remote future is invariant since $T^{-1}\mathcal F_j=
\mathcal F_{j+1}$. We first verify that it has zero entropy.
Write $\gamma^{(N)}=\bigvee_{i=0}^{N-1}T^{-i}\gamma$.
The entropy chain rule, conditioning each term on those to its
right and taking Ces\`aro means, gives
$h(T,\gamma)=H(\gamma\mid\bigvee_{i\ge1}T^{-i}\gamma)$.
For a finite $\mathcal C$-measurable partition $\beta$ we obtain
$h(T,\alpha\vee\beta)=h(T,\alpha)$, since $\beta$ and all its
translates are already in $\mathcal F_1$. But
\begin{align*}
 H((\alpha\vee\beta)^{(N)})
 &\ge H(\beta^{(N)})+H(\alpha^{(N)}\mid\mathcal F_N)\\
 &= H(\beta^{(N)})+N h(T,\alpha).
\end{align*}
Indeed $\beta^{(N)}$ is $\mathcal F_N$-measurable, and, in
the conditional chain rule, the term at $i$ is now conditioned
on precisely $\mathcal F_{i+1}$. Division by $N$ and passage
to the limit give $h(T,\beta)=0$.

Write $u=\ind_A$, $f_m=\EE(u\mid\mathcal F_m)$ and
$f=\EE(u\mid\mathcal C)$. Then $f_m\to f$ in $L^2$, by
projection onto decreasing closed subspaces. A uniform absolute
error would be useless for intersections of very small measure.
To obtain a relative one put
\[
                 e_m=\EE(|f_m-f|\mid\mathcal C).
\]
Choose $0<\delta<1$ with $\mu(f>\delta)>0$ and set
$\epsilon=\delta^n/(2n)$. Since $\int e_m\to0$, we may take
$m$ large enough that $1/m\le\delta^n/2$ and
$B=\{f>\delta,\ e_m<\epsilon\}\in\mathcal C$ has positive measure.

Suppose $F=\{t_1<\cdots<t_s\}$ with $s\le n$ and successive
gaps at least $m$. Let $C=\bigcap_i T^{-t_i}B$. In
$\int_C\prod_i u\circ T^{t_i}\,d\mu$ replace the $u$'s by
$f$'s from left to right. At step $j$ all other factors,
including $\ind_C$, are $\mathcal F_{t_j+m}$-measurable. Indeed
the earlier factors belong to the invariant tail and the later
ones occur at least $m$ steps ahead. Thus we may first replace
$u\circ T^{t_j}$ by $f_m\circ T^{t_j}$ without changing the
integral. The subsequent error is at most
\[
 \int_C |f_m-f|\circ T^{t_j}\,d\mu
   =\int_C e_m\circ T^{t_j}\,d\mu\le\epsilon\mu(C).
\]
Consequently the original intersection for $A$ has measure at
least $(\delta^s-s\epsilon)\mu(C)\ge\mu(C)/m$.

Take the product of the tail factor with the uniform cycle of
length $m$, with $D=B\times\{0\}$. It has zero entropy. Its
intersection is null unless the times are all congruent modulo
$m$; in that case they have the required gaps and the measure
is $\mu(C)/m$. This proves the comparison.
\end{proof}

The set just constructed belongs to a measurable factor. There
is no guarantee that it contains a relatively open set in a
minimal model of zero topological entropy. It is precisely a
topological replacement, preserving all the required empty
intersections, that is missing from this argument.

\appendix

\section{Cyclic sphere maps}\label{tools}

We need a way of combining many
approximate rotations without letting the number of colors grow.
Write $\zeta_m=\exp(2\pi i/m)$, acting on complex unit spheres by
scalar multiplication.

\begin{lemma}[Cyclic sphere maps, cf.\ {\cite[Lemma 5]{four}}]\label{sphere}
Given $d\ge1$ and $m\ge2$, some multiple $s$ of $m$ admits a continuous
map $\Phi:S^{2d-1}\to S^3$ with
$\Phi(\zeta_s z)=\zeta_m\Phi(z)$. One can take $s$ to be a
power of $m$; in particular if $m$ is a power of two, so is $s$.
\end{lemma}
\begin{proof}
We give a degree-and-join proof. It applies also to $m=2$, the
initial order in Section~\ref{sec:phases} and in Appendix~\ref{app:local}.
For the degree theorem for maps of spheres and the elementary
topology below see \cite{Hatcher}. Identify
$S^3$ with the unit quaternions $z_1+z_2\mathbf j$, so scalar
multiplication acts on the left. For each $p\ge2$ there is a
nullhomotopic map $f:S^3\to S^3$ with
$f(\zeta_{p^2}x)=\zeta_p f(x)$. Indeed normalize $(z_1^p,z_2^p)$ to
unit length. This map has degree $p^2$: away from the two coordinate
circles the two arguments are multiplied by $p$ and the first
modulus is strictly increasing.

Multiply it on the right by the quotient map to $S^3/C_{p^2}$
followed by a degree $-1$ map to $S^3$ (collapse the complement of
an oriented ball and reverse orientation). The quotient covering
has degree $p^2$. Degrees add under pointwise multiplication into
$S^3$, as is seen by restricting the multiplication map to the two
factors in third cohomology. The result has degree zero, hence is
nullhomotopic by the degree theorem for spheres.

Compose four of these maps $f_i$ with successive orders
$q=m^{16},m^8,m^4,m^2,m$; call the composite $F$. Set
$x_0=x$, $x_i=f_i(x_{i-1})$. On $B=S^3/C_q$ put
\[
 D_i([x],u)=f_i(x_{i-1})^{-1}f_i(x_{i-1}u).
\]
The scalar factors cancel, so the maps are well-defined and fix
$u=1$. Indeed, replacing $x$ by $\zeta_q x$ multiplies $x_{i-1}$
on the left by the prescribed input scalar for $f_i$; this multiplies
both values of $f_i$ on the left by the same scalar. Their composition
in the second variable is
$D([x],u)=F(x)^{-1}F(xu)$. This identity follows inductively
from $x_iD_i([x],v)=f_i(x_{i-1}v)$.

Cover $B$ by four closed sets: choose one of the two coordinates
of modulus at least $1/\sqrt2$ and one of the two closed semicircles
containing its normalized phase raised to power $q$. Each set has a
neighborhood admitting a continuous lift to $S^3$, by choosing a
$q$th root on a slightly enlarged arc. On the $i$th neighborhood
use this lift and a nullhomotopy of $f_i$ in both occurrences in
$D_i$, keeping $x_{i-1}$ fixed. Multiply the homotopy parameter by
a continuous cutoff equal to one on the closed set and supported
in that neighborhood. This deforms $D_i$ to the constant $1$ over
that set, always fixing $u=1$. Composing the four deformations gives
a homotopy of $D$ to $1$: at every base point one factor resets the
value and all later factors preserve it.

Hence $F(x)D_t([x],x^{-1}y)$ runs from $F(y)$ to $F(x)$, equivariantly
for simultaneous scalar multiplication of $x,y$ by $\zeta_q$.
It defines the required map $S^3*S^3=S^7\to S^3$ with output order
$m$: the join parameter records the two lengths, and the vanishing
coordinate is irrelevant at either endpoint. Iterating this construction
on a binary tree of joins gives the assertion for arbitrary $d$.
Explicitly, to double the available complex dimension, first take the
$S^7$ map of output order $m$, then use two copies of a smaller
dimension map with output order $q$ on the two normalized halves,
restoring the lengths before applying the $S^7$ map. Start with the
identity in complex dimension two and restrict to a subspace as needed.
\end{proof}

\section{A uniform Hamming bound}\label{app:hamming}
\begin{lemma}[Uniform exception budget]\label{lem:hamming} Let $p$ be prime, $K\ge2$ an integer, and put
\[
 r=K(p-1),\qquad d=\lfloor 3r/p\rfloor\le3K-1.
\]
If $m>d$ and $a\in\mathbb F_p^\times$, form the graph on $\mathbb F_p^m$
whose arcs $x\to y$ satisfy $y_i-x_i=a$ except in at most $d$
coordinates. Its underlying undirected graph has chromatic number
strictly greater than $K$. The same conclusion holds for any larger
exception budget strictly below $m$.
\end{lemma}

For background on Hamming-ball chromatic estimates see \cite{LWYZ}.
Here the point is that an exception budget of $3K-1$ works before the
choice of the prime. No composite-order
claim is needed.

\subsection{The domain of the test map}

Scaling reduces to $a=1$. Projection from a larger dimension to the
first $m$ coordinates sends arcs to arcs since $m>d$. Thus a putative
proper $K$-coloring would give one in every larger dimension, and we
may assume $m>r$.

Write $\Delta$ for the simplex of probability laws on $\mathbb F_p$.
Let $E$ be the $r$-skeleton of $\Delta^m$ with the product cell
structure. A point belongs to $E$ precisely when the dimensions of
the smallest faces containing its coordinates sum to at most $r$.
The diagonal action of a generator $g$ of $C_p$ translates all labels
by one. It acts freely on $E$: a point fixed by a nonidentity element
would have every factor uniform, but $m(p-1)>r$. The complex is
$(r-1)$-connected by cellular approximation in the contractible
product. In fact only vanishing reduced homology through degree
$r-1$ over $\mathbb F_p$ is needed, immediate from the cellular
chain complex of the product.

\subsection{Encoding one coordinate over a cycle}

Construct a continuous map $u\mapsto (Y_t(u))_{t\in\mathbb F_p}$
from $\Delta$ to $\Delta^p$ satisfying
\[
 Y_t(gu)=Y_{t+1}(u)+1,
\]
where addition to a law denotes translation. Call $t$ defective when
$Y_t$ and $Y_{t+1}$ are not identical point masses. On the relative
interior of each $k$-face we require at most $3k$ defective times.

For a vertex use the constant array equal to that vertex. Proceed by
dimension through the proper faces. Each has trivial stabilizer since
$p$ is prime. Choose one representative of each orbit. Cone its
boundary to its barycenter; along each radius from boundary to center
contract the boundary array to the constant array $\delta_0$ by
writing $\delta_0$ into slots $0,1,\ldots,p-1$ in order, interpolating
linearly in one slot at a time. This homotopy ends at a common array,
so it is continuous on the cone. The only possible new defective
pairs are the two incident to the slot being written and the pair
across the cyclic join between the untouched suffix and the written
prefix. Thus the bound grows from at most $3(k-1)$ to at most $3k$.
Transport the extension to every face in the orbit by equivariance;
the previously defined boundary data agree. For the whole simplex
cone the boundary linearly to the constant array of uniform laws.
This is equivariant, and all $p$ times can be defective since
$p\le3(p-1)$.

\subsection{Simultaneous control of exceptional coordinates and color laws}

Apply the construction separately to all $m$ factors at $x\in E$,
writing $Y_{t,i}=Y_t(x_i)$. At most $3r$ coordinate-time pairs
are defective. Consequently at least one time has at most $d$
defects. Define $Q_t$ as the $(d+1)$-st largest of the numbers
\[
 1-\langle Y_{t,i},Y_{t+1,i}\rangle,\quad i=1,\ldots,m .
\]
These quantities are nonnegative and vanish exactly for identical
point masses (the inner product is the agreement probability of
independent samples). Order statistics are continuous, so $Q_t$ is
continuous, and $Q_t=0$ precisely when time $t$ has at most $d$
defects. Also $Q_t(gx)=Q_{t+1}(x)$.

Assume a proper $K$-coloring. At time $t$ draw a word by sampling
its coordinates independently from $Y_{t,i}+t$. Denote its color
probabilities by $P_{t,j}$, $1\le j\le K$. These are continuous
since the alphabet is finite. The translation rule gives
$P_{t,j}(gx)=P_{t+1,j}(x)$. From the $K$ columns
\[
 (Q_t)_t,\qquad (P_{t,j})_t\quad (1\le j<K)
\]
subtract their respective time averages. This gives an equivariant
map $E\to W^{\oplus K}$ where $W$ is the real sum-zero subspace of
$\mathbb R^p$ with cyclic shift. The target has dimension $r$ and
its unit sphere is free under $C_p$: each nonidentity shift acts
transitively on the slots. By the obstruction below the map has a
zero, since otherwise normalization gives an equivariant map to
that sphere.

At this zero all $Q_t$ coincide, hence they vanish since at least
one vanishes. All color laws are identical, including the last
probability by subtraction from one. Every word in the support at
time $t$ and every word in the support at time $t+1$ form an arc,
since in all nondefective coordinates the sampled labels necessarily
advance by one. Choosing both words with the same positive-probability
color contradicts properness. This proves the lemma, subject to the obstruction below.

\subsection{The topological obstruction (cyclic-prime Dold argument)}

Here we supply the special case of the free-action obstruction
of Dold \cite{Dold} that was just used. There is no equivariant map
from $E$ to the free $(r-1)$-sphere above. Triangulate $E$ by barycentric subdivision and the sphere
by radial projection of the triangulated boundary of an invariant
convex polytope about zero (take the convex hull of all translates
of a basis and its negatives). No simplex in either triangulation
has nontrivial setwise stabilizer, since its barycenter would give a
fixed point. A hypothetical equivariant map admits an equivariant
simplicial approximation after sufficiently fine subdivision of the
domain: the usual open-star choice of an image vertex may be made
on orbit representatives and transported to their translates.

Work in simplicial chains over $\mathbb F_p$. Write $D_i=1-g$ for
$i$ odd, $D_i=1+g+\cdots+g^{p-1}$ for $i$ even, including $i=0$.
On each chain group, $\ker D_i=\operatorname{im}D_{i-1}$ for $i\ge1$:
the group splits over freely permuted simplex orbits, with orientations
transported along the orbit. On such a block the kernel of the
difference consists of constant vectors, and the kernel of the sum
consists of vectors of coordinate sum zero.

Take a vertex $c_0$ in the domain. Recursively choose $i$-chains
$c_i$ with $\partial c_i=D_i c_{i-1}$ up to $i=r$. The first
right side has augmentation zero, and all subsequent right sides
are cycles by $D_iD_{i-1}=0$. Existence follows from the indicated
vanishing of reduced homology. Their images $a_i$ under the induced
simplicial chain map satisfy the same equations, with $a_r=0$.
Hence $D_r a_{r-1}=0$ and $a_{r-1}=D_{r-1}b_{r-1}$. Descend by
applying the boundary to $a_i=\partial b_{i+1}+D_i b_i$ (start
with $b_r=0$): the result is $D_i(a_{i-1}-\partial b_i)=0$,
which yields $a_{i-1}=\partial b_i+D_{i-1}b_{i-1}$. At $i=0$ the
right side has augmentation zero, since $D_0$ multiplies
augmentation by $p=0$ in this field. But $a_0$ is a vertex. This
contradiction proves the obstruction and finishes the proof of
Lemma~\ref{lem:hamming}. \qed

\section{The local construction for several channels}\label{app:local}
The input here is finite. Its symbols, in particular $N,R,J$ and the
channel index $i$, are local to this appendix. The $R$ in the estimates
counts rows of a random array and is not a set of integers. 
We identify $\mathbb C^2$ with the quaternions using
$(z,w)\mapsto z+w\mathbf j$, so complex scalar multiplication
is quaternionic left multiplication.

\subsection{The finite lemma}

The local problem has two parts: on most addresses we want the
high quaternion to reverse on a high edge, while at the other
addresses the phase recursion must detect a mask step. The real
numbers called statuses choose which test can be used. A fixed
status threshold with no transition region would not give the
required stability of the phases.

\begin{lemma}[Simultaneous local construction]\label{lem:local}
\normalfont

At one rank let $I$ be an ordered finite nonempty list of channels.
For each $i$ choose a positive integer $B_i$ (bands), a spectral
tolerance $\beta_i>0$, and for each band $b$ an arbitrary integer
$m_{i,b}\ge2$. The band counts are to be common for the same $i$
over all relevant ranks; the orders and other local precision
parameters can vary arbitrarily from rank to rank. Prescribe
$0<\delta<1/10$, a rarity bound $\xi>0$, and a chromatic
threshold $K\ge2$. One can avoid any given finite set of primes.

There are pairwise coprime cyclic groups $X$ and $Y_i$, a directed
Cayley graph of underlying chromatic number $>K$ on $X$, and a
nonempty list of directed Cayley steps on each $Y_i$ for each of
its bands. Use addresses $(x,(Y_i\text{-address})_i)$. We obtain:

\begin{itemize}
\item statuses $r_{i,b}\in[0,6]$ and complex unit phases $U_{i,b}$;
\item angles
  \[
    \theta_{i,b}=\frac\pi2
      \min(1,\max(0,3-\max_{a<b} r_{i,a})),
  \]
  with empty maximum zero;
\item a high quaternion $P\in S^3$, and a bad trigger precisely when
  every $r_{i,b}<2$.
\end{itemize}

Every status, phase and angle for $i$ depends \textbf{only} on $x$ and
the address for $i$. The high quaternion and trigger may depend on
all the addresses. The following hold.

\begin{enumerate}
\item For a horizontal $X$-edge in either direction, each status,
   phase and angle changes by $<\delta$. If even one endpoint
   is not bad, $\|P'+P\|<\delta$. No assertion that the bad
   indicator is horizontally fixed is needed for this conclusion.
\item For a vertical step of band $b$ in $i$, all data belonging to other
   channels are \textbf{exactly fixed}. In channel $i$ only status
   $r_{i,b}$ can change, by $<\delta$, and all angle changes are
   $<\delta$. The angles through $b$ are fixed, the phases before $b$
   are fixed, and
   \[
        |U_{i,b}'-\zeta_{m_{i,b}}U_{i,b}|<\delta .
   \]
   For $j>b$ the phase $U_{i,j}$ changes by $<\delta$ whenever
   $\theta_{i,j}$ is positive at \textbf{either} endpoint. If neither
   angle is positive, this phase has zero weight at both ends.
   On reversing the step replace the multiplier by its inverse.
\item On the same vertical step, if $\max_{a<b}r_{i,a}\ge2$, both
   $P$ and the bad indicator are exactly fixed. In all other cases
   $\theta_{i,b}=\theta_{i,b}'=\pi/2$. In particular a bad trigger
   at either endpoint implies this full angle, for \textbf{every} channel
   and every possible moving band. Full angle here is a sufficient
   guard condition, not asserted to be rare.
\item Under uniform independent addresses the bad probability is
   $<\xi$. In fact for each fixed $x$, under uniform masks, the
   probability of even one $r_{i,b}<4$ can be made $<\xi$.
   One may additionally require the same bound for each fixed
   collection of masks under uniform $x$; see the proof below.
\item In any nonempty finite collection of such ranks using the same
   $i$, choose one $b$ uniformly from $1,\dots,B_i$, \textbf{common} to
   all of them. Conditional on $b$ choose the local step of that band
   independently at each rank, leaving other channels fixed.
   On the product of the $i$-masks the directed step operator has
   all eigenvalues at distance at most $1/B_i+\sup\beta_i$
   from the interval $[0,1]$. In particular the undirected graph
   has independence ratio at most $a/(1+a)$ for
   $a=1/B_i+\sup\beta_i$, independent of the number of ranks.
   There is no extra complete-graph coordinate in this assertion.
\end{enumerate}

All choices can be made successively for fresh ranks; the only
common requirements above are the band counts and bounds on the
individual spectral tolerances. In particular no later rank's
chromatic threshold is needed at this rank. The mask sizes here
\textbf{can depend} on the current high chromatic threshold.

\end{lemma}

\subsection{Choice of local parameters}

We prove Lemma~\ref{lem:local} in the next six subsections.

Write $A=\sum_i B_i$. Use tolerances $\lambda$ for real phase
corrections and $1/J$ for a graph-distance taper, with $J$ a positive
integer. Choose them using just $\delta,A$, so
$2\pi(A+1)\lambda<\delta/2$ and $\pi/J<\delta/2$. Put $d=3(K+1)$.
Take a fixed integer $R$ sufficiently large in terms of
$d,\lambda,J$; an explicit sufficient inequality is given in the
path estimate below. Next choose an input order $s$ and a continuous
map
\[
   \Phi:S^{2AR-1}\longrightarrow S^3,\qquad
   \Phi(\zeta_s v)=-\Phi(v),
\]
by Lemma~\ref{sphere}. Choose a tolerance $\nu$ as small
as needed for $\delta$, $A$ and uniform continuity of this map in
the high quaternion test below. Importantly $\lambda,J$ did not
depend on this high-dimensional map. Choose a fixed odd prime $p$
large enough and nonzero $c\bmod p$ with $|e(c/p)-\zeta_s|<\nu$,
where $e(a)=\exp(2\pi i a)$. Choose distinct large odd primes
$q_{i,b}$ avoiding the forbidden factors, and integers $k_{i,b}$
satisfying
\[
       |e(k_{i,b}/q_{i,b})-\zeta_{m_{i,b}}|<\delta/2.
\]
All the preceding data are fixed before $N\to\infty$.

\subsection{The graphs}

Take $N$ distinct primes $p_\ell$ in $[N^4,N^6]$, avoiding previous
orders, possible for large $N$ by the prime number theorem. Use
$X=\prod_{\ell\le N}\mathbb Z/p_\ell$ and an arc if the angular
increments in turns are within $2/p_\ell$ of $c/p$ except in at
most $d$ coordinates. This is loopless for large $N$. The uniform
Hamming graph on $(\mathbb Z/p)^N$ with unit advance except $d$
positions maps to $X$ by sending a symbol $j$ in position $\ell$ to
the nearest grid point to $cj/p$. Lemma~\ref{lem:hamming}
therefore gives the claimed chromatic number.

In a given channel, suppress $i$ from the notation. Use independent
coordinates
\[
       Y_i=\prod_{b\le B_i}(F_b\times\mathbb Z/q_b)
\]
written $(y_b,z_b)_{b\le B_i}$, with distinct prime cycles $F_b$
of sizes $\exp(\Theta(N^{8/5}))$ avoiding all prior factors.
There is a separate such product for every $i$, with disjoint primes.
In band $b$ choose $N^2$ generators $a\in F_b$ and, jointly for
each of them, a number $h_{bj}(a)\in\{0,1/q_j,\ldots,(q_j-1)/q_j\}$
for every $j>b$. Its step is
\[
   y_b\longmapsto y_b+a,\qquad z_b\longmapsto z_b+k_b,\qquad
   z_j\longmapsto z_j+q_j h_{bj}(a)\quad (j>b),
\]
fixing all other entries. Let the graph metric on $F_b$ use just
the $y_b$ steps and their inverses.

Write $L=\lfloor N^{13/10}\rfloor$. Require:

\begin{itemize}
\item no nontrivial integer relation of $\ell^1$ norm at most $2L$
  among a band's $F_b$ generators;
\item for every character of $Y_i$ nontrivial on $F_b$ or on at least
  one $z_j$ with $j>b$, the band-$b$ step average has modulus
  $<\beta_i$. We can and do strengthen this to
  $\min(\beta_i,\xi/(10A))$.
\end{itemize}

Indeed take all choices independent uniform. The relation union
bound is $(2N^2+1)^{2L}/|F_b|=o(1)$ by conditioning on one
nonzero coefficient; the orders are prime and exceed $2L$. In
particular the resulting generators are distinct, nonzero, and
no two are opposite. For the second assertion each sample has
a uniform independent nonconstant phase factor and hence mean
zero. Hoeffding's inequality \cite{Hoeff} on real and imaginary parts
gives a failure probability at most $4\exp(-c_0N^2)$ for one character
for some $c_0>0$ depending on the fixed tolerances. This dominates
the $\exp(O(N^{8/5}))$ characters. Fix a successful choice.

The simultaneous spectral assertion follows immediately. For a
product character, let $j$ be the \textbf{largest} band with any nontrivial
$z$-character in any of the ranks, if one exists. Each earlier band
has at least one small factor, band $j$ has an average of modulus
at most one, and each later band either acts trivially or has at
least one small factor from a nontrivial $F_b$-character. With
no such $j$ the latter alternative holds throughout. Replacing all
small or exceptional band averages by zero gives a number in
$[0,1]$ within the asserted distance. Symmetrization takes real
parts. Pair an independent set's indicator, of density $\rho$,
with its symmetric step average to obtain
$0\ge\rho^2-a\rho(1-\rho)$, proving the bound.

\subsection{Raw probes and statuses}

Partition the $N$ positions into $R$ fixed disjoint blocks $I_l$
of sizes differing by at most one. For every $(i,b)$ and
$y\in F_b$ independently choose $R$ probe rows of independent
fair signs and put
\[
        H_b(x,y)_l=N^{-1/4}\sum_{\ell\in I_l}
                \sigma_{i,b,y,l,\ell}\ e(x_\ell/p_\ell)
        \quad(1\le l\le R).
\]
On an $X$-arc at fixed $y$,
$\|H_b(x',y)-e(c/p)H_b(x,y)\|
 \le\sqrt R N^{-1/4}(2d+4\pi N^{-3})<\nu$,
uniformly over all choices of signs. For each fixed $x$ (even with
arbitrary continuous phases in place of the grid coordinates),
\[
    \Pr(\|H_b(x,y)\|\le6)\le (C_R N^{-1/4})^R.               \tag{C.1}\label{eq:smallball}
\]
For each probe row take the real or imaginary axis on which at
least half the summands have projection of absolute value at
least $1/\sqrt2$. Absorb their signs, condition on the other
summands and regard the random choices as a subset of these
positions. A favorable projected interval of length $O(N^{1/4})$
meets any inclusion chain in $O(N^{1/4})$ elements. Partition
these subsets by their longest-chain rank and use Sperner's bound \cite{Sperner}
to get $O_R(N^{-1/4})$ per row. The rows are independent.

Use the smoothed status
\[
   r_b(x,y)=\min\!\left(6,\ \min_{v\in F_b}
      \left\{\|H_b(x,v)\|+\frac{\operatorname{dist}(y,v)}{J}\right\}
             \right).
\]
It changes by $<\nu$ on a horizontal step and by at most $1/J$
on its vertical step; no other vertical band changes it. If
$r_b<4$, some site within $4J$ has raw norm $<4$. Conversely
$r_b>1$ implies the raw norm at $y$ is $>1$.

\subsection{The neighborhood correction and the entropy calculation}

Call $(x,y)$ in the $b$th probe enlarged-active if a site $v$ within
$R_0=5J+2$ of $y$ has raw norm at most 5. For each $j>b$ we will
produce a real $f_{bj}$ on $X\times F_b$ varying by $<\lambda$
on every horizontal edge and satisfying
\[
   |f_{bj}(x,y+a)-f_{bj}(x,y)-h_{bj}(a)|<\lambda           \tag{C.2}\label{eq:gain}
\]
for every vertical edge with \textbf{one or both} endpoints enlarged-active.
The same probe realization works for all $j$.

On this product keep all horizontal edges, and just the vertical
edges with at least one enlarged-active endpoint. Give horizontal
edges gain zero, vertical edges gain $h_{bj}(a)$, and reverse
traversals the negative gain. It suffices to ensure every walk
of length $\le L$ has total gain of absolute value at most
$\lambda L/4$. Short closed walks automatically have zero gain
by the zero-relation condition for $F_b$. Cut longer closed walks
into at most twice their length divided by $L$ pieces, so their
absolute average gain is at most $\lambda/2$. Adding $\lambda/2$
to each directed gain leaves no negative cycle. Shortest distances
from a new source with a zero-cost arc to every vertex have
increments at most the gain plus $\lambda/2$; use the reverse
edge for the lower bound. This proves \eqref{eq:gain} and horizontal stability.

A violating walk has \textbf{projected endpoint distance} in $F_b$
greater than $\lambda L/4$. Otherwise join the projected endpoints
by a shortest path in the full $F_b$ graph. The closed projected
walk has length at most $2L$, hence total gain zero (using the
same gain formula even for omitted edges), but the closing path
has absolute gain at most its length. This argument is important:
a simple path by itself could visit the same small neighborhood
many times.

Put $S=2R_0+6$ and $r=\lfloor\lambda L/(4S)\rfloor$. For
$k=1,\ldots,r$ take the first step bringing the projection to
distance $kS$ from its initial vertex. It is a vertical step,
with an enlarged-active endpoint, at some horizontal position
$x_k$. Hence a raw site $v_k$ within $R_0+1$ of the landing
vertex has norm at most 5 at $x_k$. All $v_k$ are distinct
because the landing levels differ by at least $S$.

For each projected walk of length at most $L$ (allowing stationary
steps) whose endpoint distance exceeds $\lambda L/4$, define a
bad event: the described $r$ raw hits occur for some choices of
the $v_k$ and some admissible horizontal trajectory. Bound the
event by using the following \textbf{effective} trajectory count.
The initial $X$-point has at most $N^{6N}$ choices. For each
horizontal step record its orientation, its at most $d$ exceptional
indices and their new grid values. Simulate the other coordinates
by the exact continuous rotation $c/p$ or its negative. A
coordinate error in turns is at most $2L/N^4$ through the entire
walk (and resets to zero whenever recorded as exceptional).
Thus the norm error of every simulated probe is at most
$4\pi\sqrt R N^{3/4} L/N^4=o(1)$. Use threshold 6 in \eqref{eq:smallball}.
The list count is at most
\[
 N^{6N}\big(4(d+1)N^{7d}\big)^L\le N^{10(d+1)L}
\]
for sufficiently large $N$. This avoids counting exponentially many
tiny rounding choices per step. Each $v_k$ has at most
$(2N^2+1)^{R_0+1}$ choices. They are distinct and independent
even though the horizontal points move, since the horizontal
list and sites are fixed inside each union bound. Therefore the
bad-event probability is at most
\[
    N^{10(d+1)L}(2N^2+1)^{(R_0+1)r}(C_R N^{-1/4})^{Rr}.
\]

An event depends only on the signs in the balls of radius
$R_0+1$ about its designated projected sites. Another dependent
event must have its initial site within $2L+2R_0+2$ of the
first initial site. The number of such walks of length $\le L$
is at most $(L+1)(2N^2+1)^{3L+2R_0+2}<N^{12L}$ for $N$ sufficiently
large. For instance take $R$ so large that
\[
      \frac{\lambda}{8S}
       \left(\frac R5-3(R_0+1)\right)>10(d+1)+15.
\]
Since $r\ge\lambda L/(8S)$ and for large $N$
$C_R N^{-1/4}\le N^{-1/5}$, each bad probability is then
$\le N^{-15L}$. The symmetric Lov\'asz local lemma \cite{EL} excludes all
events simultaneously, since $\exp(1)N^{-15L}(1+N^{12L})<1$. These events do not
use $j$ or the gains: outside them,
the projected-distance argument works for all $j$ simultaneously.
Repeat independently for all $i$,$b$. This proves \eqref{eq:gain}.

\subsection{Rarity does not require averaging over successful realizations}

First fix $x$, and for a given probe let $E=\{y:r_b(x,y)<4\}$.
If its density $\rho$ is at least $\xi/A$, the symmetric
$F_b$ generator average has spectrum of modulus less than
$\xi/(10A)$ off constants. The inner product with the indicator
of $E$ is at least $\rho^2-\xi\rho/(10A)\ge0.9\rho^2$.
Consequently the induced graph has average degree at least
$0.9\rho(2N^2)$ and contains a nonempty subgraph of minimum
degree at least half this average (successively discard lower
degree vertices). For large $N$ this degree exceeds $2L$.
Construct an $L$-step walk inside $E$ using no unsigned generator
twice. The zero-relation condition through length $2L$ implies
its projected endpoint distance is exactly $L$: a shorter path
would yield a nonzero relation by comparing the two words.
Every step used an enlarged-active endpoint with stationary $x$.
This is an excluded bad event, a contradiction. Thus each such
density is $<\xi/A$, giving the first rarity bound by union.

Conversely fix the masks and choose $x$ uniformly. For a single
raw probe row, couple the independent uniform grid angles to
independent uniform circle angles by rounding. The unnormalized
difference of the sums is $O(N^{-3})$. On the circle at least
a fixed positive proportion of the summands in the row have
real parts of magnitude $\ge1/2$, except with exponentially
small probability by the bounded-variable tail bound. Conditional
on the absolute real parts, their real signs are independent fair
signs, even after multiplying by the prescribed sign coefficients.
The same chain argument as in \eqref{eq:smallball} therefore gives probability
$O_R(N^{-1/4})$ per row for the small-norm test. The rows use
disjoint coordinate blocks so the probabilities multiply. For
$r_b<4$ one need only take a union over
$(2N^2+1)^{4J+1}$ possible raw sites. The displayed lower bound
on $R$ makes the result $o(1)$, uniformly in the fixed masks.
Taking $N$ large proves the second rarity statement.

\subsection{Final phases, high data and verification}

Restore all channel labels when needed. Within a fixed $i$ set
\[
      U_b=e\left(\frac{z_b}{q_b}
                -\sum_{a<b} f_{ab}(x,y_a)\right).
\]
On a horizontal motion the phase changes by at most
$2\pi B_i\lambda<\delta$, while the status change is at most
$\nu$ and hence the angle change at most $\pi\nu/2$.
On a band-$b$ motion no earlier phase changes and $U_b$ gets the
prescribed approximate multiplier. For $j>b$ with positive
angle at either endpoint, one has $r_b<3$ at that endpoint
and therefore an enlarged-active endpoint. The changed $z$-phase
in $U_j$ is canceled up to error $2\pi\lambda$ by \eqref{eq:gain}. All
angle changes are at most $\pi/(2J)$. In particular the
weighted terms $\sin(\theta_{i,j})U_{i,j}$ are stable, up to
$2\delta$, on earlier-band steps even when a taper is zero at
one end.

Use the lexicographic order on the pairs $(i,b)$ and write $k$ for
a pair. Choose a continuous nondecreasing cutoff $w$ equal to 0 on
$[0,1]$ and 1 on $[3/2,6]$. The high input is the vector with
blocks
\[
     V_k=w(r_k)\prod_{\ell<k}(1-w(r_\ell))
                  \frac{H_k(x,y_k)}{\|H_k(x,y_k)\|}.
\]
Use zero for a block with zero prefactor. A positive prefactor
guarantees raw norm $>1$. Define $P=\Phi(V/\|V\|)$ for nonzero $V$,
and $P=1$ otherwise. If an $X$-edge has a nonbad endpoint, some
status there is $\ge2$ and the corresponding status at the other
end is $\ge3/2$ provided $\nu<1/2$. Thus both vectors have sum
of block norms one, hence Euclidean norm $\ge A^{-1/2}$. Each
block's prefactor changes by $o_{\nu\to0}(1)$ at fixed $A$; wherever
both are positive, the unit directions agree to $O(\nu)$ after
multiplying by $\zeta_s$ in the forward direction or its inverse
in the backward direction. With one zero prefactor the same
conclusion for the block follows from smallness of the other.
Normalization costs at most a fixed factor $2\sqrt A$ and the
desired high test follows by equivariance and uniform continuity
of $\Phi$. This also explains the choice of $\nu$.

Finally if a vertical band-$b$ step has an earlier status $\ge2$
within its own channel, that status is unchanged, the earlier
block data are unchanged in \textbf{all} channels, and the potentially
changed block as well as all later blocks have zero prefactor.
Thus both the high quaternion and the nonbad verdict persist
exactly. Otherwise the defining formula gives $\theta_{i,b}=\pi/2$
at both endpoints, as claimed.
This proves Lemma~\ref{lem:local}. \qed

\subsection{One-step recursion interpretation}

In a phase recursion with local input
$(\sin\theta\ U,\cos\theta\ W)$, the complex $U$ may be viewed as a
unit quaternion. A vertical step on this very band rotates $U$ by
the input multiplier and preserves its angle. If $W$ undergoes the
same rotation to small error then the entire input does, with
squared errors combined using the squared weights. At full angle
no information about $W$ is needed. On a different band $U$ is stable
whenever its weight is nonzero at either end, while the angle
changes little; hence the input is stable if $W$ is stable. On a
different channel all local data are fixed. These properties let
one choose fresh local tolerances at each rank using continuity
of the already fixed finite earlier compositions. The proof
does not require a common positive lower bound on those tolerances.

\clearpage
\phantomsection

\end{document}